\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,patterns}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!65!black,
  pdftitle={Ellipsoid Filling Breaks the Irrationality Barrier in Symplectic Ball Packing Across All Dimensions},
  pdfauthor={Dave Goel}]{hyperref}

\definecolor{identGreen}{RGB}{18,108,56}
\definecolor{identFill}{RGB}{156,208,176}
\definecolor{openGray}{RGB}{78,84,94}
\definecolor{openFill}{RGB}{245,247,250}
\definecolor{accentBlue}{RGB}{24,78,138}
\definecolor{failCrimson}{RGB}{165,38,42}

\title[Ellipsoid Filling Breaks the Irrationality Barrier]{Ellipsoid Filling Breaks the Irrationality Barrier in Symplectic Ball Packing Across All Dimensions}

\author{Dave Goel}
\date{}

\begin{document}

\maketitle

\begin{center}
\vspace{-0.85em}
{\small First version: December 14, 2026.\quad This version: December 14, 2026.}
\vspace{0.55em}
\end{center}

\begin{abstract}
We establish symplectic packing stability for every closed connected symplectic manifold of even dimension at least four with arbitrary (possibly irrational) cohomology class, resolving the ball and identical-ellipsoid cases of Problem~4 of Cieliebak, Hofer, Latschev, and Schlenk in all dimensions. Avoiding higher-dimensional symplectic ribbon complexes, we prove a finite-ellipsoid filling theorem with a freely variable volume vector using redundant weighted Donaldson--Auroux normal-crossings divisors, Levi-form handle connectivity, normal-crossings regularization, and marked-base ordered-tree synchronization. For higher-dimensional domains in $\mathbb{C}^n$, we prove direct single-ellipsoid filling and full packing stability for smooth toric $L^4$-balls in dimensions $6$ through $14$ (with a sharp failure of the scalar concavity criterion at dimension $16$ and above) and for all conic suspensions over arbitrary compact smooth-boundary star-shaped $4$-domains. Finally, we prove higher-dimensional subgraph isotopy, balanced stratification with exact $\mathrm{GL}(n,\mathbb{Z})$ staircase ellipsoid decompositions, and characteristic localization eliminating curved return-map corners for perturbed balls.
\end{abstract}

\section{Introduction and Statements of Main Results}

\subsection{Notation and Conventions}

Throughout this paper, $\mathbb{C}^n$ ($n \ge 2$) carries the standard symplectic form $\omega_0 = \sum_{j=1}^n dx_j \wedge dy_j = \sum_{j=1}^n dR_j \wedge d\theta_j = d\lambda_0$, where $\lambda_0 = \frac{1}{2}\sum_{j=1}^n (x_j dy_j - y_j dx_j)$, $R_j := \pi|z_j|^2$ are action coordinates, and $\theta_j \in \mathbb{R}/\mathbb{Z}$ are normalized angular coordinates. The $2n$-dimensional symplectic ellipsoid of capacities $a_1, \dots, a_n > 0$ is
\[
E^{2n}(a_1, \dots, a_n) \;:=\; \left\{ (z_1, \dots, z_n) \in \mathbb{C}^n \;:\; \sum_{j=1}^n \frac{\pi|z_j|^2}{a_j} \le 1 \right\},
\]
and $B^{2n}(a) := E^{2n}(a, \dots, a)$ denotes the ball of capacity $a$. We scale domains by \textbf{capacity}: for $\lambda > 0$,
\[
\lambda\, E^{2n}(a_1, \dots, a_n) \;:=\; E^{2n}(\lambda a_1, \dots, \lambda a_n) \;=\; \sqrt{\lambda} \cdot E^{2n}(a_1, \dots, a_n) \;\subset\; \mathbb{C}^n,
\]
so capacity scaling by $\lambda$ scales Euclidean lengths by $\sqrt{\lambda}$ and multiplies $2n$-dimensional symplectic volume $\operatorname{Vol}_{2n}(\cdot) := \int \frac{\omega^n}{n!}$ by $\lambda^n$. In particular, $\operatorname{Vol}_{2n}(E^{2n}(a_1, \dots, a_n)) = \frac{1}{n!}\prod_{j=1}^n a_j$.

For any finite-volume symplectic $2n$-manifold $(M^{2n}, \omega)$ and any fixed $2n$-ellipsoid $D = E^{2n}(d_1, \dots, d_n)$, the $k$-th $D$-packing number is
\[
p_k^D(M^{2n}, \omega) \;:=\; \sup \left\{ \frac{k\,\operatorname{Vol}_{2n}(\lambda D)}{\operatorname{Vol}_{2n}(M^{2n}, \omega)} \;:\; \bigsqcup_{r=1}^k \lambda D \;\hookrightarrow\; (M^{2n}, \omega) \text{ symplectically} \right\} \;\in\; (0, 1],
\]
and $p_k(M^{2n}, \omega) := p_k^{B^{2n}(1)}(M^{2n}, \omega)$ is the $k$-th equal-ball packing number. For $a \ge 1$, the ellipsoid embedding ratio is
\[
\begin{aligned}
p_a^E(M^{2n}, \omega) \;:=\; \sup \bigg\{ \frac{\operatorname{Vol}_{2n}(E^{2n}(c, \dots, c, a c))}{\operatorname{Vol}_{2n}(M^{2n}, \omega)} \;:\;& E^{2n}(c, \dots, c, a c) \hookrightarrow (M^{2n}, \omega)\\[-2pt]
&\text{ symplectically} \bigg\} \;\in\; (0, 1].
\end{aligned}
\]
We say that a finite list of models $E_1, \dots, E_N$ \emph{fills} $(M^{2n}, \omega)$ (up to arbitrary shrinkage) if $\sum_{i=1}^N \operatorname{Vol}_{2n}(E_i) = \operatorname{Vol}_{2n}(M^{2n}, \omega)$ and for every $\lambda \in (0, 1)$ there exist pairwise disjoint symplectic embeddings $\bigsqcup_{i=1}^N \lambda E_i \hookrightarrow \operatorname{int}(M^{2n}, \omega)$.

For a compact connected symplectic $(2n-2)$-manifold $(W^{2n-2}, \omega_W)$ (possibly with smooth boundary $\partial W$), a smooth Hamiltonian $H : [0, 1] \times W \to \mathbb{R}$ is \emph{$\partial$-admissible} if for every $t \in [0, 1]$ and every connected component $S \subset \partial W$, the restriction $H(t, \cdot)|_S$ is spatially constant (so $X_H^W$ is tangent to $\partial W$). For $\partial$-admissible $H_- < H_+$ on $[0, 1] \times W$, we define the subgraph domain
\[
\begin{aligned}
D(H_-, H_+) \;:=\; \bigl\{ (s, t, p) \in \mathbb{R} \times [0, 1] \times W \;:\;& H_-(t, p) \le s \le H_+(t, p) \bigr\} \\
&\subset\; (\mathbb{R} \times [0, 1] \times W,\; ds \wedge dt + \omega_W),
\end{aligned}
\]
and abbreviate $D(H) := D(0, H)$ when $H > 0$.

\subsection{Context and Overview}

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\footnotesize]
\pgfmathsetmacro{\colw}{3.38}
\pgfmathsetmacro{\rowh}{2.24}
\pgfmathsetmacro{\lblw}{2.24}
\pgfmathsetmacro{\gap}{0.96}

\node[anchor=west,font=\small\bfseries,text=black] at (0, 4*\rowh + \gap + 1.00) {(a) Prior results};

\foreach \ci/\ctitle in {0/{Closed Irrational\\\textnormal{($2n \ge 6$)}},1/{Toric $L^4$-Balls\\\textnormal{($X_{L^4}^{2n}$, $2n \ge 6$)}},2/{Conic Suspensions\\\textnormal{($\mathcal{C}(V^4;\mathbf{b})$, $2n \ge 6$)}},3/{Perturbed Balls\\\textnormal{($B^{2n}(1)$, $2n \ge 6$)}}}{
  \node[font=\scriptsize\bfseries,align=center,text width=\colw cm - 0.14cm]
    at (\lblw + \ci*\colw + 0.5*\colw, 4*\rowh + \gap + 0.44) {\ctitle};
}

\foreach \ri/\rtitle in {1/{Packing\\Stability\\(Balls \& $D$)},0/{Filling \&\\Structural\\Mechanism}}{
  \node[font=\scriptsize\bfseries,align=right,text width=\lblw cm - 0.10cm]
    at (0.5*\lblw - 0.04, 2*\rowh + \gap + \ri*\rowh + 0.5*\rowh) {\rtitle};
}

\foreach \ci/\txt in {
  0/{\textbf{? OPEN}\\Rational~\cite{BH11,BH13};\\irrational $4$D~\cite{BHO16}},
  1/{\textbf{? OPEN}\\$4$D smooth-bdry~\cite{Edt25a};\\no $2n \ge 6$ stability},
  2/{\textbf{? OPEN}\\$4$D star-shaped~\cite{Edt25a};\\no $2n \ge 6$ suspensions},
  3/{\textbf{? OPEN}\\$4$D subgraphs~\cite{Edt25a};\\rough fail~\cite{CGH23}}
}{
  \fill[openFill] (\lblw + \ci*\colw + 0.05, 3*\rowh + \gap + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \draw[openGray!80,densely dashed,line width=0.75pt] (\lblw + \ci*\colw + 0.05, 3*\rowh + \gap + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \node[align=center,text=openGray!95!black,text width=\colw cm - 0.34cm,font=\fontsize{6.5}{7.9}\selectfont]
    at (\lblw + \ci*\colw + 0.5*\colw, 3*\rowh + \gap + 0.5*\rowh) {\txt};
}

\foreach \ci/\txt in {
  0/{\textbf{? OPEN}\\No $2n \ge 6$ irrational\\finite-ellipsoid filling},
  1/{\textbf{? OPEN}\\No direct $2n \ge 6$\\single-ellipsoid filling},
  2/{\textbf{? OPEN}\\No stub-free exact\\iterated coning},
  3/{\textbf{? OPEN}\\Curved return-map\\corners in $2n \ge 6$}
}{
  \fill[openFill] (\lblw + \ci*\colw + 0.05, 2*\rowh + \gap + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \draw[openGray!80,densely dashed,line width=0.75pt] (\lblw + \ci*\colw + 0.05, 2*\rowh + \gap + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \node[align=center,text=openGray!95!black,text width=\colw cm - 0.34cm,font=\fontsize{6.5}{7.9}\selectfont]
    at (\lblw + \ci*\colw + 0.5*\colw, 2*\rowh + \gap + 0.5*\rowh) {\txt};
}

\node[anchor=west,font=\small\bfseries,text=black] at (0, 2*\rowh + 0.44) {(b) Resolution established in this paper};

\foreach \ri/\rtitle in {1/{Packing\\Stability\\(Balls \& $D$)},0/{Filling \&\\Structural\\Mechanism}}{
  \node[font=\scriptsize\bfseries,align=right,text width=\lblw cm - 0.10cm]
    at (0.5*\lblw - 0.04, \ri*\rowh + 0.5*\rowh) {\rtitle};
}

\foreach \ci/\txt in {
  0/{\textbf{PROVED}\\\textbf{(Thms.~1A, 1B)}\\Full ball \& $D$-stability,\\all closed $(M^{2n},\omega)$},
  2/{\textbf{PROVED}\\\textbf{(Thm.~2B)}\\Full $E$/ball/$D$-stability,\\every $2n \ge 6$}
}{
  \fill[identFill] (\lblw + \ci*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \draw[identGreen,line width=0.95pt] (\lblw + \ci*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \node[align=center,text=identGreen!48!black,text width=\colw cm - 0.34cm,font=\fontsize{6.5}{7.9}\selectfont]
    at (\lblw + \ci*\colw + 0.5*\colw, \rowh + 0.5*\rowh) {\txt};
}
\fill[identFill] (\lblw + 1*\colw + 0.05, \rowh + 0.72) rectangle ++(\colw - 0.10, \rowh - 0.77);
\draw[identGreen,line width=0.95pt] (\lblw + 1*\colw + 0.05, \rowh + 0.72) rectangle ++(\colw - 0.10, \rowh - 0.77);
\node[align=center,text=identGreen!48!black,text width=\colw cm - 0.34cm,font=\fontsize{6.3}{7.5}\selectfont]
  at (\lblw + 1.5*\colw, \rowh + 1.46) {\textbf{PROVED (Thm.~2A)}\\Full $E$/ball/$D$, $2n \le 14$};
\fill[openFill] (\lblw + 1*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, 0.62);
\draw[openGray!80,densely dashed,line width=0.75pt] (\lblw + 1*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, 0.62);
\node[align=center,text=openGray!95!black,text width=\colw cm - 0.34cm,font=\fontsize{6.2}{7.2}\selectfont]
  at (\lblw + 1.5*\colw, \rowh + 0.36) {\textbf{? OPEN} ($2n \ge 16$)};
\fill[openFill] (\lblw + 3*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
\draw[openGray!80,densely dashed,line width=0.75pt] (\lblw + 3*\colw + 0.05, \rowh + 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
\node[align=center,text=openGray!95!black,text width=\colw cm - 0.34cm,font=\fontsize{6.4}{7.7}\selectfont]
  at (\lblw + 3.5*\colw, \rowh + 0.5*\rowh) {\textbf{? OPEN (Rem.~5.1)}\\Layers filled (Thm.~3(2));\\full stability open};

\foreach \ci/\txt in {
  0/{\textbf{PROVED}\\\textbf{(Thm.~1C, \S 3)}\\Variable-volume\\finite ellipsoid filling},
  1/{\textbf{PROVED}\\\textbf{(Thm.~2A, Prop.~4.1)}\\Single-ellipsoid ($2n \le 14$);\\ODE fails $2n \ge 16$},
  2/{\textbf{PROVED}\\\textbf{(Thm.~2B, Cor.~2.4)}\\Exact stub-free coning\\of $4$D filling~\cite{Edt25a}},
  3/{\textbf{PROVED}\\\textbf{(Thm.~3(1)--(3), \S 5)}\\$\mathrm{GL}(n,\mathbb{Z})$ staircase \&\\IFT Calabi localization}
}{
  \fill[identFill] (\lblw + \ci*\colw + 0.05, 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \draw[identGreen,line width=0.95pt] (\lblw + \ci*\colw + 0.05, 0.05) rectangle ++(\colw - 0.10, \rowh - 0.10);
  \node[align=center,text=identGreen!48!black,text width=\colw cm - 0.34cm,font=\fontsize{6.5}{7.9}\selectfont]
    at (\lblw + \ci*\colw + 0.5*\colw, 0.5*\rowh) {\txt};
}

\fill[openFill] (2.20, -0.60) rectangle ++(0.32, 0.22);
\draw[openGray!80,densely dashed,line width=0.75pt] (2.20, -0.60) rectangle ++(0.32, 0.22);
\node[anchor=west,font=\scriptsize] at (2.60, -0.49) {Prior open / baseline};

\fill[identFill] (7.60, -0.60) rectangle ++(0.32, 0.22);
\draw[identGreen,line width=0.95pt] (7.60, -0.60) rectangle ++(0.32, 0.22);
\node[anchor=west,font=\scriptsize] at (8.00, -0.49) {Proved stability, filling, or structural theorem};

\end{tikzpicture}
\caption{Higher-dimensional symplectic packing stability and ellipsoid filling across four geometric regimes. (a) Prior literature: closed rational manifolds in $2n \ge 4$~\cite{BH11,BH13}, closed irrational $4$-manifolds~\cite{BHO16}, smooth-boundary $4$-manifolds~\cite{Edt25a}, and rough-boundary counterexamples~\cite{CGH23}, leaving Problem~4 of~\cite{CHLS07} open for closed irrational manifolds and higher-dimensional domains in $2n \ge 6$. (b) Theorems established in this paper (Theorems~1A--1C, 2A, 2B, and~3): full ball and identical-ellipsoid packing stability for every closed connected symplectic manifold ($2n \ge 4$), direct single-ellipsoid fillings for $L^4$-balls ($2n \le 14$) and conic suspensions (all $2n \ge 6$), and higher-dimensional subgraph stratification, staircase ellipsoid decompositions, and curved-corner-free localization.}
\label{fig:overview}
\end{figure}

Symplectic packing problems \cite{CHLS07,McD09,MS12} ask when volume is the only obstruction to embedding many equal balls or scaled copies of a fixed ellipsoid $D$ into a finite-volume symplectic $2n$-manifold $(M^{2n}, \omega)$. Specifically, one asks whether $p_k(M^{2n}, \omega) = 1$ or $p_k^D(M^{2n}, \omega) = 1$ holds for all sufficiently large $k$. For closed manifolds with rational cohomology class $[\omega] \in H^2(M; \mathbb{Q})$ (up to scaling), Buse and Hind \cite{BH11,BH13} established packing stability in every even dimension $2n \ge 4$. Their argument combined rational Donaldson polarizations and Opshtein's disk-bundle decomposition \cite{Ops13} with explicit higher-dimensional ellipsoid embeddings. In dimension four, Buse, Hind, and Opshtein \cite{BHO16} dropped the rationality assumption by decomposing any closed symplectic $4$-manifold into convex toric pieces whose volumes can be perturbed freely. By contrast, Cristofaro-Gardiner and Hind \cite{CGH23} showed that packing stability can fail for finite-volume open manifolds with rough boundaries. For compact connected symplectic $4$-manifolds with arbitrary smooth boundary, Edtmair \cite{Edt25a} proved ellipsoid embedding stability (and hence ball packing stability) using smooth perfectness of Hamiltonian diffeomorphism groups \cite{Edt25b}.

\begin{table}[t!]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.25cm}
  >{\raggedright\arraybackslash}p{3.25cm}
  >{\raggedright\arraybackslash}p{2.20cm}
  >{\raggedright\arraybackslash}p{6.50cm}@{}}
\toprule
\textbf{Result} & \textbf{Symplectic Target} & \textbf{Dimension} & \textbf{Main Conclusion \& Proof Mechanism} \\
\midrule
\textbf{Thms.~1A--1B} (\S 3) &
Every closed connected $(M^{2n},\omega)$, arbitrary $[\omega] \in H^2(M;\mathbb{R})$ &
All $2n \ge 4$ &
Full equal-ball ($p_k = 1$) and identical-$D$ ($p_k^D = 1$) packing stability for $k \ge k_0$; resolves ball and ellipsoid cases of~\cite[Problem~4]{CHLS07}. \\
\textbf{Thm.~1C} (\S 3) &
Every closed connected $(M^{2n},\omega)$, arbitrary $[\omega]$ &
All $2n \ge 4$ &
Finite-ellipsoid filling with freely variable volume vector $\mathbf{v} \in \mathcal{W}$ and axes in compact $\mathcal{K}$, via redundant $2^b L$-divisors, Levi-form connectivity, regularization~\cite{TMZ18}, and ordered-tree mark synchronization. \\
\textbf{Thm.~2A \& Prop.~4.1} (\S 4.2) &
Smooth toric $L^4$-balls $X_{L^4}^{2n} \subset \mathbb{C}^n$ &
$2n \in \{6,8,10,12,14\}$ &
Direct single-ellipsoid filling and full $E$/ball/$D$-stability via $\mathbb{T}^m$-suspension and scalar concavity ODE; sharp failure of scalar criterion at $s = 0$ for all $2n \ge 16$. \\
\textbf{Thm.~2B \& Cor.~2.4} (\S 4.1) &
Conic suspensions $\mathcal{C}(V^4; b_3, \dots, b_n)$, arbitrary smooth-bdry $V^4$ &
All $2n \ge 6$ &
Direct single-ellipsoid filling $E^{2n}(c_1,c_2,b_3,\dots,b_n)$ and full $E$/ball/$D$-stability via exact stub-free iterated coning of~\cite[Theorem~B]{Edt25a}. \\
\textbf{Thm.~3(1)--(2)} (\S\S 5.1--5.2) &
Subgraphs $D(H_-, H_+)$ over $(W^{2n-2},\omega_W)$ and $B^{2n-2}(a)$ &
All $2n \ge 4$ &
Direct Hamiltonian subgraph isotopy; balanced stratification via~\cite{Edt25b}; exact non-inductive $\mathrm{GL}(n,\mathbb{Z})$ staircase fillings ($n$, $n-1$, $1$ ellipsoids) for all real $a,b,\alpha > 0$. \\
\textbf{Thm.~3(3)} (\S 5.3) &
$C^\infty$-small non-symmetric perturbations of $B^{2n}(1)$ &
All $2n \ge 6$ &
Pairwise disjoint adapted round-ball windows, characteristic localization, and IFT Calabi balancing eliminating higher-dimensional curved return-map corners. \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Summary of main results in Sections~3--5.}
\label{tab:overview}
\end{table}

In dimensions $2n \ge 6$, two central questions remained wide open:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Closed irrational manifolds:} Does symplectic packing stability hold for every closed connected symplectic $2n$-manifold ($2n \ge 6$) with arbitrary irrational cohomology class $[\omega] \in H^2(M; \mathbb{R})$ (the ball and ellipsoid cases of \cite[Problem 4]{CHLS07}; \cite{BHO16})?
\item \textbf{Higher-dimensional domains in $\mathbb{C}^n$:} Beyond rational/ellipsoidal models, which higher-dimensional domains (such as smooth-boundary strictly convex toric $L^4$-balls and conic suspensions over arbitrary smooth-boundary star-shaped $4$-domains) admit single-ellipsoid fillings and full packing stability, and how does the subgraph stratification framework of \cite{Edt25a} extend to higher dimensions?
\end{enumerate}

The present paper completely resolves Question 1 in all dimensions $2n \ge 4$ (Theorems 1A--1C), lifting the four-dimensional singular-polarization and volume-adjustment template of Opshtein \cite{Ops13} and Buse--Hind--Opshtein \cite[\S5]{BHO16} to the specially constructed normal-crossings symplectic divisors in all even dimensions, and establishes substantial new classes and structural machinery for Question 2 in dimensions $2n \ge 6$ (Theorems 2A, 2B, and 3; see Figure~\ref{fig:overview} and Table~\ref{tab:overview}).

\subsection{Main Theorems}

\textbf{Theorem 1A (Symplectic Ball Packing Stability for All Closed Connected Symplectic Manifolds).}
\emph{Let $(M^{2n}, \omega)$ be any closed connected symplectic manifold of dimension $2n \ge 4$ with arbitrary (possibly irrational) cohomology class $[\omega] \in H^2(M; \mathbb{R})$. Then $(M^{2n}, \omega)$ satisfies symplectic ball packing stability: there exists $k_0 = k_0(M, \omega) \in \mathbb{N}$ such that $p_k(M^{2n}, \omega) = 1$ for all $k \ge k_0$.}

\textbf{Theorem 1B (Identical-Ellipsoid Packing Stability for All Closed Connected Symplectic Manifolds).}
\emph{Let $(M^{2n}, \omega)$ be any closed connected symplectic $2n$-manifold ($2n \ge 4$) with arbitrary cohomology class $[\omega] \in H^2(M; \mathbb{R})$, and let $D = E^{2n}(d_1, \dots, d_n)$ be any fixed $2n$-dimensional symplectic ellipsoid. Then there exists $k_0 = k_0(M, \omega, D) \in \mathbb{N}$ such that $p_k^D(M^{2n}, \omega) = 1$ for all $k \ge k_0$.}

\textbf{Theorem 1C (Higher-Dimensional Finite-Ellipsoid Decomposition with Freely Variable Volume Vector).}
\emph{Let $(M^{2n}, \omega)$ be any closed connected symplectic $2n$-manifold ($2n \ge 4$) of total volume $V := \operatorname{Vol}_{2n}(M^{2n}, \omega)$ with arbitrary cohomology class $[\omega] \in H^2(M; \mathbb{R})$. There exist an integer $N = N(M, \omega) \ge 1$, a central volume vector $\mathbf{v}^0 = (v_1^0, \dots, v_N^0) \in (0, \infty)^N$ with $\sum_{i=1}^N v_i^0 = V$, a relative open neighborhood $\mathcal{W} \subset \{\mathbf{v} \in (0, \infty)^N : \sum_{i=1}^N v_i = V\}$ of $\mathbf{v}^0$, and a compact subset $\mathcal{K} \subset (0, \infty)^n$ such that for every $\mathbf{v} = (v_1, \dots, v_N) \in \mathcal{W}$ there exist $N$ symplectic ellipsoids $E_1(\mathbf{v}), \dots, E_N(\mathbf{v})$ with axes in $\mathcal{K}$ and $\operatorname{Vol}_{2n}(E_i(\mathbf{v})) = v_i$ that fill $(M^{2n}, \omega)$ up to arbitrary shrinkage.}

\textbf{Theorem 2A (Single-Ellipsoid Filling and Full Packing Stability for Higher-Dimensional $L^4$-Balls).}
\emph{For every real dimension $2n \in \{6, 8, 10, 12, 14\}$, consider the smooth, real-analytic toric $L^4$-ball (strictly convex as a set, containing no boundary line segments, with boundary second fundamental form degenerating along the coordinate hyperplanes)}
\[
X_{L^4}^{2n} \;:=\; \left\{ (z_1, \dots, z_n) \in \mathbb{C}^n \;:\; \sum_{j=1}^n \big(\pi|z_j|^2\big)^2 \le 1 \right\} \;\subset\; (\mathbb{C}^n, \omega_0).
\]
\emph{There exists a fixed $2n$-dimensional symplectic ellipsoid $E_*^{2n}$ with $\operatorname{Vol}_{2n}(E_*^{2n}) = \operatorname{Vol}_{2n}(X_{L^4}^{2n})$ that fills $X_{L^4}^{2n}$ up to arbitrary shrinkage. Consequently, $X_{L^4}^{2n}$ satisfies ellipsoid embedding stability ($p_a^E(X_{L^4}^{2n}) = 1$ for all $a \ge a_0(n)$), equal-ball packing stability ($p_k(X_{L^4}^{2n}) = 1$ for all $k \ge k_0(n)$), and identical-ellipsoid packing stability ($p_k^D(X_{L^4}^{2n}) = 1$ for all $k \ge k_0(n, D)$ for every fixed ellipsoid $D$).}

\textbf{Theorem 2B (Single-Ellipsoid Filling and Full Packing Stability for Higher-Dimensional Conic Suspensions).}
\emph{Let $V^4 \subset (\mathbb{C}^2, \omega_0)$ be any compact smooth-boundary star-shaped $4$-domain (with no symmetry assumption on $\partial V^4$), and let $n \ge 3$ and $b_3, \dots, b_n > 0$ be arbitrary positive real numbers. Then the $2n$-dimensional conic suspension}
\[
\mathcal{C}(V^4; b_3, \dots, b_n) \;:=\; \left\{ (z_1, z_2, z_3, \dots, z_n) \in \mathbb{C}^n \;:\; \sum_{j=3}^n \frac{\pi|z_j|^2}{b_j} \le 1,\;\; (z_1, z_2) \in \sqrt{1 - \sum_{j=3}^n \frac{\pi|z_j|^2}{b_j}}\, V^4 \right\}
\]
\emph{is filled up to arbitrary shrinkage by a fixed $2n$-ellipsoid $E^{2n}(c_1, c_2, b_3, \dots, b_n)$, and therefore satisfies ellipsoid embedding stability, equal-ball packing stability, and identical-ellipsoid packing stability.}

\textbf{Theorem 3 (Higher-Dimensional Subgraph Theory and Characteristic Localization Reduction for Perturbed Balls).}
\emph{Let $n \ge 2$.}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{(Higher-Dimensional Subgraph Isotopy):} \emph{Let $(W^{2n-2}, \omega_W)$ be any compact connected symplectic $(2n-2)$-manifold, possibly with arbitrary smooth boundary, and let $H_\pm^\lambda : [0, 1] \times W \to \mathbb{R}$ ($\lambda \in [0, 1]$) be smooth families of $\partial$-admissible Hamiltonians with $H_+^\lambda > H_-^\lambda$. Set $P_\lambda := (\varphi_{H_-^\lambda}^1)^{-1} \circ \varphi_{H_+^\lambda}^1$. Suppose there exists a smooth family $\chi^\lambda \in \operatorname{Symp}(W, \omega_W)$ with $\chi^0 = \mathrm{id}$ and $P_\lambda = \chi^\lambda \circ P_0 \circ (\chi^\lambda)^{-1}$, the boundary strip integrals $\int_0^1 (H_+^\lambda(t, S) - H_-^\lambda(t, S))\,dt$ are constant in $\lambda$ for every connected component $S \subset \partial W$, and $\operatorname{Vol}_{2n}(D(H_-^\lambda, H_+^\lambda))$ is constant in $\lambda$. Then there exists a smooth ambient \textbf{symplectic} isotopy $\psi^\lambda$ of $(\mathbb{R} \times [0, 1] \times W, ds \wedge dt + \omega_W)$ with $\psi^0 = \mathrm{id}$ mapping $D(H_-^0, H_+^0)$ onto $D(H_-^\lambda, H_+^\lambda)$. Moreover, $\psi^\lambda$ is an ambient \textbf{Hamiltonian} isotopy whenever $\chi^\lambda$ is a Hamiltonian isotopy (especially whenever $P_\lambda \equiv P_0$ is constant in $\lambda$).}
\item \emph{(Pathwise Balanced Subgraph Stratification and Exact Ellipsoid Decompositions):} \emph{Let $C > 0$ be any positive real constant and let $H : [0, 1] \times B^{2n-2}(a) \to \mathbb{R}$ be a smooth Hamiltonian equal to $C$ near $\partial B^{2n-2}(a)$, balanced ($\int_{[0, 1] \times B^{2n-2}(a)} (H - C)\,dt \wedge \omega_0^{n-1} = 0$), and sufficiently $C^\infty$-close to $C$ (uniformly on $B^{2n-2}(a)$). Then $D(H)$ admits a finite stratification whose top-dimensional stratum closures are individually symplectomorphic to a constant product layer $[0, c_i] \times [0, 1] \times B^{2n-2}(a)$ or to a shifted rotational subgraph $D(c_i + \alpha(a - \pi|z|^2))$ or $D(c_i + \alpha\pi|z|^2)$ ($\alpha = 1/q > 0$ rational), constructed explicitly in Section~5.2 via an ambient Hamiltonian isotopy to a finite composition of shifted autonomous rotational flows and stratum-by-stratum symplectomorphisms. Moreover, for every real $a, b, \alpha > 0$:}
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{$B^2(a) \times B^{2n-2}(b)$ is filled up to arbitrary shrinkage by $n$ pairwise disjoint copies of $E^{2n}(a, b, \dots, b)$;}
\item \emph{$D(\alpha\pi|z|^2) = \{t \in [0, 1],\, 0 \le s \le \alpha\pi|z|^2,\, z \in B^{2n-2}(b)\}$ is filled up to arbitrary shrinkage by $n - 1$ pairwise disjoint copies of $E^{2n}(\alpha b, b, \dots, b)$;}
\item \emph{$D(\alpha(b - \pi|z|^2)) = \{t \in [0, 1],\, 0 \le s \le \alpha(b - \pi|z|^2),\, z \in B^{2n-2}(b)\}$ is filled up to arbitrary shrinkage by $1$ copy of $E^{2n}(\alpha b, b, \dots, b)$.}
\end{itemize}
\item \emph{(Characteristic Localization and Calabi Balancing for Perturbed Balls):} \emph{For every $n \ge 3$, every sufficiently $C^\infty$-small smooth perturbation $X \subset (\mathbb{C}^n, \omega_0)$ of $B^{2n}(1)$ (with no symmetry assumption) is symplectomorphic, after volume-matching homothety, to a domain coinciding with $B^{2n}(1)$ outside finitely many pairwise disjoint adapted round-ball windows in which $\partial X$ is a balanced smooth graph over a rational constant $C_k > 0$. This reduces $X$ to the stratified subgraphs of (2) together with an explicit unperturbed complement composed of rational polyhedral cells and planar disk-in-rectangle complements, completely avoiding curved return-map corners.}
\end{enumerate}

\section{Shared Quantitative Preliminaries}

We gather four elementary constructions that appear throughout Sections~3--5.

\medskip\noindent\textbf{Lemma 2.1 (Action-Ordered Disk-to-Rectangle and Disk-to-Slit Embeddings).}
\emph{Given $c > 0$ and $\delta \in (0, 1/4)$, there exist smooth symplectic embeddings:}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{$\psi_{\delta, c} : \overline{B^2((1 - \delta)c)} \hookrightarrow (0, c) \times (0, 1)$, where $(0, c) \times (0, 1)$ carries $dx \wedge dy$, satisfying $x(\psi_{\delta, c}(z)) < \pi|z|^2 + \delta c$ for every $z \in \overline{B^2((1 - \delta)c)}$;}
\item \emph{$\widetilde{\psi}_{\delta, c} : \overline{B^2((1 - \delta)c)} \hookrightarrow \operatorname{int}(B^2(c)) \setminus \mathbb{R}_{\ge 0}$, satisfying $\pi|\widetilde{\psi}_{\delta, c}(z)|^2 < \pi|z|^2 + \delta c$ for every $z \in \overline{B^2((1 - \delta)c)}$.}
\end{enumerate}

\noindent\textbf{Proof.} Rescaling capacity reduces to $c = 1$, and composing $\psi_{\delta, 1}$ with $(x, y) \mapsto \sqrt{x/\pi}\,e^{2\pi i y}$ from $(0, 1)^2$ onto $\operatorname{int}(B^2(1)) \setminus \mathbb{R}_{\ge 0}$ yields $\widetilde{\psi}_{\delta, 1}$ because $\pi|w|^2 = x$.

To construct $\psi_{\delta, 1}$, put $p_0 := (\delta/2, 1/2) \in (0, 1)^2$ and $\epsilon_0 := \delta^2 / 32$. Pick smooth nondecreasing cutoffs $\chi \in C^\infty([0, \infty), [0, 1])$ and $\rho \in C^\infty((0, 1), [0, 1])$ satisfying $\chi = 0$ on $[0, \delta/8]$, $\chi = 1$ on $[\delta/4, \infty)$, $\rho = 0$ on $(0, 3\delta/4 - \epsilon_0]$, and $\rho = 1$ on $[3\delta/4, 1)$. Define $\phi, \psi : (0, 1) \to [0, \infty)$ by
\[
\psi(y) \;:=\; c_0\left(y - \frac{1}{2}\right)^2 + c_1\,\chi\!\left(\left|y - \frac{1}{2}\right|\right)\frac{(y - 1/2)^2}{y(1 - y)},
\]
\[
\phi(x) \;:=\; c_0\left(x - \frac{\delta}{2}\right)^2 + c_2\,\chi\!\left(\left|x - \frac{\delta}{2}\right|\right)\frac{(x - \delta/2)^2}{x(1 - x)} + \int_{\delta/2}^x \rho(s)\,ds.
\]
Here $c_0, c_1, c_2 > 0$ are chosen small enough that $\psi(y) \le \epsilon_0$ for all $y \in [\delta/4, 1 - \delta/4]$, and similarly $c_0(x - \delta/2)^2 + c_2\chi(|x - \delta/2|)\frac{(x - \delta/2)^2}{x(1 - x)} \le \epsilon_0$ for all $x \in [\delta/4, 1 - \delta/4]$. For any $a \in (0, 1/2]$ and $x \in (0, 1)$, we compute
\[
\frac{d}{dx}\frac{(x - a)^2}{x(1 - x)} \;=\; \frac{(x - a)\big(x(1 - 2a) + a\big)}{x^2(1 - x)^2}.
\]
Because $x(1 - 2a) + a > 0$ on $(0, 1)$, this derivative has the same sign as $x - a$. Thus $\psi'(y)(y - 1/2) > 0$ for $y \neq 1/2$ and $\phi'(x)(x - \delta/2) > 0$ for $x \neq \delta/2$, while both functions diverge as their arguments tend to $0$ or $1$. Setting $F(x, y) := \phi(x) + \psi(y)$ therefore gives a smooth proper function on $(0, 1)^2$ whose only critical point is $p_0$. On the disk $\{|(x, y) - p_0| < \delta/8\}$, both $\chi$ and $\rho$ vanish, so $F(x, y) = c_0|(x, y) - p_0|^2$.

For each $t > 0$, let $U_t := \{(x, y) \in (0, 1)^2 : F(x, y) < t\}$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item Since $\phi(x) \ge \int_{\delta/2}^x \rho(s)\,ds \ge x - 3\delta/4$ on $[3\delta/4, 1)$, every $(x, y) \in U_t$ satisfies $\phi(x) < t$ and hence $x < t + 3\delta/4$ (trivially also if $x < 3\delta/4$). Thus $U_t \subset (0, t + 3\delta/4) \times (0, 1)$ for all $t > 0$.
\item On $[3\delta/4, 1 - \delta/4]$, $\int_{\delta/2}^x \rho(s)\,ds \le x - 3\delta/4 + \epsilon_0$, so $\phi(x) \le x - 3\delta/4 + 2\epsilon_0$ (and $\phi(x) \le 2\epsilon_0$ on $[\delta/4, 3\delta/4]$). Hence for every $t \in [3\epsilon_0,\, 1 - \delta + 3\epsilon_0]$, every point of the rectangle $[\delta/4,\; t + 3\delta/4 - 3\epsilon_0] \times [\delta/4,\; 1 - \delta/4]$ satisfies $\phi(x) \le t - \epsilon_0$ and $\psi(y) \le \epsilon_0$, so $F(x, y) \le t$. Therefore
  \[
\operatorname{Area}(U_t) \;\ge\; \left(t + \frac{\delta}{2} - 3\epsilon_0\right)\left(1 - \frac{\delta}{2}\right) \;=\; t + \frac{\delta}{2}(1 - t) - \frac{\delta^2}{4} - 3\epsilon_0\left(1 - \frac{\delta}{2}\right) \;>\; t + \frac{\delta^2}{8} \;>\; t.
\]
\end{itemize}

Set $A(t) := \operatorname{Area}(U_t)$ for $t \ge 0$. Because $F$ is regular on $(0, 1)^2 \setminus \{p_0\}$, $A$ is $C^\infty$ on $(0, \infty)$ with $A'(t) = \oint_{\{F = t\}} \frac{ds}{|\nabla F|} > 0$; on $[0, c_0(\delta/8)^2)$ we have $A(t) = \frac{\pi}{c_0} t$ identically. Thus $H(x, y) := A(F(x, y))$ is globally $C^\infty$ on $(0, 1)^2$, equals $\pi|(x, y) - p_0|^2$ identically on $\{|(x, y) - p_0| < \delta/8\}$, and satisfies $\operatorname{Area}(\{H < a\}) = a$ for $0 < a < 1$ since $A(t)$ increases from $0$ to $1$ as $t$ increases from $0$ to infinity. For every $a \in (0, 1 - \delta]$, setting $t := A^{-1}(a)$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item if $t \ge 3\epsilon_0$, then since $A(1 - \delta + 3\epsilon_0) > 1 - \delta \ge a$ we have $t < 1 - \delta + 3\epsilon_0$ and thus $a = A(t) > t$, so $x < t + 3\delta/4 < a + \delta$ on $\{H \le a\}$;
\item if $t < 3\epsilon_0$, then $x < t + 3\delta/4 < 3\epsilon_0 + 3\delta/4 < \delta \le a + \delta$ on $\{H \le a\}$ (as $3\epsilon_0 = 3\delta^2/32 < \delta/4$).
\end{itemize}

Under the Hamiltonian convention $\iota_{X_H}(dx \wedge dy) = dH$, the vector field $X_H = (\partial_y H)\partial_x - (\partial_x H)\partial_y$ has exact period $T(a) = \frac{d}{da}\operatorname{Area}(\{H < a\}) = 1$ on every regular level curve $\{H = a\}$ for $0<a<1$ and generates clockwise rotation $(q, p) \mapsto e^{-2\pi i t}(q, p)$ around $p_0$ inside $\{|(x, y) - p_0| < \delta/8\}$. Let $\gamma(a) = (x_+(a), 1/2)$ ($x_+(a) > \delta/2$, $H(x_+(a), 1/2) = a$) parametrize the smooth horizontal ray from $p_0$ (smooth for $0<a<1$ since $\partial_x H(x, 1/2) > 0$), and define $\psi_{\delta, 1} : \overline{B^2(1 - \delta)} \hookrightarrow (0, 1)^2$ by
\[
\psi_{\delta, 1}\!\left(\sqrt{a/\pi}\,e^{2\pi i \theta}\right) \;:=\; \varphi_H^{-\theta}\big(\gamma(a)\big) \quad (a \in (0, 1 - \delta],\; \theta \in \mathbb{R}/\mathbb{Z}), \qquad \psi_{\delta, 1}(0) \;:=\; p_0.
\]
Near $z = 0$ (on $\{|z| < \delta/8\}$), $\psi_{\delta, 1}(z) = p_0 + z$ identically (hence $C^\infty$ at $0$). For $0<a\le 1-\delta$,
\[
\begin{aligned}
\psi_{\delta, 1}^*(dx \wedge dy)(\partial_a, \partial_\theta)
&\;=\; (dx \wedge dy)\big(d\varphi_H^{-\theta}\gamma'(a),\; -X_H(\varphi_H^{-\theta}\gamma(a))\big) \\
&\;=\; \iota_{X_H}(dx \wedge dy)\big(\gamma'(a)\big) \;=\; dH\big(\gamma'(a)\big) \;=\; 1,
\end{aligned}
\]
so $\psi_{\delta, 1}^*(dx \wedge dy) = da \wedge d\theta = \omega_0$ everywhere on $\overline{B^2(1 - \delta)}$, with $H(\psi_{\delta, 1}(z)) = \pi|z|^2$ and therefore $x(\psi_{\delta, 1}(z)) < \pi|z|^2 + \delta$.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Lemma 2.2 (Uniform Skinny-Ellipsoid Filling Threshold for 4D Convex Toric Families).}
\emph{Fix constants $0 < A_{\min} \le A_{\max}$, $B > 0$, and $r > 0$. Consider the family $\mathcal{F}(A_{\min}, A_{\max}, B, r)$ of all four-dimensional convex toric domains $X_\Omega \subset (\mathbb{C}^2, \omega_0)$ (in the sense of Cristofaro-Gardiner \cite[Definition 1.1]{CG19}) whose moment region $\Omega \subset \mathbb{R}_{\ge 0}^2$ has Euclidean area $A \in [A_{\min}, A_{\max}]$, head $b := \max_{(x, y) \in \Omega}(x + y) \le B$, and contains the triangle $\Delta(r) := \{(x, y) \in \mathbb{R}_{\ge 0}^2 : x + y \le r\}$. Then for every}
\[
0 \;<\; x_0 \;<\; \min\!\left(\frac{A_{\min}}{4 B},\;\; \frac{A_{\min}\, r}{4 B^2}\right)
\]
\emph{and every $X_\Omega \in \mathcal{F}(A_{\min}, A_{\max}, B, r)$ of area $A$, the ellipsoid $E^4(x_0,\, 2A/x_0)$ fills $X_\Omega$: for every $\lambda \in (0, 1)$, there exists a symplectic embedding $\lambda E^4(x_0, 2A/x_0) \hookrightarrow \operatorname{int}(X_\Omega)$.}

\noindent\textbf{Proof.} Let $X = X_\Omega \in \mathcal{F}(A_{\min}, A_{\max}, B, r)$ have area $A$ and weight expansion $(b; b_1, b_2, \dots)$ in the sense of \cite[\S2.2 and Appendix~A]{CG19}, where $b \le B$ is the head and $b_i > 0$ are the negative weights. Disjoint area subtraction of the negative-weight triangles inside $\Delta(b) \setminus \Omega$ yields $\frac{1}{2}\sum_i b_i^2 \le \frac{1}{2}b^2 - A$, i.e. $\sum_i b_i^2 \le b^2 - 2A$.

The $j$-th ECH capacity of a $4$-ball $B^4(u)$ is $c_j(B^4(u)) = u d$, where $d \ge 0$ satisfies $\frac{d(d+1)}{2} \le j < \frac{(d+1)(d+2)}{2}$, so $d^2 \le 2j < (d+2)^2$ and therefore $u(\sqrt{2j} - 2) \le c_j(B^4(u)) \le u\sqrt{2j}$ for all $j \ge 0$. By the disjoint-union formula for ECH capacities and the Cauchy--Schwarz inequality, for every $l \ge 0$:
\[
\begin{aligned}
c_l\!\left(\bigsqcup_i B^4(b_i)\right)
&\;=\; \max_{\sum l_i = l} \sum_i c_{l_i}(B^4(b_i)) \;\le\; \max_{\sum l_i = l} \sum_i b_i \sqrt{2 l_i} \\
&\;\le\; \sqrt{\left(\sum_i b_i^2\right)\!\left(\sum_i 2 l_i\right)} \;\le\; \sqrt{2 l (b^2 - 2A)}.
\end{aligned}
\]
Applying Cauchy--Schwarz once more to the vectors $(\sqrt{2A}, \sqrt{b^2 - 2A})$ and $(\sqrt{2j}, \sqrt{2l})$ gives
\[
2\sqrt{A j} + \sqrt{2l(b^2 - 2A)} \;\le\; \sqrt{\big(2A + (b^2 - 2A)\big)(2j + 2l)} \;=\; b\sqrt{2(j + l)}
\]
for every integer $l \ge 0$. Substituting into \cite[Appendix A, eq. (A.1) and Theorem A.1]{CG19} and using $b \le B$ yields
\[
\begin{aligned}
c_j(X) &\;=\; \inf_{l \ge 0}\!\left\{ c_{j+l}(B^4(b)) - c_l\!\left(\bigsqcup_i B^4(b_i)\right) \right\} \\
&\;\ge\; \inf_{l \ge 0}\!\left\{ b\sqrt{2(j+l)} - \sqrt{2l(b^2 - 2A)} \right\} - 2B \;\ge\; 2\sqrt{A j} - 2B
\end{aligned}
\]
for every $j \ge 0$.

Now let $E := E^4(x_0, y_0)$ with $y_0 := 2A/x_0$. Recall that $c_j(E) \le t$ if and only if $\mathcal{N}(t) := \#\{(m, n) \in \mathbb{Z}_{\ge 0}^2 : m x_0 + n y_0 \le t\} \ge j + 1$. Writing $N := \lfloor t/y_0 \rfloor$ and $t = (N + \theta)y_0$ ($\theta \in [0, 1)$), each row $0 \le n \le N$ contributes $\lfloor(t - n y_0)/x_0\rfloor + 1 > (t - n y_0)/x_0$ (and $\ge 1$ when $t = n y_0$), yielding
\[
\mathcal{N}(t) \;\ge\; \sum_{n=0}^N \frac{t - n y_0}{x_0} \;=\; \frac{(N+1)(2t - N y_0)}{2 x_0} \;=\; \frac{t^2/y_0 + t + (\theta - \theta^2)y_0}{2 x_0} \;\ge\; \frac{t^2}{4A} + \frac{t}{2 x_0}.
\]
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Large indices ($T := 2\sqrt{Aj} \ge 4B$):} Put $t := T - 2B \ge T/2 > 0$. Since $x_0 < \frac{A_{\min}}{4B} \le \frac{A}{4B}$,
  \[
\mathcal{N}(t) \;\ge\; \frac{(T - 2B)^2}{4A} + \frac{t}{2 x_0} \;=\; j - \frac{BT}{A} + \frac{B^2}{A} + \frac{t}{2 x_0} \;>\; j + T\!\left(\frac{1}{4 x_0} - \frac{B}{A}\right) \;>\; j.
\]
  As $\mathcal{N}(t)$ is an integer, $\mathcal{N}(t) \ge j + 1$, so $c_j(E) \le t = 2\sqrt{Aj} - 2B \le c_j(X)$.
\item \textbf{Bounded positive indices ($1 \le j < 4B^2 / A$):} Using the $j + 1$ points $(0, 0), \dots, (j, 0)$, $c_j(E) \le j x_0 < \frac{4 B^2}{A} x_0 < r$ by $x_0 < \frac{A_{\min} r}{4 B^2}$, whereas $\Delta(r) \subset \Omega$ gives $B^4(r) \subset X$ and $c_j(X) \ge c_1(B^4(r)) = r > c_j(E)$.
\item For $j = 0$, $c_0(E) = 0 = c_0(X)$.
\end{itemize}

Thus $c_j(E) \le c_j(X_\Omega)$ for all $j \ge 0$, and Cristofaro-Gardiner \cite[Theorem 1.2]{CG19} gives $\lambda E \hookrightarrow \operatorname{int}(X_\Omega)$ for every $\lambda \in (0, 1)$.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Lemma 2.3 (Exact Multi-Parameter $\mathbb{T}^k$-Suspension).}
\emph{Let $\Omega \subset \mathbb{R}_{\ge 0}^k$ be a domain, and let $\Phi_{\mathbf{s}} : U_{\mathbf{s}} \hookrightarrow V_{\mathbf{s}} \subset (\mathbb{R}^{2m}, \omega_0 = d\lambda_0)$ ($\mathbf{s} \in \Omega$) be a smooth $k$-parameter family of symplectic embeddings of contractible open sets $U_{\mathbf{s}}$. Assume this family admits a smooth primitive $\Phi_{\mathbf{s}}^*\lambda_0 = \lambda_0 + d_w G(\mathbf{s}, w)$, and define for $j = 1, \dots, k$}
\[
K_j(\mathbf{s}, w) \;:=\; \partial_{s_j} G(\mathbf{s}, w) - \lambda_0\big(\Phi_{\mathbf{s}}(w)\big)\big[\partial_{s_j}\Phi_{\mathbf{s}}(w)\big].
\]
\emph{Equip $\{(\mathbf{s}, \boldsymbol{\theta}, w) \in \Omega \times \mathbb{T}^k \times \mathbb{R}^{2m} : w \in U_{\mathbf{s}}\}$ with $\omega_0(w) + \sum_{j=1}^k ds_j \wedge d\theta_j$. Then the map}
\[
\Psi(\mathbf{s}, \boldsymbol{\theta}, w) \;:=\; \Big(\mathbf{s},\;\; \boldsymbol{\theta} - \mathbf{K}(\mathbf{s}, w) \bmod \mathbb{Z}^k,\;\; \Phi_{\mathbf{s}}(w)\Big)
\]
\emph{is a global injective exact symplectic embedding into $\{(\mathbf{s}, \boldsymbol{\theta}, w) : w \in V_{\mathbf{s}}\}$ satisfying}
\[
\Psi^*\!\left(\lambda_0(z) + \sum_{j=1}^k s_j\,d\theta_j\right) \;=\; \lambda_0(w) + \sum_{j=1}^k s_j\,d\theta_j + d\!\left(G(\mathbf{s}, w) - \sum_{j=1}^k s_j K_j(\mathbf{s}, w)\right).
\]

\emph{When $\Phi_{\mathbf{s}}$ and $G$ depend only on the scalar sum $t = \sum_{j=1}^k s_j$, we have $K_j = K(t, w)$ for every $j$. In complex coordinates $z_j = \sqrt{s_j/\pi}\,e^{2\pi i\theta_j}$, the map takes the form}
\[
\Psi(w, z_1, \dots, z_k) \;=\; \Big(\Phi_t(w),\;\; z_1 e^{-2\pi i K(t, w)},\; \dots,\; z_k e^{-2\pi i K(t, w)}\Big).
\]
\emph{It obeys $\Psi^*\lambda_0 = \lambda_0 + d(G - t K)$, and it stays $C^\infty$-smooth across every coordinate hyperplane $\{z_j = 0\}$ whenever $\Phi_t$ and $G$ are smooth in $(t, w)$ down to $t = 0$.}

\noindent\textbf{Proof.} With $z = \Phi_{\mathbf{s}}(w)$, the chain rule gives $dz = d_w\Phi_{\mathbf{s}} + \sum_{j=1}^k (\partial_{s_j}\Phi_{\mathbf{s}})\,ds_j$. Using $d_w G = dG - \sum_{j=1}^k (\partial_{s_j} G)\,ds_j$, we compute
\[
\Psi^*\lambda_0(z) \;=\; (\Phi_{\mathbf{s}}^*\lambda_0)_w + \sum_{j=1}^k \lambda_0(\Phi_{\mathbf{s}}(w))[\partial_{s_j}\Phi_{\mathbf{s}}(w)]\,ds_j \;=\; \lambda_0(w) + dG - \sum_{j=1}^k K_j\,ds_j.
\]
For the angular part, expanding the differential gives
\[
\sum_{j=1}^k s_j\,d(\theta_j - K_j) \;=\; \sum_{j=1}^k s_j\,d\theta_j - d\!\left(\sum_{j=1}^k s_j K_j\right) + \sum_{j=1}^k K_j\,ds_j.
\]
Adding the two identities cancels $\sum_{j=1}^k K_j\,ds_j$, leaving
\[
\Psi^*\!\left(\lambda_0(z) + \sum_{j=1}^k s_j\,d\theta_j\right)
\;=\; \lambda_0(w) + \sum_{j=1}^k s_j\,d\theta_j + d\!\left(G - \sum_{j=1}^k s_j K_j\right)
\]
with no $ds_i \wedge ds_j$ terms.

At any fixed $(\mathbf{s}, w)$, the map $\Psi$ fixes $\mathbf{s}$, embeds the $\mathbf{s}$-slice by $\Phi_{\mathbf{s}}$, and translates angles via $\boldsymbol{\theta} \mapsto \boldsymbol{\theta} - \mathbf{K}(\mathbf{s}, w)$. Injectivity of $\Psi$ follows. If $\Phi_{\mathbf{s}}$ and $G$ depend only on $t = \sum_{j=1}^k \pi|z_j|^2$, then $t$ is smooth on $\mathbb{C}^k$ and each factor $z_j e^{-2\pi i K(t, w)}$ stays smooth across $\{z_j = 0\}$.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Corollary 2.4 (Exact Coning Without Stubs).}
\emph{Let $\Phi_s : U_s \hookrightarrow V_s \subset (\mathbb{C}^m, \omega_0)$ ($s \in [0, s_*]$, or a single map without $s$) be a smooth family of symplectic embeddings of contractible open domains. Assume each map admits a smooth primitive $\Phi_s^*\lambda_0 = \lambda_0 + d_w G_s(w)$, and let $a(s) > 0$ be smooth. Fix $\rho \in (0, 1)$, and set $\sigma := \pi|z_{m+1}|^2$ and $f_s(\sigma) := 1 - \sigma/a(s)$. Then the map}
\[
\widetilde{\Phi}_s(w, z_{m+1}) \;:=\; \left(\sqrt{f_s(\sigma)}\,\Phi_s\!\left(\frac{w}{\sqrt{f_s(\sigma)}}\right),\;\; z_{m+1}\,e^{\frac{2\pi i}{a(s)} G_s(w/\sqrt{f_s(\sigma)})}\right)
\]
\emph{defines a smooth family of exact symplectic embeddings from the shrunken cone $\{(w, z_{m+1}) : \sigma \le \rho\,a(s),\; w/\sqrt{f_s(\sigma)} \in U_s\}$ into $\{(z, z_{m+1}) : \sigma < a(s),\; z/\sqrt{f_s(\sigma)} \in V_s\}$. Its explicit $C^\infty$-smooth primitive is}
\[
\widetilde{\Phi}_s^*\lambda_0 - \lambda_0 \;=\; d_{w, z_{m+1}}\!\left(G_s\!\left(\frac{w}{\sqrt{f_s(\sigma)}}\right)\right).
\]

\emph{Suppose next that $U \subset \mathbb{C}^m$ is star-shaped around $0$, and that $\Phi$ is defined on a contractible open neighborhood of $\lambda U$ ($\lambda \in (0, 1)$) with image in $\operatorname{int}(V)$. For any $\rho \in (\lambda, 1)$, the formula above gives a smooth exact symplectic embedding $\widetilde{\Phi} : \lambda\,\mathcal{C}(U; a) \hookrightarrow \operatorname{int}(\mathcal{C}(V; a))$. This embedding holds up to and including the closed tip $\sigma = \lambda a$.}

\noindent\textbf{Proof.} With $s$ fixed, write $u := w/\sqrt{f_s(\sigma)}$ and consider the rescaled family $\Psi_\sigma(w) := \sqrt{f_s(\sigma)}\,\Phi_s(u)$. We apply Lemma~2.3 in the single parameter $\sigma = \pi|z_{m+1}|^2$. Because $\lambda_0$ is homogeneous of degree $2$, the pullback primitive is $\Psi_\sigma^*\lambda_0 - \lambda_0 = d_w(f_s(\sigma) G_s(u))$.

Differentiating in $\sigma$ gives
\[
\partial_\sigma \Psi_\sigma(w) \;=\; \frac{f_s'}{2\sqrt{f_s}}\,\Phi_s(u) + \sqrt{f_s}\,d\Phi_s(u)[\partial_\sigma u].
\]
Because $\partial_\sigma u = -\frac{f_s'}{2 f_s}\,u$ is radial, both $\lambda_0(\Phi_s(u))[\Phi_s(u)]$ and $\lambda_0(u)[\partial_\sigma u]$ vanish. Evaluating $\lambda_0(\Psi_\sigma)$ on $\partial_\sigma \Psi_\sigma$ therefore simplifies to
\[
\lambda_0(\Psi_\sigma)[\partial_\sigma \Psi_\sigma] \;=\; f_s(\sigma)\,(\Phi_s^*\lambda_0)_u[\partial_\sigma u] \;=\; f_s(\sigma)\big(\lambda_0(u) + d_u G_s\big)[\partial_\sigma u] \;=\; f_s(\sigma)\,d_u G_s[\partial_\sigma u].
\]
This cancels the chain-rule term in $\partial_\sigma\big(f_s(\sigma) G_s(u)\big) = f_s'(\sigma) G_s(u) + f_s(\sigma)\,d_u G_s[\partial_\sigma u]$, leaving
\[
K(\sigma, w) \;=\; f_s'(\sigma)\,G_s(u) \;=\; -\frac{1}{a(s)}\,G_s(u).
\]

By Lemma~2.3, the resulting primitive is $f_s(\sigma) G_s(u) - \sigma K(\sigma, w) = G_s(u)$. On $\{\sigma \le \rho\,a(s)\}$, we have $f_s(\sigma) \ge 1 - \rho > 0$, so this primitive is smooth in $(w, z_{m+1}, s)$. On the closed shrunken cone $\lambda\,\mathcal{C}(U; a)$, the inequalities $\sigma \le \lambda a < \rho a$ and $f(\sigma) = 1 - \sigma/a \ge 1 - \sigma/(\lambda a)$ hold. Every point therefore maps $u = w/\sqrt{f(\sigma)}$ into $\lambda U$, staying inside the open domain of $\Phi$. This includes the tip $\sigma = \lambda a$, where $w = 0 \in \lambda U$.\nolinebreak\quad$\square$

\section{Proof of Theorems 1A, 1B, and 1C (All Closed Connected Irrational Symplectic Manifolds in \texorpdfstring{$2n \ge 4$}{2n >= 4})}

Our proof of Theorems~1A--1C avoids building higher-dimensional symplectic ribbon complexes. Instead, we adapt the volume-adjustment scheme introduced in dimension four by Buse, Hind, and Opshtein \cite[\S5]{BHO16}. To prove Theorem~1C, we decompose $(M^{2n}, \omega)$ into finitely many disjoint ellipsoids whose volume vector varies freely across an open neighborhood of a central vector $\mathbf{v}^0$. Throughout this neighborhood, all ellipsoid axes stay inside a fixed compact set $\mathcal{K} \subset (0, \infty)^n$. Rounding $K v_i^0 / V$ to integers adjusts each piece to an exact multiple of $V/K$. The uniform ellipsoid-embedding bound of Buse and Hind \cite[Theorem 3.1 and Lemma 4.2]{BH13} then packs all $N$ pieces with scaled copies of $D$.

\subsection{Redundant \texorpdfstring{$2^b$}{2b}-Box Arrangement, Simultaneous Transversality, Connectivity, and One-Shot Regularization}

Let $(M^{2n}, \omega)$ be a closed connected symplectic manifold ($n \ge 2$). Since $\int_M \omega^n > 0$, the second Betti number $b := b_2(M) = \dim H^2(M; \mathbb{R})$ is at least $1$. Identify $H^2(M; \mathbb{Z})/\mathrm{tors} \cong \mathbb{Z}^b \subset \mathbb{R}^b \cong H^2(M; \mathbb{R})$ and write $u := [\omega] \in \mathbb{R}^b$. Choose closed $2$-form representatives $\beta_1, \dots, \beta_b \in \Omega^2(M)$ of the lattice basis $e_1, \dots, e_b$ of $\mathbb{Z}^b$. We also fix an $\omega$-compatible almost-complex structure $J$ on $M$ with Riemannian metric $g(\cdot, \cdot) = \omega(\cdot, J\cdot)$.

\medskip\noindent\textbf{Lemma 3.1 ($2^b$-Box Redundant Weight Distribution).}
\emph{Fix integers $M_0 \ge 200 n b$ and $L \ge 100 n^2$. For any large integer $d \ge 1$, pick a nearest lattice point $q_0 \in \mathbb{Z}^b$ to $d u$, so $\delta := d u - q_0 \in [-1/2, 1/2]^b$. Define the $2^b$ integral box corners}
\[
c_a \;:=\; q_0 + M_0 \sigma_a \in \mathbb{Z}^b, \qquad \sigma_a \in \{-1, +1\}^b \quad (a = 1, \dots, 2^b).
\]
\emph{Put $p := (2^b L d)^{-1}$ and assign $L$ distinct indices to each corner class $c_a$. This produces $N_{\mathrm{tot}} := 2^b L$ indices $j \in \{1, \dots, N_{\mathrm{tot}}\}$ with class $c(j) := c_{a(j)}$. Then:}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{The product barycentric weights $t_a := \prod_{r=1}^b \!\left(\frac{1}{2} + \sigma_{a, r}\frac{\delta_r}{2 M_0}\right) > 0$ satisfy $\sum_{a=1}^{2^b} t_a = 1$, $\sum_{a=1}^{2^b} t_a c_a = d u$, and $|2^b t_a - 1| < \frac{1}{100 n}$ for every $a$.}
\item \emph{Take any subset $I \subset \{1, \dots, N_{\mathrm{tot}}\}$ with $|I| \le n$, any $P \subset \{1, \dots, N_{\mathrm{tot}}\} \setminus I$ with $|P| \le 3$, and any weights $w_j \in [p/2, 2p]$ for $j \in P$. Dividing each class $a$'s remaining weight $(t_a/d) - \sum_{j \in P,\, a(j) = a} w_j$ equally among its unused indices $\{j \notin I \cup P : a(j) = a\}$ gives positive weights $w_j$ ($j \notin I$) satisfying}
  \[
[\omega] \;=\; \sum_{j \notin I} w_j\, c(j) \qquad \text{and} \qquad \left|\frac{w_j}{p} - 1\right| \;<\; \frac{1}{10 n} \quad \forall\, j \notin I \cup P.
\]
\end{enumerate}

\noindent\textbf{Proof.} Writing $\delta_r = (1 - \lambda_r)(-M_0) + \lambda_r(+M_0)$ with $\lambda_r = \frac{1}{2} + \frac{\delta_r}{2 M_0}$ gives $\sum_a t_a = 1$ and $\sum_a t_a c_a = q_0 + \delta = d u$. Because $|\delta_r| \le 1/2$ and $M_0 \ge 200 n b$, we obtain
\[
|2^b t_a - 1| \;=\; \left|\prod_{r=1}^b\left(1 + \frac{\sigma_{a,r}\delta_r}{M_0}\right) - 1\right| \;\le\; \left(1 + \frac{1}{400 n b}\right)^b - 1 \;<\; \frac{1}{100 n}.
\]

For~(2), each class $a$ carries total weight $t_a / d = (2^b t_a) L p \in [(1 - \frac{1}{100n})Lp,\; (1 + \frac{1}{100n})Lp]$. Even if all deleted indices in $I$ ($|I| \le n$) and all prescribed indices in $P$ ($|P| \le 3$) fall inside one class $a$, the unused count $L'$ still obeys $L - n - 3 \le L' \le L$. Meanwhile, the remaining weight $W'$ lies in $[(1 - \frac{1}{100n})Lp - 6p,\; (1 + \frac{1}{100n})Lp]$. Because $L \ge 100 n^2$, we have
\[
\left|\frac{W'/L'}{p} - 1\right| \;\le\; \frac{\frac{1}{100n} L + n + 9}{L - n - 3} \;<\; \frac{1}{10 n}.
\]
Summing over all $2^b$ classes recovers $\sum_{j \notin I} w_j c(j) = \sum_{a=1}^{2^b} (t_a/d) c_a = u = [\omega]$.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Proposition 3.2 (Simultaneous Estimated Transversality for the $2^b L$-Bundle Arrangement).}
\emph{Lift each lattice corner $c_a \in H^2(M; \mathbb{Z})/\mathrm{tors}$ to an integral class $\tilde{c}_a \in H^2(M; \mathbb{Z})$, and let $L_{d, a} \to M$ be a complex line bundle with $c_1(L_{d, a}) = \tilde{c}_a$. For $d \gg 1$, each $L_{d, a}$ admits a Hermitian metric and connection of curvature $-2\pi i(d\omega + \eta_a)$, with $|\nabla^r \eta_a|_g \le C_r$ independent of $d$. The orthogonal direct sum $E_d := \bigoplus_{a=1}^{2^b} L_{d, a}^{\oplus L}$ then admits an asymptotically $J$-holomorphic section $\sigma_d = (s_1, \dots, s_{N_{\mathrm{tot}}})$ whose zero loci $\Sigma_j := s_j^{-1}(0)$ ($j = 1, \dots, N_{\mathrm{tot}}$) form a smooth positive normal-crossings symplectic divisor $\mathcal{D} := \bigcup_{j=1}^{N_{\mathrm{tot}}} \Sigma_j$ satisfying:}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{$\operatorname{PD}_M[\Sigma_j] = c(j)$ in $H^2(M; \mathbb{R})$, and $\omega \in \mathrm{Symp}^+(M, \mathcal{D})$ in the sense of \cite[Definition 2.1]{TMZ18};}
\item \emph{for every $I \subset \{1, \dots, N_{\mathrm{tot}}\}$ with $|I| \ge n + 1$, $\Sigma_I := \bigcap_{j \in I} \Sigma_j = \emptyset$;}
\item \emph{there are constants $\eta, \eta_0 > 0$ independent of $d$ such that every $\Sigma_I$ with $1 \le |I| \le n$ is nonempty. At every $x \in M$ where the subtuple norm satisfies $|\sigma_{d, I}(x)| < \eta_0$, the tuple covariant differential $D\sigma_{d, I}(x)$ admits a uniform right inverse of norm at most $\eta^{-1}$ in the rescaled metric $g_d := d\, g$.}
\end{enumerate}

\noindent\textbf{Proof.} Expanding $c_a - d u = M_0 \sigma_a - \delta = \sum_{r=1}^b \kappa_{a, r} e_r$ gives coefficients with $|\kappa_{a, r}| \le M_0 + 1/2$. Put $\eta_a := \sum_{r=1}^b \kappa_{a, r} \beta_r$. Then $[d\omega + \eta_a] = c_a = c_1(L_{d, a})_{\mathbb{R}}$, and the bounds $|\nabla^r \eta_a|_g \le C_r(M, \omega, M_0)$ are independent of $d$. By Chern--Weil theory, $L_{d, a}$ carries a Hermitian metric and compatible connection of curvature $F_{d, a} = -2\pi i(d\omega + \eta_a)$. For all $r \ge 0$ and large $d$, this curvature satisfies
\[
i F_{d, a}(v, Jv) \ge \pi d\, g(v, v),
\qquad
\sup |F_{d, a}^{0, 2}|_g = O(1) \le d^{1/2},
\qquad
\sup |\nabla^r F_{d, a}|_g = O(d).
\]
With the orthogonal direct-sum metric and connection, $E_d = \bigoplus_{a=1}^{2^b} L_{d, a}^{\oplus L}$ forms an asymptotically very ample, locally splittable sequence of bundles over $(M, J)$ in the sense of Auroux \cite[Definitions 2.1--2.3]{Aur01}, with $c_d = \pi d \to \infty$.

We stratify $J^0 E_d = E_d$ by the finite collection $\mathcal{S}_d := \{S_I : \emptyset \neq I \subset \{1, \dots, N_{\mathrm{tot}}\}\}$, where
\[
S_I \;:=\; \{v \in E_d : v_j = 0 \iff j \in I\}.
\]
In Auroux's local asymptotically holomorphic reference frames \cite[\S2, p. 6]{Aur01}, $S_I$ is cut out by $v_j = 0$ ($j \in I$) and preserved by diagonal frame changes. Thus $\mathcal{S}_d$ is an asymptotically holomorphic finite Whitney stratification \cite[Definition 3.2]{Aur01} with fixed stratum count $2^{N_{\mathrm{tot}}} - 1$.

We apply \cite[Theorem 1.1]{Aur01} to one subtuple $\sigma_{d, I}$ ($1 \le |I| \le N_{\mathrm{tot}}$) at a time, starting from $s_d \equiv 0$ with $r = 0$ and $\delta = 1$. At each step, we perturb only the summands in $I$ while keeping the $C^1(g_d)$-norm below half of all earlier transversality margins. The output is an asymptotically $J$-holomorphic section $\sigma_d = (s_1, \dots, s_{N_{\mathrm{tot}}})$ that is $\eta$-transverse to the zero section of each $\sigma_{d, I}$ \cite[Definition 3.3]{Aur01}, for uniform constants $\eta, \eta_0 > 0$ and all large $d$.

When $|I| \ge n + 1$, we have $\operatorname{codim}_{\mathbb{R}}(S_I) = 2|I| > 2n$, so surjectivity is impossible. By \cite[Definition 3.3]{Aur01}, this forces $|\sigma_{d, I}| \ge \eta_0$ everywhere, giving $\Sigma_I = \emptyset$. When $1 \le |I| \le n$, every point with $|\sigma_{d, I}(x)| < \eta_0$ admits a right inverse $R_I$ of $D\sigma_{d, I}(x)$ with $g_d$-norm at most $\eta^{-1}$.

Because $|\bar{\partial}_J s_j|_{g_d} = O(d^{-1/2})$, each tangent space $T_p\Sigma_j$ stays $O(d^{-1/2})$-close to the $J$-complex hyperplane $\Pi_j := \ker(\partial_J s_j(p))$. Every intersection $\bigcap_{j \in I} \Pi_j$ is $\omega$-symplectic with matching orientation, so taking $d \gg \eta^{-2}$ gives $\omega \in \mathrm{Symp}^+(M, \mathcal{D})$ in \cite[Definition 2.1]{TMZ18}. Finally,
\[
\int_M \left(\prod_{j \in I} c(j)\right) \wedge \omega^{n-|I|}
\;=\; d^{|I|}\int_M \omega^n + O(d^{|I|-1}) \;>\; 0
\]
for large $d$. Every stratum $\Sigma_I$ ($1 \le |I| \le n$) is therefore nonempty.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Proposition 3.3 (Levi-Form Connectivity Down Through Surfaces).}
\emph{For all sufficiently large $d$, every stratum $\Sigma_I$ ($0 \le |I| \le n - 1$, real dimension $2(n - |I|) \ge 2$) is connected.}

\noindent\textbf{Proof.} We induct on $|I| = 0, 1, \dots, n - 1$. The base case $|I| = 0$ ($\Sigma_\emptyset = M$) holds by hypothesis. Now suppose $|I| \le n - 2$ and write $Y := \Sigma_I$. By induction, $Y$ is connected of complex dimension $l := n - |I| \ge 2$. Given any $j \notin I$, put $s := s_j|_Y$ and $Z := s^{-1}(0) = \Sigma_{I \cup \{j\}}$.

In local unitary frames, let $D := D\sigma_{d, I} : TM|_Y \to \bigoplus_{r \in I} L_{d, a(r)}|_Y$ denote the covariant derivative of the defining tuple of $Y$. Proposition~3.2 gives $D D^* \ge \eta^2 \mathrm{Id}$ in $g_d$, while $|\nabla D|_{g_d} = O(1)$, $|D^{0, 1}|_{C^1(g_d)} = O(d^{-1/2})$, and $|\nabla J|_{g_d} = O(d^{-1/2})$. The $g_d$-orthogonal projection $P_Y := \mathrm{Id} - D^*(D D^*)^{-1} D : TM|_Y \to TY$ therefore commutes with $J$ up to $O(d^{-1/2})$ in $C^1(g_d)$.

The operator $A := P_Y J P_Y|_{TY}$ is skew-adjoint in $g_d|_Y$ and obeys $A^2 = -\mathrm{Id} + O(d^{-1/2})$ in $C^1(g_d)$. Its polar factor $J_Y := A(-A^2)^{-1/2}$ is an exact $g_d|_Y$-compatible almost-complex structure on $Y$ with $|J_Y - J|_{C^1(g_d)} = O(d^{-1/2})$, so $|\bar{\partial}_{J_Y} s|_{C^1(g_d)} = O(d^{-1/2})$. Whenever a point of $Y$ satisfies $|s| < \eta_0$, we also have $|\sigma_{d, I \cup \{j\}}| = |s| < \eta_0$. Restricting a right inverse of $D\sigma_{d, I \cup \{j\}}$ from Proposition~3.2(3) to vectors vanishing along $I$ makes $Ds$ uniformly surjective on $\{|s| < \eta_1\} \subset Y$, where $\eta_1 := \eta_0 / 2$.

On $Y \setminus Z$, consider $f := \log|s|^2$. In a local unit frame $e$ of $L_{d, a(j)}$ with connection $1$-form $i\beta$, the curvature is $F = i\,d\beta = -2\pi i(d\omega + \eta_a)$, so $d\beta = -2\pi(d\omega + \eta_a)$. Writing $s = |s|e^{i\phi}\,e$ and $\alpha := d\phi + \beta$ gives $\frac{\nabla s}{s} = \frac{1}{2}df + i\alpha$ and $d\alpha = -2\pi(d\omega + \eta_a)|_Y$. Dividing $\nabla s \circ J_Y = i\nabla s + O(d^{-1/2})$ by $s$ on $\{|s| \ge \eta_1\}$ and taking real parts gives
\[
\alpha \;=\; -\frac{1}{2}\, df \circ J_Y + O(d^{-1/2}) \qquad \text{in } C^1(g_d) \text{ on } \{|s| \ge \eta_1\}.
\]

At a critical point $p \in Y \cap \{|s| \ge \eta_1\}$ of $f$, take any $g_d$-unit vector $v \in T_p Y$. Extend $v$ and $J_Y v$ to local tangent fields $V, W$ on $Y$ whose intrinsic Levi-Civita derivatives vanish at $p$. Then $[V, W]_p = 0$, and every term involving $\nabla^{g_d|_Y} J_Y$ drops out at $p$ because $df_p = 0$. Evaluating at $p$ gives
\[
d(df \circ J_Y)(v, J_Y v) \;=\; V(df(J_Y W))_p - W(df(J_Y V))_p \;=\; -\operatorname{Hess}_f(v, v) - \operatorname{Hess}_f(J_Y v, J_Y v).
\]
Substituting $df \circ J_Y = -2\alpha + O(d^{-1/2})$ in $C^1(g_d)$ shows
\[
\operatorname{Hess}_f(v, v) + \operatorname{Hess}_f(J_Y v, J_Y v) \;=\; 2\, d\alpha(v, J_Y v) + O(d^{-1/2}) \;=\; -4\pi g_d(v, v) + O(d^{-1/2}) \;<\; 0
\]
for large $d$. The nonnegative eigenspace $E_{\ge 0} \subset T_p Y$ of $\operatorname{Hess}_f$ therefore satisfies $E_{\ge 0} \cap J_Y E_{\ge 0} = \{0\}$, which forces $\dim_{\mathbb{R}} E_{\ge 0} \le l$.

By compactness of $\{|s| \ge \eta_1\}$, a $C^2$-small Morse perturbation $\tilde{f}$ of $f$ supported inside $\{|s| > \eta_1\}$ adds no critical points outside a small neighborhood of the critical locus of $f$. At each critical point $p$ of $\tilde{f}$, the same negative trace bound gives $\dim_{\mathbb{R}} E_+ \le l$. Its Morse index is therefore $\lambda(p) = 2l - \dim_{\mathbb{R}} E_+ \ge l \ge 2$. Because $f$ has no critical points in $\{0 < |s| \le \eta_1\}$, the gradient flow of $-\nabla f$ identifies $\{|s| \le \eta_1\}$ with a smooth disk bundle over $Z$. Passing from $\{|s| \le \eta_1\}$ to $Y$ attaches only handles of index at least $2$, preserving $\pi_0$. Hence $\pi_0(Z) \xrightarrow{\sim} \pi_0(Y)$ is bijective, and $Z = \Sigma_{I \cup \{j\}}$ is connected.\nolinebreak\quad$\square$

\textbf{One-Shot Symplectic Regularization.} By Farajzadeh Tehrani, McLean, and Zinger \cite[Theorem 2.13]{TMZ18} (with $B = \{\mathrm{pt}\}$ on $(M^{2n}, \mathcal{D}, \omega)$), there is a smooth path $\omega_\tau := \omega + d\mu_\tau \in \mathrm{Symp}^+(M, \mathcal{D})$ ($\tau \in [0, 1]$, $\mu_0 = 0$) for which $\mathcal{D}$ admits an $\omega_1$-regularization \cite[Definition 2.12]{TMZ18}. Moser's stability theorem gives $(M^{2n}, \omega_1) \cong_{\mathrm{symp}} (M^{2n}, \omega)$, so we replace $\omega$ by $\omega_1$ once and for all. By \cite[Definition 2.12(1)]{TMZ18}, this top-level regularization restricts on every stratum $0 \le |I| \le n - 1$ to an $\omega_1|_{\Sigma_I}$-regularization of $\mathcal{D}_I := \bigcup_{j \notin I} (\Sigma_j \cap \Sigma_I)$ inside $(\Sigma_I, \omega_1|_{\Sigma_I})$. At every multiple intersection, it supplies compatible $\omega_1$-orthogonal product germs and Hermitian radii \cite[eq. (2.17) and Definition 2.12]{TMZ18}.

\subsection{Local Realization of Ordinary Pieces and Paired Cores}

Fix a stratum $X := \Sigma_I$ of real dimension $2k$ ($k = n - |I| \ge 2$) with induced symplectic form $\omega_X := \omega_1|_X$ and remaining hypersurfaces $H_j := \Sigma_j \cap X$ ($j \notin I$). Assume positive weights $w_j > 0$ are assigned so that $[\omega_X] = \sum_{j \notin I} w_j \operatorname{PD}_X[H_j]$. Set $\mathcal{D}_X := \bigcup_{j \notin I} H_j$ and $X^\circ := X \setminus \mathcal{D}_X$.

We work with finitely many pairwise disjoint compact \textbf{cores} inside $\mathcal{D}_X$, each of one of two types:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Ordinary (single) core:} a single ellipsoid $E \subset H_j^\circ$ strictly away from all $H_m$ ($m \neq j$).
\item \textbf{Paired core:} two ellipsoids $E_1 = E^{2k-2}(A, a_3, \dots, a_k) \subset H_i$ and $E_2 = E^{2k-2}(B, a_3, \dots, a_k) \subset H_j$ ($i \neq j$) whose arms avoid every other divisor $H_m$ ($m \notin \{i, j\}$). They meet the opposite divisor along the \textbf{same parametrized} $(2k-4)$-ellipsoid $U = E^{2k-4}(a_3, \dots, a_k) \subset (H_i \cap H_j)^\circ$, meaning $E_1 \cap H_j = E_2 \cap H_i = U$, with normal axes $A$ in $H_i$ and $B$ in $H_j$ orthogonal to $U$. When $k = 2$, $U = \{x_{ij}\}$ is a single point of volume $1$.
\end{itemize}

\medskip\noindent\textbf{Lemma 3.4 (Joint Product Chart and Relative Tubular Extension at a Paired Core).}
\emph{At a paired core $(E_1, E_2)$ crossing along $U \subset (H_i \cap H_j)^\circ$, work with slightly larger parametrized arms $E_1^+ \subset H_i$ and $E_2^+ \subset H_j$. Choose nested bases $U = U_{\mathrm{ret}} \Subset U_{\mathrm{mid}} \Subset U_{\mathrm{large}} \subset (H_i \cap H_j)^\circ$ that still avoid every $H_m$ ($m \notin \{i, j\}$). Using the $\omega_X$-regularization and $(S^1 \times S^1)$-equivariant Moser, fix a simultaneous symplectic product chart $\Phi_U : D^2(\varepsilon)_i \times D^2(\varepsilon)_j \times U_{\mathrm{large}} \hookrightarrow X$ around $U_{\mathrm{large}}$.}

\emph{Pick $\varepsilon' \in (0, \varepsilon)$ small enough that $\{0\} \times D^2(\varepsilon')_j \times U_{\mathrm{mid}} \subset E_1^+$ and $D^2(\varepsilon')_i \times \{0\} \times U_{\mathrm{mid}} \subset E_2^+$, and assume the parametrizations of $E_1^+$ and $E_2^+$ match the restrictions of $\Phi_U$ on these overlaps. Then on the retained cores $E_1 \subset E_1^+$ and $E_2 \subset E_2^+$ (ending over $U_{\mathrm{ret}}$), $\Phi_U$ extends to a symplectic embedding}
\[
\mathcal{U}_{ij} \;:=\; \big(D^2(\varepsilon_1)_i \times E_1\big) \;\cup\; \big(D^2(\varepsilon_1)_j \times E_2\big) \;\cup\; \big(D^2(\varepsilon_1)_i \times D^2(\varepsilon_1)_j \times U_{\mathrm{ret}}\big) \;\hookrightarrow\; X
\]
\emph{matching $\omega_{\mathrm{std}} = dR_i \wedge d\theta_i + dR_j \wedge d\theta_j + \omega_{\mathrm{std}}(z')$. The two arms stay disjoint away from the overlap.}

\noindent\textbf{Proof.} Over the contractible set $E_1 \subset E_1^+ \subset H_i$, the symplectic normal bundle $(TH_i)^{\omega_X}|_{E_1}$ has rank $2$. The chart $\Phi_U$ already frames this bundle over the contractible overlap $W_1 := (D^2(\varepsilon')_j \times U_{\mathrm{mid}}) \cap E_1 \supset U_{\mathrm{ret}}$. Extending this frame over $E_1$ and exponentiating compatibly with $\Phi_U$ on $D^2(\varepsilon_2)_i \times W_1$ produces a tubular embedding $\Psi_1 : D^2(\varepsilon_2)_i \times E_1 \hookrightarrow X$ satisfying
\[
\Psi_1^*\omega_X - \omega_{\mathrm{std}} \;=\; 0
\qquad \text{along } (\{0\} \times E_1) \cup (D^2(\varepsilon_2)_i \times W_1).
\]

By the fiberwise radial homotopy $(z_i, x) \mapsto (t z_i, x)$, we obtain a primitive $\alpha_1$ with $d\alpha_1 = \Psi_1^*\omega_X - \omega_{\mathrm{std}}$. This $1$-form vanishes to order $O(|z_i|^2)$ along $\{z_i = 0\}$ and vanishes on $D^2(\varepsilon_2)_i \times W_1$. Moser's isotopy therefore fixes $\{z_i = 0\} = E_1$ pointwise and acts as the identity on $D^2(\varepsilon_3)_i \times W_1$. Repeating this argument on $E_2 \subset E_2^+ \subset H_j$ gives the second tubular arm. Shrinking the normal radii away from the overlap keeps the two arms disjoint outside the common germ.\nolinebreak\quad$\square$

\medskip\noindent\textbf{Lemma 3.5 (Global Forward-Complete Liouville Primitive on $X^\circ$).}
\emph{For any finite collection of pairwise disjoint compact cores (single or paired) with symplectic product charts as in Lemma 3.4, there exists a global primitive $\widetilde{\lambda}_X \in \Omega^1(X^\circ)$ with $d\widetilde{\lambda}_X = \omega_X$ such that:}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{On a smaller product tube around each single core in $H_j$, we have $\widetilde{\lambda}_X \equiv \lambda_j^0 := (R_j - w_j)d\theta_j + \lambda_{\mathrm{base}}$. On a smaller union neighborhood around each paired core $(E_1, E_2)$ in $H_i \cup H_j$, we have $\widetilde{\lambda}_X \equiv \lambda_{ij}^0 := (R_i - w_i)d\theta_i + (R_j - w_j)d\theta_j + \lambda_{\mathrm{base}}$;}
\item \emph{The contracting Liouville vector field $\widetilde{X}_{\mathrm{out}} := -X_{\widetilde{\lambda}_X}$ ($\iota_{\widetilde{X}_{\mathrm{out}}}\omega_X = -\widetilde{\lambda}_X$) is globally forward complete on $X^\circ$ and satisfies $(\Phi_{\widetilde{X}_{\mathrm{out}}}^t)^*\omega_X = e^{-t}\omega_X$ for all $t \ge 0$.}
\end{enumerate}

\noindent\textbf{Proof.} For each $j \notin I$, pick a Hermitian line bundle $(L_j, \nabla^{(j)})$ over $X$ with curvature $-2\pi i\,\eta_j$ representing $[\eta_j] = \operatorname{PD}_X[H_j]$, together with an oriented transverse defining section $s_j$ for $H_j = s_j^{-1}(0)$. Near each disjoint contractible core on $H_j$, deform $s_j$ by a homotopy of oriented normal frames and radial interpolation. On smaller tubes around those cores, $s_j$ then agrees with the normal coordinate $z_j$ in unitary frames while keeping $s_j^{-1}(0) = H_j$ and orientation intact. Because $L_i$ and $L_j$ are distinct bundles, paired cores on $H_i \cap H_j$ cause no conflict.

Let $\alpha_j$ be the connection $1$-form of $\nabla^{(j)}$ in the unit frame $s_j/|s_j|$ on $X \setminus H_j$, normalized modulo $1$ so that $d\alpha_j = -\eta_j$. Choosing $\gamma_X \in \Omega^1(X)$ with $d\gamma_X = \omega_X - \sum_{j \notin I} w_j \eta_j$, we define
\[
\lambda_X \;:=\; -\sum_{j \notin I} w_j \alpha_j + \gamma_X,
\qquad
\widetilde{\lambda}_X \;:=\; \lambda_X - \sum d(\chi F).
\]
On each contractible core chart, the angular singularities of $\lambda_X$ and $\lambda^0$ cancel. Their difference integrates to a smooth function $F$ across the axes with $\lambda_X - \lambda^0 = dF$. Here $\chi$ is a smooth compactly supported cutoff equal to $1$ on a smaller tube around the core.

Near any $r$-fold stratum $H_J = \bigcap_{j \in J} H_j$, we pass to an $\omega_X$-regularized chart where $\omega_X = \pi^*\omega_{H_J} + \sum_{l \in J} d(R_l(d\theta_l + \pi^*\beta_l))$ \cite[eq. (2.10)--(2.11)]{TMZ18}. Because $\pi_*(\partial_{\theta_j}) = 0$ and $\iota_{\partial_{\theta_j}}\pi^*d\beta_l = 0$, we obtain
\[
\dot{R}_j \;=\; dR_j(\widetilde{X}_{\mathrm{out}}) \;=\; \omega_X(\widetilde{X}_{\mathrm{out}}, \partial_{\theta_j}) \;=\; -\widetilde{\lambda}_X(\partial_{\theta_j})
\qquad (j \in J).
\]
Write $s_m(z) = A_m(z) z_m$ ($m \in J$) and let $D_m(z_{\neq m})$ be $A_m$ evaluated at $z_m = 0$, so $\det D_m > 0$ on compact sets while $\partial_{\theta_j} = 2\pi(x_j \partial_{y_j} - y_j \partial_{x_j}) = O(\sqrt{R_j})$. Then:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item for $m = j$, $\frac{1}{2\pi}\partial_{\theta_j}(\arg s_j) = \frac{\det D_j(z_{\neq j})}{|D_j(z_{\neq j}) e^{2\pi i\theta_j}|^2} + O(\sqrt{R_j}) \ge c_0 > 0$;
\item for $m \in J \setminus \{j\}$, $\partial_{\theta_j} s_m = (\partial_{\theta_j} A_m(z)) z_m = O(\sqrt{R_j}\sqrt{R_m})$ and $|s_m| \asymp \sqrt{R_m}$, so $\frac{|s_m||\partial_{\theta_j} s_m|}{|s_m|^2} = O(\sqrt{R_j})$;
\item the smooth forms $\gamma_X$, $\beta_m$, and $d(\chi F)$ evaluate to $O(\sqrt{R_j})$ on $\partial_{\theta_j}$.
\end{itemize}

It follows that $\dot{R}_j \ge c_1 w_j > 0$ near $H_J$ for all $j \in J$. By compatibility of Hermitian radii in \cite[eq. (2.17) and Definition 2.12]{TMZ18}, $R_j = \pi|z_j|^2$ agrees on overlaps with the global rescaled squared Hermitian norm $\rho_j$ of $H_j$. Covering each compact $H_j$ by finitely many regularized charts from deepest strata upward gives a threshold $\rho_0 > 0$ with $\dot{\rho}_j \ge c_2 w_j > 0$ on $\{0 < \rho_j \le \rho_0\}$. Compactness of $X$ then prevents any forward orbit of $\widetilde{X}_{\mathrm{out}}$ from crossing $\{\rho_j = \rho_0\}$ inward or reaching $\mathcal{D}_X$ in finite time.\nolinebreak\quad$\square$

\begin{figure}[t!]
\centering
\begin{tikzpicture}[scale=1.08, >=Stealth]
\begin{scope}[shift={(0,6.2)}]
  \node[anchor=west,font=\small\bfseries] at (-0.6, 4.95) {(a) Paired-core convex moment quadrilateral $Q$ (Proposition~3.6(2))};
  \fill[identFill!70] (0,0) -- (0,3.3) -- (2.4,2.0) -- (4.2,0) -- cycle;
  \draw[->,thick] (-0.3,0) -- (5.2,0) node[right,font=\footnotesize] {$R_i$};
  \draw[->,thick] (0,-0.3) -- (0,4.05) node[above,font=\footnotesize] {$R_j$};
  \draw[identGreen,line width=1.25pt] (0,0) -- (0,3.3) -- (2.4,2.0) -- (4.2,0) -- cycle;
  \draw[openGray,dashed,line width=0.75pt] (2.4,0) -- (2.4,2.0) -- (0,2.0);
  \draw[accentBlue,densely dotted,line width=0.9pt] (0,0) -- (2.4,2.0);
  \fill[identGreen] (0,3.3) circle (2.1pt) node[left,font=\footnotesize,text=black] {$(0,A)$};
  \fill[identGreen] (2.4,2.0) circle (2.3pt) node[above right,font=\footnotesize,text=black] {$(w_i, w_j)$};
  \fill[identGreen] (4.2,0) circle (2.1pt) node[below,font=\footnotesize,text=black] {$(B,0)$};
  \node[below,font=\footnotesize] at (2.4,-0.04) {$w_i$};
  \node[left,font=\footnotesize] at (-0.04,2.0) {$w_j$};
  \draw[->,accentBlue,line width=0.85pt] (1.18,1.88) -- (0.35,2.48);
  \draw[->,accentBlue,line width=0.85pt] (1.88,1.25) -- (2.82,0.45);
  \node[font=\scriptsize,text=accentBlue,align=center] at (0.76,1.46) {exit on $H_i$};
  \node[font=\scriptsize,text=accentBlue,align=center] at (1.55,0.34) {exit on $H_j$};
  \node[font=\footnotesize,text=identGreen!45!black,align=left,anchor=west] at (5.95,2.15) {\textbf{Convexity criterion:}\\[3pt]$\dfrac{w_i}{B} + \dfrac{w_j}{A} > 1$\\[6pt]Holds uniformly for:\\[2pt]$w_j < A < w_i + w_j$,\quad $w_i < B < w_i + w_j$\\[5pt]$\mathrm{Area}(Q) = \tfrac{1}{2}(w_i A + w_j B)$};
\end{scope}

\begin{scope}[shift={(0,0)}]
  \node[anchor=west,font=\small\bfseries] at (-0.6, 5.20) {(b) Non-inductive staircase splitting of $P_{\mathrm{prism}}(b,b) = [0,b] \times \Delta^2(b)$ ($n=3$, \S 5.2 Part~B)};
  \coordinate (v0) at (0.4, 0.4);
  \coordinate (v1) at (4.4, 0.4);
  \coordinate (v2) at (2.0, 1.65);
  \coordinate (w0) at (0.4, 3.4);
  \coordinate (w1) at (4.4, 3.4);
  \coordinate (w2) at (2.0, 4.55);

  \fill[identFill!65] (v0) -- (w0) -- (w1) -- (w2) -- cycle;
  \fill[openFill] (v0) -- (v1) -- (v2) -- (w2) -- (w1) -- cycle;

  \draw[openGray!80,dashed,line width=0.75pt] (v0) -- (v2) -- (v1);
  \draw[openGray!80,dashed,line width=0.75pt] (v2) -- (w2);
  \draw[openGray!90,line width=0.85pt] (v0) -- (v1) -- (w1);
  \draw[identGreen,line width=1.2pt] (v0) -- (w0) -- (w1) -- (w2) -- (w0);
  \draw[identGreen,line width=1.05pt] (v0) -- (w1);
  \draw[identGreen,dashed,line width=0.95pt] (v0) -- (w2);
  \draw[accentBlue,line width=1.05pt] (v1) -- (w2);

  \fill[black] (v0) circle (2pt) node[below left,font=\footnotesize] {$v_0$};
  \fill[black] (v1) circle (2pt) node[below right,font=\footnotesize] {$v_1$};
  \fill[black] (v2) circle (2pt) node[above left,font=\footnotesize] {$v_2$};
  \fill[identGreen] (w0) circle (2pt) node[left,font=\footnotesize,text=black] {$w_0$};
  \fill[identGreen] (w1) circle (2pt) node[right,font=\footnotesize,text=black] {$w_1$};
  \fill[identGreen] (w2) circle (2pt) node[above,font=\footnotesize,text=black] {$w_2$};

  \node[font=\scriptsize,text=identGreen!45!black,align=center] (s0lbl) at (-0.65, 2.25) {$S_0$\\($1$ copy)};
  \draw[->,identGreen!70!black,line width=0.7pt] (s0lbl.east) -- (0.78, 2.55);
  \node[font=\scriptsize,text=accentBlue,align=center] (s12lbl) at (5.45, 0.95) {$S_1 \cup S_2$\\($n{-}1$ copies)};
  \draw[->,accentBlue,line width=0.7pt] (s12lbl.west) -- (3.35, 1.55);
  \node[font=\footnotesize,text=black,align=left,anchor=west] at (6.45, 2.65) {\textbf{Unimodular straightening ($\forall\, r$):}\\[3pt]$S_r = \mathrm{conv}\{v_0,\dots,v_r,w_r,\dots,w_{n-1}\}$\\[4pt]First edge $w_r - v_r = b e_0$,\quad $\det A_r = \pm 1$\\[4pt]$(A_r^T)^{-1}$ has first row $(1,0,\dots,0)$,\\preserving open interval $\tilde{\theta}_0 \in (0,\mu^{-1})$};
\end{scope}
\end{tikzpicture}
\caption{Geometric mechanisms in Sections~3 and~5. (a) Forward Liouville sweep of a paired core along $H_i \cup H_j$ gives the convex moment quadrilateral $Q$ (Proposition~3.6(2)). Rays flow backward to exit on $H_i$ or $H_j$ across the diagonal $R_i/w_i = R_j/w_j$. (b) Exact non-inductive staircase triangulation of $P_{\mathrm{prism}}(b,b) = [0,b] \times \Delta^2(b)$ into $S_0$ (complement $D(\alpha(b-\pi|z|^2))$, $1$ ellipsoid) and $S_1 \cup S_2$ (cone $D(\alpha\pi|z|^2)$, $n-1$ ellipsoids). Every unimodular matrix $A_r \in \mathrm{GL}(n,\mathbb{Z})$ fixes the first column $e_0$, so $(A_r^T)^{-1}$ preserves the open interval angle $\tilde{\theta}_0$.}
\label{fig:geom}
\end{figure}

\medskip\noindent\textbf{Proposition 3.6 (Model Sweeps, Flow Conjugation, Slit Removal, and Convex-Quadrilateral Replacement).}
\emph{Under Lemma 3.5:}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{(Single core)} \emph{Over a single core $E = E^{2k-2}(a_1, \dots, a_{k-1}) \subset H_j^\circ$, the closure of the forward sweep of $E$ under $X^0$ ($\dot{R}_j = w_j - R_j$, $\dot{z}' = -z'/2$) is the exact $2k$-ellipsoid $E^{2k}(a_1, \dots, a_{k-1}, w_j)$ of volume $\frac{w_j}{k}\operatorname{Vol}_{2k-2}(E)$.}
\item \emph{(Paired core)} \emph{Consider a paired core $(E_1, E_2)$ in $H_i \cup H_j$ along $U = E^{2k-4}(a_3, \dots, a_k)$ whose normal axes $A, B$ satisfy}
  \[
w_j \;<\; A \;<\; w_i + w_j, \qquad w_i \;<\; B \;<\; w_i + w_j.
\]
  \emph{Under $X^0$ ($\dot{R}_i = w_i - R_i$, $\dot{R}_j = w_j - R_j$, $\dot{z}' = -z'/2$), the closure of the forward sweep of $E_1 \cup E_2$ is the conic join $\mathcal{C}(X_Q; a_3, \dots, a_k)$, where $Q \subset \mathbb{R}_{\ge 0}^2$ is the \textbf{convex} quadrilateral with vertices $(0,0), (0, A), (w_i, w_j), (B, 0)$ and strictly decreasing slanted edges. Its volume is}
  \[
\operatorname{Vol}_{2k}\big(\mathcal{C}(X_Q; a_3, \dots, a_k)\big) \;=\; \frac{w_i A + w_j B}{k(k - 1)}\,\operatorname{Vol}_{2k-4}(U) \;=\; \frac{w_i}{k}\operatorname{Vol}_{2k-2}(E_1) + \frac{w_j}{k}\operatorname{Vol}_{2k-2}(E_2).
\]
\item \emph{(Global disjoint realization and replacement)} \emph{On any compactly smaller model sweep avoiding the outer fixed set, define the flow-conjugation map $\Psi(p) := \Phi_{\widetilde{X}_{\mathrm{out}}}^T(\Phi_{X^0}^{-T}(p))$. Here $T$ is chosen locally just short of the backward exit time $t_*$, and $\Psi$ matches the product chart along the axes. Then $\Psi$ is a well-defined smooth symplectic embedding into $X$, pairwise disjoint across all distinct cores. For every piece not keeping a zero section, composing with Lemma 2.1(2)'s disk-to-slit map ($R_{\mathrm{new}} < R_{\mathrm{old}} + \eta$ on compact cores) removes the exposed normal axis, or both axes on a paired core. Finally, Lemma 2.2 and Corollary 2.4 replace each paired piece $\mathcal{C}(X_Q; a_3, \dots, a_k)$ by a single $2k$-ellipsoid $E^{2k}(x_0,\, (w_i A + w_j B)/x_0,\, a_3, \dots, a_k)$ of the same volume, up to arbitrary shrinkage.}
\end{enumerate}

\noindent\textbf{Proof.} For~(2), write $\sigma(z') := \sum_{p=3}^k \pi|z_p|^2 / a_p$. Flowing backward by time $t \ge 0$ under $X^0$ gives $R_i(-t) = w_i - (w_i - R_i)e^t$, $R_j(-t) = w_j - (w_j - R_j)e^t$, and $\sigma(z'(-t)) = \sigma(z') e^t$. Backward exit occurs on the earlier axis at time $t_* = -\log(1 - \min(R_i/w_i, R_j/w_j))$. This time is finite everywhere in the model sweep away from the outer fixed set $\{R_i = w_i, R_j = w_j, z' = 0\}$.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item When $R_i/w_i \le R_j/w_j$, exit occurs on $H_i = \{R_i = 0\}$ with $e^{t_*} = (1 - R_i/w_i)^{-1}$. Since $R_j(-t_*) = \frac{R_j - (w_j/w_i)R_i}{1 - R_i/w_i} \ge 0$, the condition $\frac{R_j(-t_*)}{A} + \sigma(z'(-t_*)) < 1$ becomes
  \[
\frac{R_j}{A} + \left(1 - \frac{w_j}{A}\right)\frac{R_i}{w_i} + \sigma(z') \;<\; 1.
\]
  At $\sigma = 0$, its boundary is the segment from $(0, A)$ to $(w_i, w_j)$ of slope $-\frac{A - w_j}{w_i} < 0$, strictly decreasing because $A > w_j$.
\item Symmetrically, when $R_j/w_j \le R_i/w_i$, the exit condition on $H_j$ is $\frac{R_i}{B} + (1 - \frac{w_i}{B})\frac{R_j}{w_j} + \sigma(z') < 1$. Its boundary at $\sigma = 0$ is the segment from $(w_i, w_j)$ to $(B, 0)$ of slope $-\frac{w_j}{B - w_i} < 0$, strictly decreasing because $B > w_i$.
\item Convexity of $Q$ holds if and only if $-\frac{A - w_j}{w_i} > -\frac{w_j}{B - w_i}$, or equivalently $\frac{w_i}{B} + \frac{w_j}{A} > 1$. The strict bounds $A < w_i + w_j$ and $B < w_i + w_j$ force this inequality.
\item The quadrilateral has area $\operatorname{Area}(Q) = \frac{1}{2}(w_i A + w_j B)$, while the fiber integral equals $\int_{\sigma \le 1} (1 - \sigma)^2 \frac{\omega_0^{k-2}}{(k-2)!} = \frac{2}{k(k-1)}\operatorname{Vol}_{2k-4}(U)$. The volume formula follows.
\end{itemize}

For~(3), note that $t_*$ is continuous across $\{R_i/w_i = R_j/w_j\}$ and vanishes along the axes, where $\Psi$ matches the product chart. Passing to a compactly shrunken model sweep avoids the outer fixed set and sends every backward trajectory into the retained child cores. Because $\widetilde{\lambda}_X = \lambda^0$ on a uniform $\varepsilon_0$-tube around those cores, any point $p$ off the axes admits a locally constant $T < t_*(p)$ near $t_*(p)$ such that $\Phi_{X^0}^{-T}$ sends a neighborhood of $p$ into that tube. By uniqueness of flows, $\Psi$ is independent of $T$ and smooth across the core rims. The conformal factors $e^{-T}$ and $e^T$ cancel, so $\Psi$ is symplectic.

Points on the axes embed injectively into $\mathcal{D}_X$ via the disjoint product charts, whereas points off the axes map into $X^\circ$. Suppose $\Psi(p) = \Psi(q)$ for two points off the axes. Flowing backward along $\widetilde{X}_{\mathrm{out}}$ to the first exit on $\mathcal{D}_X$ forces $p$ and $q$ to share the same exit time $t_*$ and land inside the same core tube. Taking a common $T < t_*$ near exit gives
\[
\Phi_{X^0}^{-T}(p) \;=\; \Phi_{\widetilde{X}_{\mathrm{out}}}^{-T}(\Psi(p)) \;=\; \Phi_{\widetilde{X}_{\mathrm{out}}}^{-T}(\Psi(q)) \;=\; \Phi_{X^0}^{-T}(q).
\]
Hence $p = q$, and distinct cores stay disjoint.

Both defining linear inequalities
\[
\frac{R_j}{A} + \frac{A - w_j}{A w_i} R_i + \sigma(z') < 1,
\qquad
\frac{R_i}{B} + \frac{B - w_i}{B w_j} R_j + \sigma(z') < 1
\]
have strictly positive coefficients on $R_i$ and $R_j$. Applying Lemma~2.1(2) in both $z_i$ and $z_j$ gives $R_i^{\mathrm{new}} < R_i^{\mathrm{old}} + \eta$, $R_j^{\mathrm{new}} < R_j^{\mathrm{old}} + \eta$, and $z_i^{\mathrm{new}}, z_j^{\mathrm{new}} \notin \mathbb{R}_{\ge 0}$, raising each left-hand side by at most $C\eta$. Once $\eta$ is small enough, any shrunken core $\{\text{LHS} \le \lambda < 1\}$ stays inside $\mathcal{C}(X_Q; a_3, \dots, a_k) \setminus (\{z_i = 0\} \cup \{z_j = 0\})$. Applying Lemma~2.2 to $X_Q$ and iterating Corollary~2.4 over $a_3, \dots, a_k$ finishes~(3).\nolinebreak\quad$\square$

\subsection{Marked-Base Ordered-Tree Architecture and Linear Primitive Synchronization}

Let $\mathcal{T}_{\mathrm{ord}}$ be the finite rooted tree whose nodes at depth $\ell \in \{0, 1, \dots, n - 1\}$ are ordered tuples $v = (i_1, \dots, i_\ell)$ of distinct indices in $\{1, \dots, N_{\mathrm{tot}}\}$. Each node represents an occurrence of the stratum $X_v := \Sigma_{\{i_1, \dots, i_\ell\}}$ of dimension $2k = 2(n - \ell)$. Distinct occurrences share the same symplectic manifold and $\omega_1$-regularized divisor, while carrying their own weights and Liouville primitives.

At every node $v$ of depth $\ell \le n - 2$ ($2k \ge 4$), fix a Hamiltonian path $\Gamma_v$ on the $N_v := N_{\mathrm{tot}} - \ell$ remaining indices $\{1, \dots, N_{\mathrm{tot}}\} \setminus \{i_1, \dots, i_\ell\}$. Every vertex of $\Gamma_v$ has degree at most $2$, and each node $v$ carries two kinds of inductive requests:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item at most $2$ incoming exposed requirements, indexed by $m \in M_v := N_{\Gamma_{\mathrm{par}(v)}}(i_\ell)$ (empty for $\ell = 0$). Each asks $v$ for an exposed ellipsoid meeting $H_m \subset X_v$ along a prescribed parametrized base $U_m \subset H_m^\circ$, keeping its zero section on $H_m$. Its normal axis $w_m$ may vary, its base volume $u_m = \operatorname{Vol}_{2k-2}(U_m)$ is fixed, and its total volume is $w_m u_m / k$;
\item at most $1$ ordinary-mark request, asking for a distinguished ellipsoid inside $X_v^\circ$.
\end{itemize}

To preserve this $(\le 2, \le 1)$ count down the tree, node $v$ answers each exposed requirement at $m \in M_v$ by lifting one ordinary marked ellipsoid from child $v \cdot m$ with weight $w_m$, keeping its zero section. When $v$ also has an ordinary-mark request, it picks a fresh index $q_v \notin M_v$ at weight $w_{q_v} = p$. It lifts one ordinary marked ellipsoid from $v \cdot q_v$ and strips the zero section using Lemma~2.1(2). Because $q_v \notin M_v$, each child $v \cdot j$ receives at most $2$ exposed requirements from its neighbors in $\Gamma_v$ and at most $1$ ordinary-mark request (only when $j \in M_v \cup \{q_v\}$). No exponential growth of marks can occur.

Now consider a path edge $(i, j) \in E(\Gamma_v)$. When $k \ge 3$ ($\ell \le n - 3$), the grandchildren $v \cdot i \cdot j$ and $v \cdot j \cdot i$ lie over the same stratum $H_i \cap H_j \subset X_v$ of dimension $2k - 4 \ge 2$. Each carries one ordinary-mark request for the shared base $U_{ij} = U_{ji}$. Together they forbid at most $4$ incoming indices from $\Gamma_{v \cdot i}$ and $\Gamma_{v \cdot j}$.

Because
\[
N_{\mathrm{tot}} - (\ell + 2) \;\ge\; 200 n^2 - n \;>\; 4,
\]
we can choose one shared fresh downward flag $(q_1, \dots, q_{k-3})$ from $H_i \cap H_j$ to a bottom surface (empty if $k = 3$), avoiding all forbidden indices at every depth. Along this flag we fix weight $p$ at every step and assign one small ordinary surface disk away from all intersections. When $k = 2$ ($\ell = n - 2$), $H_i \cap H_j$ is $0$-dimensional, and we pick one shared intersection point $x_{ij} \in H_i \cap H_j$.

\textbf{Top-Down Central Weight Assignment.}
We fix central weights top down from $\ell = 0$ to $\ell = n - 2$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item At the root $\ell = 0$, Lemma~3.1 with $I = \emptyset$ and $P = \emptyset$ places all central weights $w_j^{(0)}$ in $[(1 - \frac{1}{10n})p,\; (1 + \frac{1}{10n})p]$.
\item Inductively, suppose all central weights at depth $\ell \le n - 2$ satisfy $w_j^{(\ell)} \in [(1 - \frac{1}{10n})p,\; (1 + \frac{\ell+1}{10n})p]$. For every edge $(i, j) \in E(\Gamma_v)$, put
  \[
A_{ij}^0 \;:=\; w_j^{(\ell)} + \frac{p}{10 n} \quad \text{in } v \cdot i, \qquad A_{ji}^0 \;:=\; w_i^{(\ell)} + \frac{p}{10 n} \quad \text{in } v \cdot j.
\]
  Then $A_{ij}^0 \in [p,\; (1 + \frac{\ell+2}{10n})p] \subset [p/2, 2p]$ since $1 + \frac{n}{10n} = 1.1 < 2$. Because $w_i^{(\ell)}, w_j^{(\ell)} \ge (1 - \frac{1}{10n})p \ge 0.9 p > \frac{p}{10n}$, both strict inequalities of Proposition~3.6(2) hold with uniform margin at least $\frac{p}{10n}$:
  \[
w_j^{(\ell)} \;<\; A_{ij}^0 \;<\; w_i^{(\ell)} + w_j^{(\ell)}, \qquad w_i^{(\ell)} \;<\; A_{ji}^0 \;<\; w_i^{(\ell)} + w_j^{(\ell)}.
\]
  At each child $v \cdot i$, we prescribe at most $2$ incoming weights $A_{ij}^0 \in [p/2, 2p]$ and at most $1$ ordinary-mark weight $p$. Lemma~3.1 then puts all remaining weights in $[(1 - \frac{1}{10n})p,\; (1 + \frac{1}{10n})p]$, maintaining the inductive range through depth $n - 2$.
\end{itemize}

\textbf{Base Case on Surfaces ($\ell = n - 1$, real dim 2).}
Let $S = \Sigma_I$ ($|I| = n - 1$) be a surface occurrence. By Proposition~3.3, $S$ is connected, and its area satisfies
\[
\operatorname{Area}(S) \;=\; d^{n-1}\int_M \omega^n + O(d^{n-2}) \;\gg\; O(d^{-1}) \;=\; O(p).
\]
By contrast, the incoming disk areas $A_1, A_2$ (at most two) and the ordinary disk area $a_0$ (at most one) are all $O(p)$. The parent's joint charts provide small disk germs $D_1(\varepsilon)$ and $D_2(\varepsilon)$ around the marked intersection points $x_1, x_2 \in S$. Whenever an ordinary mark is requested, we also reserve a disjoint disk $D_0$ of area $a_0$ away from all intersections.

Removing all remaining intersection points from $S \setminus \overline{D_0}$ and cutting along embedded arcs missing $D_0, D_1(\varepsilon), D_2(\varepsilon)$ opens $S \setminus \overline{D_0}$ into a $2$-disk $\Delta$ of area $\operatorname{Area}(S) - a_0$. Inside a compact sub-disk $\Delta' \Subset \Delta$, we enlarge $D_1(\varepsilon)$ and $D_2(\varepsilon)$ to disjoint smooth disks $D_1', D_2'$ of areas $A_1, A_2$. Relative Moser's theorem straightens each closed annulus $D_r' \setminus \operatorname{int}(D_r(\varepsilon))$. A single residual disk then fills $\Delta \setminus (\overline{D_1'} \cup \overline{D_2'})$ up to arbitrarily small loss, achieving every nearby area vector summing to $\operatorname{Area}(S)$ (with $a_0$ fixed when requested).

\medskip\noindent\textbf{Proposition 3.7 (Synchronization of an Ordinary Mark via Linear Primitive Interpolation).}
\emph{Fix an ordinary-mark request on a stratum $X$ of prescribed volume, along with the common downward flag $(q_1, \dots, q_{k-1})$, nested core sizes, initial product chart on the matched compact base in $H_{q_1}^\circ$, and slit maps from Lemma 2.1(2). Using a single-cutoff reference primitive at each step of the flag builds an independent reference parametrized embedding $U_{\mathrm{ref}} \hookrightarrow X^\circ$. Consider any realization of $X$ using these common mark data, with arbitrary nearby positive weights on $j \neq q_1$ and arbitrary other disjoint cores. Then there exists a compactly supported ambient Hamiltonian diffeomorphism $\psi_1 \in \operatorname{Ham}_c(X^\circ)$ mapping the marked lift of $X$ onto $U_{\mathrm{ref}}$ while fixing a neighborhood of $\mathcal{D}_X$ (and every exposed zero-section germ of $X$) pointwise.}

\noindent\textbf{Proof.} Along the flag, induction shows that the marked base in $H_{q_1}^\circ$ coincides on the chosen compact core with the reference base. Both realizations also share the fixed product chart around that core in $X$. Let $\widetilde{\lambda}_0$ be the primitive of the current realization and $\widetilde{\lambda}_1$ the single-cutoff reference primitive on $X^\circ$. Because both carry weight $w_{q_1} = p$, both agree with $\lambda_{q_1}^0$ on a common smaller tube around the marked base.

Form the linear path $\widetilde{\lambda}_\tau := (1 - \tau)\widetilde{\lambda}_0 + \tau\widetilde{\lambda}_1$ for $\tau \in [0, 1]$. Then $d\widetilde{\lambda}_\tau = \omega_X$ on $X^\circ$, and $\widetilde{\lambda}_\tau = \lambda_{q_1}^0$ on the common tube. Near any stratum $H_J$, Lemma~3.5 gives $-\widetilde{\lambda}_0(\partial_{\theta_j}) \ge c_0 > 0$ and $-\widetilde{\lambda}_1(\partial_{\theta_j}) \ge c_1 > 0$, even when weights $w_j^{(0)} \neq w_j^{(1)}$ and defining sections differ for $j \neq q_1$. Hence
\[
-\widetilde{\lambda}_\tau(\partial_{\theta_j}) \;\ge\; \min(c_0, c_1) \;>\; 0
\qquad (\tau \in [0, 1]),
\]
so $\widetilde{X}_{\mathrm{out}}(\tau)$ is forward complete on $X^\circ$ for every $\tau \in [0, 1]$. Flow conjugation therefore produces a smooth symplectic isotopy $\Psi_\tau : E_{\mathrm{mark}} \hookrightarrow X$ without appealing to connectivity of embedding spaces.

After composing with the fixed slit map of Lemma~2.1(2), pick nested contractible cores $E'_{\mathrm{mark}} \Subset E''_{\mathrm{mark}} \subset E_{\mathrm{mark}} \setminus \{z_{q_1} = 0\}$. The compact graph and open neighborhood
\[
\mathcal{G} \;:=\; \{(\tau, x) : x \in \Psi_\tau(\overline{E'_{\mathrm{mark}}})\},
\qquad
\mathcal{O} \;:=\; \{(\tau, x) : x \in \Psi_\tau(E''_{\mathrm{mark}})\}
\]
satisfy $\mathcal{G} \subset \mathcal{O}$ and stay bounded away from $[0, 1] \times \mathcal{D}_X$. Because $E''_{\mathrm{mark}}$ is contractible, Cartan's formula gives
\[
d(\iota_{\partial_\tau \Psi_\tau}\omega_X) \;=\; \mathcal{L}_{\partial_\tau \Psi_\tau}\omega_X \;=\; 0,
\qquad
\iota_{\partial_\tau \Psi_\tau}\omega_X \;=\; d_x H(\tau, x)
\]
for some smooth $H \in C^\infty(\mathcal{O})$. Take a cutoff $\chi \in C^\infty([0, 1] \times X^\circ)$ equal to $1$ near $\mathcal{G}$ and supported in $\mathcal{O}$, and extend $\chi H$ by zero to $[0, 1] \times X$. Its time-$1$ flow $\psi_1 \in \operatorname{Ham}_c(X^\circ)$ maps the marked lift onto $U_{\mathrm{ref}}$ and fixes a neighborhood of $\mathcal{D}_X$ pointwise. Applying $\psi_1$ to the whole configuration in $X$ keeps all pieces disjoint.\nolinebreak\quad$\square$

\textbf{Order of Construction.} Given a volume vector $\mathbf{v}$ and root shrinkage $\lambda_{\mathrm{root}} \in (0, 1)$, we first assign numerical volumes and nested shrinkage margins top down via Proposition~3.8 below. On each synchronized pair, we take the smaller margin so every backward foot set (together with its slit margin) stays inside its retained child core.

Next, we build all reference ordinary marks $U_{\mathrm{ref}}$ independently along their fixed flags (Proposition~3.7) and fix the joint product charts $\Phi_{U_{ij}}$ around each $U_{ij} \subset (H_i \cap H_j)^\circ$ (Lemma~3.4). These charts specify the initial germs for both child exposed lifts. A single bottom-up pass from surfaces ($\ell = n - 1$) to the root ($\ell = 0$) then builds every piece via Lemma~3.5 and Proposition~3.6, applying Proposition~3.7's $\psi_1 \in \operatorname{Ham}_c(X_v^\circ)$ whenever $v$ carries an ordinary-mark request. Neither germ widths nor isotopies need to be uniform in $\lambda_{\mathrm{root}}$ or $\mathbf{v}$.

\subsection{Freedom of the Entire Volume Vector and Completion of Theorems 1A, 1B, and 1C}

\textbf{Bottom-Up Definition of the Central Volume Vector $\mathbf{v}^0$.} At depth $\ell = n - 1$, each surface $S$ receives its central incoming disk areas $A_r^0$ from the top-down central weights. It also receives a fixed ordinary disk area $a_0$ if requested (equal across synchronized pairs), leaving residual area $\operatorname{Area}(S) - a_0 - \sum A_r^0 > 0$. Moving up from depth $\ell + 1$ to depth $\ell$ ($2k = 2(n - \ell)$), each ordinary piece of volume $v_{\mathrm{child}}$ in $H_i$ lifts with weight $w_i^0$ to central volume $(w_i^0 / k) v_{\mathrm{child}}$ in $X_v$. Along any synchronized sibling pair of flags, matching starting areas and flag weights $p$ keep all flag mark volumes equal.

On each path edge $e = (i, j) \in E(\Gamma_v)$, the two incoming exposed ellipsoids combine into a paired piece of volume
\[
v^0(Q_e) \;:=\; y_e^{+, 0} + y_e^{-, 0},
\qquad
y_e^{+, 0} \;:=\; \frac{w_i^0}{k} x_e^{+, 0} \;=\; \frac{w_i^0 A_{ij}^0}{k(k - 1)} u_e,
\qquad
y_e^{-, 0} \;:=\; \frac{w_j^0}{k} x_e^{-, 0} \;=\; \frac{w_j^0 A_{ji}^0}{k(k - 1)} u_e.
\]
From the cohomology relation $[\omega_X] = \sum w_i^0 \operatorname{PD}_X[H_i]$, the central volumes at every node $v$ sum to $\operatorname{Vol}_{2k}(X_v)$.

\medskip\noindent\textbf{Proposition 3.8 (Inductive Freedom of the Full Volume Vector).}
\emph{At every node $v \in \mathcal{T}_{\mathrm{ord}}$ ($X := X_v$, real dim $2k$), let $\mathbf{v}^0$ be the central volume vector of all pieces in $X$. There exist a relative open neighborhood $\mathcal{W}_v$ of $\mathbf{v}^0$ in}
\[
\begin{aligned}
\Bigl\{\mathbf{v} \in (0, \infty)^{N_v^{\mathrm{pcs}}} \;:\;& \sum \mathbf{v} = \operatorname{Vol}_{2k}(X), \text{ and } v_{\mathrm{mark}} = v_{\mathrm{mark}}^0\\[-2pt]
&\text{ whenever } v \text{ carries an ordinary-mark request}\Bigr\}
\end{aligned}
\]
\emph{and a compact set $\mathcal{K}_v \subset (0, \infty)^k$ such that every $\mathbf{v} \in \mathcal{W}_v$ is realized (up to arbitrary shrinkage) by pairwise disjoint ellipsoids in $X$ with axes in $\mathcal{K}_v$. Here the at most $2$ exposed pieces have normal axes $w_m = k v_{\mathrm{exp}, m} / u_m$ and keep their zero sections on $H_m$. The at most $1$ ordinary mark matches its fixed reference parametrization $U_{\mathrm{ref}}$ in $X^\circ$, while all other pieces lie in $X^\circ$. At the root $v = \emptyset$, there is no ordinary-mark request, so $\mathcal{W}_\emptyset$ is a full relative open neighborhood in $\{\sum \mathbf{v} = \operatorname{Vol}_{2n}(M^{2n}, \omega)\}$.}

\noindent\textbf{Proof.} We induct upward from surfaces ($\ell = n - 1$, \S3.3) to the root ($\ell = 0$). Fix a node $v$ at depth $\ell \le n - 2$ ($2k \ge 4$) with Hamiltonian path $\Gamma_v = (i_1 - i_2 - \dots - i_{N_v})$ and edges $e_r = (i_r, i_{r+1})$ ($r = 1, \dots, N_v - 1$). Take any desired volume vector $\mathbf{v}$ near $\mathbf{v}^0$ with $\sum \mathbf{v} = \operatorname{Vol}_{2k}(X)$, requiring $v_{\mathrm{mark}} = v_{\mathrm{mark}}^0$ if $v$ has an ordinary-mark request.

\textbf{Step 1 (Weights and vertex budgets in $X$).} For each incoming exposed index $m \in M_v$, set $w_m := k v_{\mathrm{exp}, m} / u_m$. If $v$ has an ordinary mark at $q_v \notin M_v$, keep $w_{q_v} := p$ fixed. Rebalance all remaining weights $w_i$ ($i \notin M_v \cup \{q_v\}$) by Lemma~3.1; for $\mathbf{v}$ near $\mathbf{v}^0$, every $w_i$ stays in a compact subinterval of $(p/2, 2p)$. Each vertex $i_r$ has total budget $B_r := \frac{w_{i_r}}{k}\operatorname{Vol}_{2k-2}(H_{i_r})$. Because $[\omega_X] = \sum_{r=1}^{N_v} w_{i_r}\operatorname{PD}_X[H_{i_r}]$, these budgets satisfy $\sum_{r=1}^{N_v} B_r = \frac{1}{k!}\int_X (\sum_{r=1}^{N_v} w_{i_r}\operatorname{PD}_X[H_{i_r}]) \wedge \omega_X^{k-1} = \operatorname{Vol}_{2k}(X)$.

\textbf{Step 2 (Non-edge outputs and remainders).} For each vertex $i_r$, let $S_r$ be the sum of all desired volumes in $\mathbf{v}$ of non-edge pieces lifted from $H_{i_r}$. This sum includes $v_{\mathrm{exp}, m}$ when $i_r = m \in M_v$, and $v_{\mathrm{mark}}$ when $i_r = q_v$. Put $R_r := B_r - S_r$. Because $\sum \mathbf{v} = \sum_{r=1}^{N_v} S_r + \sum_{r=1}^{N_v - 1} v(Q_{e_r}) = \operatorname{Vol}_{2k}(X)$, we obtain $\sum_{r=1}^{N_v} R_r = \sum_{r=1}^{N_v - 1} v(Q_{e_r})$.

\textbf{Step 3 (Path leaf-peeling system).} We assign edge shares $y_r^+$ (to vertex $i_r$) and $y_r^-$ (to vertex $i_{r+1}$) for $r = 1, \dots, N_v - 1$ by forward substitution from the left leaf:
\[
y_1^+ := R_1, \qquad y_1^- := v(Q_{e_1}) - y_1^+, \qquad y_r^+ := R_r - y_{r-1}^-, \qquad y_r^- := v(Q_{e_r}) - y_r^+ \quad (2 \le r \le N_v - 1).
\]
Then $y_r^+ + y_r^- = v(Q_{e_r})$ for every edge $e_r$, $y_1^+ = R_1$, and $y_{r-1}^- + y_r^+ = R_r$ for $2 \le r \le N_v - 1$. At the right leaf $r = N_v$, telescoping gives $y_{N_v - 1}^- = \sum_{r=1}^{N_v - 1} v(Q_{e_r}) - \sum_{r=1}^{N_v - 1} R_r = R_{N_v}$.

Every central share $y_r^{\pm, 0}$ is strictly positive, and the map $\mathbf{v} \mapsto (y_1^+, y_1^-, \dots, y_{N_v - 1}^-)$ is continuous. For $\mathbf{v}$ close to $\mathbf{v}^0$, every $y_r^\pm$ therefore stays strictly positive near $y_r^{\pm, 0}$. When $q_v$ lies on $\Gamma_v$, its fixed weight $w_{q_v} = p$ fixes $B_{q_v}$, and its remainder $R_{q_v}$ is absorbed in the same way by its incident path edge(s).

\textbf{Step 4 (Requested volumes for children).} Multiplying every output assigned to vertex $i_r$ by $k / w_{i_r}$ forms the requested volume vector $\mathbf{v}^{(i_r)}$ of child $H_{i_r}$. Each non-edge piece $\alpha$ receives $\frac{k}{w_{i_r}} v_{i_r, \alpha}$. For $i_r = m \in M_v$, the ordinary mark of $H_m$ receives $\frac{k}{w_m} v_{\mathrm{exp}, m} = u_m$, the exact fixed base volume. For $i_r = q_v$, the ordinary mark of $H_{q_v}$ receives $\frac{k}{p} v_{\mathrm{mark}}$, which equals $v_{\mathrm{mark}}^{(q_v), 0}$ because $v_{\mathrm{mark}} = v_{\mathrm{mark}}^0$.

The incident exposed pieces receive $x_r^+ := \frac{k}{w_{i_r}} y_r^+$ and $x_{r-1}^- := \frac{k}{w_{i_r}} y_{r-1}^-$. Their total sum in $H_{i_r}$ is $\frac{k}{w_{i_r}}(S_r + y_{r-1}^- + y_r^+) = \frac{k}{w_{i_r}} B_r = \operatorname{Vol}_{2k-2}(H_{i_r})$. Since $\mathbf{v}^{(i_r)}$ lies near $\mathbf{v}^{(i_r), 0}$ inside the fixed-mark slice of child $H_{i_r}$, the inductive hypothesis applies to every child $H_{i_r}$.

\textbf{Step 5 (Realization and compact axis set).} By induction, children $H_{i_r}$ and $H_{i_{r+1}}$ realize their incident exposed pieces with independently adjusted axes $A_{i_r, i_{r+1}} = (k-1) x_r^+ / u_{e_r}$ and $A_{i_{r+1}, i_r} = (k-1) x_r^- / u_{e_r}$. For $\mathbf{v}$ near $\mathbf{v}^0$, these stay within $w_{i_{r+1}} < A_{i_r, i_{r+1}} < w_{i_r} + w_{i_{r+1}}$ and $w_{i_r} < A_{i_{r+1}, i_r} < w_{i_r} + w_{i_{r+1}}$. Lifting via Lemma~3.5 and Proposition~3.6 gives paired pieces of volume $\frac{w_{i_r}}{k} x_r^+ + \frac{w_{i_{r+1}}}{k} x_r^- = v(Q_{e_r})$, non-edge pieces of volume $v_{i_r, \alpha}$, exposed pieces of volume $v_{\mathrm{exp}, m}$, and (after Proposition~3.7) a synchronized ordinary mark.

All quadrilateral parameters $(w_i, w_j, A, B)$ stay in a compact region with uniform area bounds $[A_{\min}, A_{\max}]$, uniform head bound $B_{\max}$, and uniform inscribed triangle $\Delta(r)$ for $r := \frac{1}{2}\min w_i^0 > 0$. Lemma~2.2 therefore supplies a single uniform skinny axis $x_0 > 0$. All axes of all pieces in $X$ stay inside a compact positive set $\mathcal{K}_v \subset (0, \infty)^k$.\nolinebreak\quad$\square$

\textbf{Proof of Theorem 1C.} Apply Proposition~3.8 at the root $v = \emptyset$, where $X_\emptyset = M^{2n}$ has no incoming exposed or ordinary-mark requests. This gives $N$, a central vector $\mathbf{v}^0$, a full relative open neighborhood $\mathcal{W} = \mathcal{W}_\emptyset \subset \{\sum \mathbf{v} = V\}$, and a compact set $\mathcal{K} \subset (0, \infty)^n$. For every $\mathbf{v} \in \mathcal{W}$ and $\lambda \in (0, 1)$, the pairwise disjoint embeddings $\bigsqcup_{i=1}^N \lambda E_i(\mathbf{v}) \hookrightarrow (M^{2n}, \omega)$ satisfy $\sum_{i=1}^N \operatorname{Vol}_{2n}(\lambda E_i(\mathbf{v})) = \lambda^n \sum_{i=1}^N v_i = \lambda^n V \to V$ as $\lambda \to 1^-$. Thus $E_1(\mathbf{v}), \dots, E_N(\mathbf{v})$ fill $(M^{2n}, \omega)$ up to arbitrary shrinkage.

\textbf{Proof of Theorems 1B and 1A.} Theorem~1A is the special case $D = B^{2n}(1)$ of Theorem~1B. Fix any ellipsoid $D = E^{2n}(d_1, \dots, d_n)$ ordered so that $d_1 \le \dots \le d_n$. By Buse--Hind \cite[Theorem 3.1]{BH13}, any ordered target axes $b_1 \le \dots \le b_n$ determine a continuous threshold $S = S(b_1, \dots, b_n)$ given by
\[
\begin{aligned}
S^{\frac{1}{n-1}} &\;=\; \frac{2^{n+6}}{3}\, 20^{\frac{n-2}{2}} \max_{1 \le r \le n} \left(20^{\frac{r(r-1)}{2}} \frac{b_1 \cdots b_n}{b_r^n}\right), \\
S(b_1, \dots, b_n) &\;=\; \left(\frac{2^{n+6}}{3}\, 20^{\frac{n-2}{2}} \max_{1 \le r \le n} \left(20^{\frac{r(r-1)}{2}} \frac{b_1 \cdots b_n}{b_r^n}\right)\right)^{n-1}.
\end{aligned}
\]
Whenever $a_1 \le \dots \le a_n$ satisfy $a_n / a_1 > S(b_1, \dots, b_n)$ and $\prod_{j=1}^n a_j = \prod_{j=1}^n b_j$, the ellipsoid $E^{2n}(a_1, \dots, a_n)$ fills $E^{2n}(b_1, \dots, b_n)$ up to arbitrary shrinkage. Sorting any axis vector in $\mathcal{K} \subset (0, \infty)^n$ before evaluating $S$ defines a continuous function on the compact set $\mathcal{K}$, so $S_{\max} := \sup_{\mathcal{K}} S < \infty$.

Choose $k_0 \in \mathbb{N}$ large enough that the following hold for every integer $K \ge k_0$. Define the rounded counts $m_i := \lfloor K v_i^0 / V \rfloor$, the remainder $R := K - \sum_{i=1}^N m_i \in \{0, \dots, N-1\}$, and $K_i := m_i + \mathbf{1}_{i \le R}$. These $K_i$ are positive integers summing to $K$, and their volume vector $\mathbf{v}^{(K)} := (V K_1 / K, \dots, V K_N / K)$ satisfies $|v_i^{(K)} - v_i^0| \le V/K$. Taking $k_0$ large places $\mathbf{v}^{(K)}$ inside $\mathcal{W}$ and forces $K_i d_n / d_1 > S_{\max}$ for every $i = 1, \dots, N$.

For any $K \ge k_0$ and $\varepsilon \in (0, 1)$, put $\gamma := (V / (K \operatorname{Vol}_{2n}(D)))^{1/n}$ and $\lambda := (1 - \varepsilon)^{1/(3n)}$. Theorem~1C produces disjoint embeddings $\bigsqcup_{i=1}^N \lambda E_i(\mathbf{v}^{(K)}) \hookrightarrow (M^{2n}, \omega)$ with axes in $\mathcal{K}$ and $\operatorname{Vol}_{2n}(E_i(\mathbf{v}^{(K)})) = V K_i / K$. For each $i$, the ratio bound $K_i d_n / d_1 > S_{\max} \ge S(E_i(\mathbf{v}^{(K)}))$ and equal volumes allow us to rescale \cite[Lemma 4.2 and Theorem 3.1]{BH13}, giving the chain of symplectic embeddings
\[
\bigsqcup_{r=1}^{K_i} \lambda^3 \gamma D
\;\hookrightarrow\;
\operatorname{int}\!\big(\lambda^2 \gamma E^{2n}(d_1, \dots, d_{n-1}, K_i d_n)\big)
\;\hookrightarrow\;
\operatorname{int}\!\big(\lambda E_i(\mathbf{v}^{(K)})\big).
\]
Composing over $i = 1, \dots, N$ packs $\sum_{i=1}^N K_i = K$ disjoint copies of $\lambda^3 \gamma D = (1 - \varepsilon)^{1/n} \gamma D$ into $(M^{2n}, \omega)$ with total volume $(1 - \varepsilon)V$. Letting $\varepsilon \to 0^+$ gives $p_K^D(M^{2n}, \omega) = 1$ for all $K \ge k_0$.\nolinebreak\quad$\square$

\textbf{Remark 3.9 (Standalone Higher-Dimensional Opshtein Finite-Ellipsoid Filling).} Suppose one only wants a single finite full-volume ellipsoid decomposition $\bigsqcup_{i=1}^N \lambda E_i \hookrightarrow (M^{2n}, \omega)$, generalizing Opshtein \cite[Theorem 1]{Ops13} to all $2n \ge 4$ without volume-vector freedom. The proof then becomes much shorter. One omits the paths $\Gamma_v$, connectivity (Proposition~3.3), paired cores, Lemma~2.2, marking, and synchronization. Instead, Lemma~3.1 with $P = \emptyset$ runs after each deletion, Lemma~3.5 and Proposition~3.6(1) lift every ordinary ellipsoid separately, and Lemma~2.1(2) removes each zero section.
\section{Proof of Theorems 2A and 2B (Higher-Dimensional \texorpdfstring{$L^4$}{L4}-Balls and Conic Suspensions)}

\subsection{Proof of Theorem 2B (Higher-Dimensional Conic Suspensions, All \texorpdfstring{$2n \ge 6$}{2n >= 6})}

By Edtmair's four-dimensional ellipsoid embedding stability theorem \cite[Theorem B and Remark 1.1]{Edt25a}, there exists a fixed $4$-dimensional symplectic ellipsoid $E^4(c_1, c_2)$ of volume $\operatorname{Vol}_4(E^4(c_1, c_2)) = \operatorname{Vol}_4(V^4)$ such that for every $\delta \in (0, 1)$, an open neighborhood of $(1 - \delta)E^4(c_1, c_2)$ embeds symplectically into $\operatorname{int}(V^4)$.

Fix any $r \in (0, 1)$ and set $\delta := 1 - r$. Apply Corollary 2.4 (with no external $s$-parameter, taking $\rho \in (r, 1)$ at each step) iteratively $n - 2$ times with axes $b_3, \dots, b_n$. At each step, if $(z_1, \dots, z_n) \in r E^{2n}(c_1, c_2, b_3, \dots, b_n)$, then $\tau_3 := \sum_{j=3}^n \pi|z_j|^2 / b_j \le r < 1$ and $\frac{\pi|z_1|^2}{c_1} + \frac{\pi|z_2|^2}{c_2} \le r - \tau_3 \le r(1 - \tau_3)$. Thus the $(n - 2)$-fold iterated coning yields a smooth exact symplectic embedding
\[
r E^{2n}(c_1, c_2, b_3, \dots, b_n) \;\hookrightarrow\; \operatorname{int}\!\big(\mathcal{C}(V^4; b_3, \dots, b_n)\big)
\]
achieving volume ratio $r^n \to 1$ as $r \to 1^-$.

Because $\operatorname{Vol}_{2n}(E^{2n}(c_1, c_2, b_3, \dots, b_n)) = \operatorname{Vol}_{2n}(\mathcal{C}(V^4; b_3, \dots, b_n))$, applying Buse--Hind \cite[Theorem 1.1]{BH13} gives ellipsoid embedding stability ($p_a^E(\mathcal{C}(V^4; b_3, \dots, b_n)) = 1$ for all $a > S_{\mathrm{ord}}(c_1, c_2, \allowbreak b_3, \dots, b_n)$, where $S_{\mathrm{ord}}$ evaluates the threshold of \cite[Theorem 3.1]{BH13} after sorting the target axes), and combining \cite[Lemma 4.2]{BH13} with \cite[Theorem 1.1]{BH13} (exactly as in \S3.4) gives identical-ellipsoid $D$-packing stability ($p_k^D = 1$ for all $k d_n / d_1 > S_{\mathrm{ord}}(c_1, c_2, \allowbreak b_3, \dots, b_n)$) and equal-ball packing stability ($D = B^{2n}(1)$).\nolinebreak\quad$\square$

\subsection{Proof of Theorem 2A (\texorpdfstring{$L^4$}{L4}-Balls in Real Dimensions \texorpdfstring{$6, 8, 10, 12, 14$}{6, 8, 10, 12, 14})}

We prove Theorem 2A by induction on $n \in \{2, 3, 4, 5, 6, 7\}$ (real dimensions $4, 6, 8, 10, 12, 14$). The base case $n = 2$ ($X_{L^4}^4 \subset \mathbb{C}^2$) holds by Edtmair \cite[Theorem B]{Edt25a}.

Fix $n \in \{3, 4, 5, 6, 7\}$, set $m := n - 1 \in \{2, 3, 4, 5, 6\}$, and assume inductively that $X_{L^4}^{2m}$ is filled up to arbitrary shrinkage by a fixed $2m$-ellipsoid $E^{2m}(d_1, \dots, d_m)$ of volume $A(0) := \operatorname{Vol}_{2m}(X_{L^4}^{2m}) = \frac{1}{m!}\prod_{j=1}^m d_j$ (ordered with $d_1 \le \dots \le d_m$).

\medskip\noindent\textbf{Step 1. The $(m - 1)$-Equal-Short-Axes Suspension ODE.}
Write $s := R_n \in [0, 1]$. The $2m$-dimensional slice of $X_{L^4}^{2n}$ at $R_n = s$ is the capacity-scaled homothety $\sqrt{1 - s^2}\, X_{L^4}^{2m}$ (Euclidean scaling by $(1 - s^2)^{1/4}$), of symplectic volume
\[
A(s) \;=\; A(0)\,(1 - s^2)^{m/2}, \qquad V(s) \;:=\; \int_s^1 A(v)\,dv.
\]
Fix a small constant $\varepsilon > 0$ (chosen in Step 3 independently of the final shrinkage $r \in (0, 1)$), and set
\[
c(s) \;:=\; \varepsilon\, V(s)^{1/n}, \qquad D \;:=\; c(0), \qquad C \;:=\; n!\,\varepsilon^{-n}, \qquad b(s) \;:=\; \frac{m!\, A(s)}{c(s)^{m-1}} \;=\; -C\, c(s)\, c'(s).
\]
For the $2m$-ellipsoid $E^{2m}(b(s), c(s), \dots, c(s))$ (one long axis $b(s)$ and $m - 1$ equal short axes $c(s)$):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item $\operatorname{Vol}_{2m}(E^{2m}(b(s), c(s), \dots, c(s))) = \frac{b(s) c(s)^{m-1}}{m!} = A(s)$ identically;
\item Dividing by the slice capacity homothety $\sqrt{1 - s^2}$, the normalized short axis $y(s) := \frac{c(s)}{\sqrt{1 - s^2}}$ satisfies $V(s) \sim \frac{2^{m/2} A(0)}{m/2 + 1}(1 - s)^{(m+2)/2}$ as $s \to 1^-$, so
  \[
y(s) \;\sim\; \text{const}\cdot \varepsilon\,(1 - s)^{\frac{m+2}{2(m+1)} - \frac{1}{2}} \;=\; \text{const}\cdot \varepsilon\,(1 - s)^{\frac{1}{2n}} \;\longrightarrow\; 0.
\]
  Hence $\sup_{s \in [0, 1)} y(s) \le C_0\,\varepsilon$ uniformly on all of $[0, 1)$, while the normalized long axis is $L_0(s) := \frac{b(s)}{\sqrt{1 - s^2}} = \frac{\prod_{i=1}^m d_i}{y(s)^{m-1}}$ and $b(s) \sim \text{const}\cdot(1 - s)^{1/n} \to 0$ as $s \to 1^-$.
\end{enumerate}

Consider the intermediate $2n$-dimensional toric domain
\[
\mathcal{M} \;:=\; \left\{ (z_1, \dots, z_n) \in \mathbb{C}^n \;:\; 0 \le R_n < 1,\;\; \frac{R_1}{b(R_n)} + \frac{R_2 + \dots + R_{n-1}}{c(R_n)} < 1 \right\}.
\]
Set $t := \sum_{j=2}^{n-1} R_j \in [0, D)$. Setting $g_0(1) := 0$ by continuity (since $b(s) \to 0$ as $s \to 1^-$), for each fixed $t \in [0, D)$ define the closed transverse $4$-dimensional moment region in $(s, R_1) = (R_n, R_1)$:
\[
\begin{aligned}
\Omega_t &\;:=\; \Big\{ (s, R_1) \in \mathbb{R}_{\ge 0}^2 \;:\; 0 \le s \le c^{-1}(t),\;\; 0 \le R_1 \le g_t(s) \Big\}, \\
g_t(s) &\;:=\; b(s)\!\left(1 - \frac{t}{c(s)}\right) \;=\; -C\, c'(s)\,\big(c(s) - t\big),
\end{aligned}
\]
whose open toric fiber is $\operatorname{int}(X_{\Omega_t}) \subset \mathcal{M}$ (see Figure~\ref{fig:l4}). Its Euclidean area is exact quadratic in $D - t$:
\[
\operatorname{Area}(\Omega_t) \;=\; \int_0^{c^{-1}(t)} -C\,c'(s)\big(c(s) - t\big)\,ds \;=\; \left[\frac{C}{2}\big(c(s) - t\big)^2\right]_{c^{-1}(t)}^{0} \;=\; \frac{C}{2}\,(D - t)^2.
\]

\begin{figure}[t!]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=topplot,
  width=12.4cm,
  height=4.8cm,
  xlabel={Real dimension $2n = 2m + 2$},
  ylabel={Concavity parameter $Z_m$},
  xmin=5, xmax=25,
  ymin=0.72, ymax=2.12,
  xtick={6,8,10,12,14,16,18,20,22,24},
  ytick={0.7854,1.0,1.25,1.5,1.75,2.0},
  yticklabels={$\pi/4$,$1.00$,$1.25$,$1.50$,$1.75$,$2.00$},
  grid=major,
  grid style={black!12},
  label style={font=\footnotesize},
  tick label style={font=\scriptsize},
  title style={font=\small\bfseries,at={(0.0,1.04)},anchor=west},
  title={(a) Concavity parameter $Z_m$ across $2n = 6, \dots, 24$},
  legend style={at={(0.5,-0.28)},anchor=north,legend columns=2,column sep=6pt,font=\scriptsize,draw=black!35,fill=white}
]
\addplot[black!60,dashed,line width=0.9pt,domain=5:25] {1.0};
\addlegendentry{Threshold $Z_m = 1$ ($P(0) = 0$)}
\addplot[openGray,dotted,line width=0.85pt,domain=5:25] {0.785398};
\addlegendentry{Asymptotic limit $\pi/4 \approx 0.785$}
\addplot[identGreen,line width=1.15pt,mark=*,mark size=2.4pt,mark options={fill=identGreen}] coordinates {
  (6, 2.000000)
  (8, 1.387913)
  (10, 1.185185)
  (12, 1.084307)
  (14, 1.024000)
};
\addlegendentry{Proved concave ($Z_m > 1$, $2n \le 14$)}
\addplot[failCrimson,line width=1.15pt,mark=square*,mark size=2.3pt,mark options={fill=failCrimson}] coordinates {
  (16, 0.983908)
  (18, 0.955335)
  (20, 0.933944)
  (22, 0.917332)
  (24, 0.904058)
};
\addlegendentry{Fails at $s{=}0$ ($Z_m < 1$, $2n \ge 16$)}
\draw[identGreen!70!black,densely dashed,line width=0.7pt] (axis cs:15,0.72) -- (axis cs:15,2.12);
\node[font=\scriptsize\bfseries,text=identGreen!45!black,anchor=south east] at (axis cs:14.5,1.52) {$2n \le 14$: PROVED};
\node[font=\scriptsize\bfseries,text=failCrimson,anchor=south west] at (axis cs:15.5,1.52) {$2n \ge 16$: fails at $s{=}0$};
\end{axis}

\begin{axis}[
  at={(topplot.below south west)},
  yshift=-2.05cm,
  anchor=north west,
  width=12.4cm,
  height=4.8cm,
  xlabel={Slice action $s = R_n \in [0, 1]$},
  ylabel={Normalized height $2 g_t(s) / (C D^2)$},
  xmin=0, xmax=1.05,
  ymin=0, ymax=1.22,
  xtick={0,0.2,0.4,0.6,0.8,1.0},
  ytick={0,0.25,0.50,0.75,1.00,1.20},
  grid=major,
  grid style={black!12},
  label style={font=\footnotesize},
  tick label style={font=\scriptsize},
  title style={font=\small\bfseries,at={(0.0,1.04)},anchor=west},
  title={(b) Concave transverse profiles $\Omega_t$ for the $6$D $L^4$-ball ($m = 2$)},
  legend style={at={(0.5,-0.34)},anchor=north,legend columns=2,column sep=6pt,font=\scriptsize,draw=black!35,fill=white}
]
\addplot[identGreen,line width=1.35pt,smooth] coordinates {
  (0.0000,1.0000) (0.0500,1.0237) (0.1000,1.0449) (0.1500,1.0634) (0.2000,1.0791)
  (0.2500,1.0920) (0.3000,1.1017) (0.3500,1.1082) (0.4000,1.1112) (0.4500,1.1103)
  (0.5000,1.1052) (0.5500,1.0954) (0.6000,1.0802) (0.6500,1.0587) (0.7000,1.0297)
  (0.7500,0.9914) (0.8000,0.9410) (0.8500,0.8735) (0.9000,0.7792) (0.9500,0.6311) (1.0000,0.0000)
};
\addlegendentry{$t/D = 0.00$ ($g_0'(0) > 0$, non-monotone yet concave)}
\addplot[accentBlue,line width=1.15pt,dashed,smooth] coordinates {
  (0.0000,0.7500) (0.0448,0.7601) (0.0896,0.7678) (0.1344,0.7730) (0.1792,0.7756)
  (0.2240,0.7754) (0.2688,0.7723) (0.3136,0.7660) (0.3584,0.7562) (0.4033,0.7426)
  (0.4481,0.7247) (0.4929,0.7021) (0.5377,0.6741) (0.5825,0.6398) (0.6273,0.5980)
  (0.6721,0.5472) (0.7169,0.4850) (0.7617,0.4079) (0.8065,0.3103) (0.8513,0.1817) (0.8961,0.0000)
};
\addlegendentry{$t/D = 0.25$}
\addplot[openGray,line width=1.1pt,dashdotted,smooth] coordinates {
  (0.0000,0.5000) (0.0348,0.4992) (0.0695,0.4969) (0.1043,0.4929) (0.1391,0.4871)
  (0.1739,0.4796) (0.2086,0.4701) (0.2434,0.4585) (0.2782,0.4447) (0.3130,0.4285)
  (0.3477,0.4097) (0.3825,0.3882) (0.4173,0.3636) (0.4520,0.3357) (0.4868,0.3040)
  (0.5216,0.2681) (0.5564,0.2274) (0.5911,0.1814) (0.6259,0.1289) (0.6607,0.0690) (0.6955,0.0000)
};
\addlegendentry{$t/D = 0.50$ ($g_t'(0) = 0$)}
\addplot[failCrimson,line width=1.05pt,dotted,smooth] coordinates {
  (0.0000,0.2500) (0.0204,0.2446) (0.0408,0.2386) (0.0612,0.2320) (0.0816,0.2248)
  (0.1020,0.2170) (0.1224,0.2084) (0.1428,0.1992) (0.1632,0.1892) (0.1836,0.1785)
  (0.2040,0.1670) (0.2244,0.1547) (0.2448,0.1415) (0.2652,0.1275) (0.2856,0.1125)
  (0.3061,0.0965) (0.3265,0.0795) (0.3469,0.0614) (0.3673,0.0422) (0.3877,0.0217) (0.4081,0.0000)
};
\addlegendentry{$t/D = 0.75$ ($g_t'(0) < 0$)}
\end{axis}
\end{tikzpicture}
\caption{Quantitative mechanism of Theorem~2A and Proposition~4.1. (a) The scalar-ODE concavity parameter $Z_m = (m+1)^2 I_m^2 / (2(m-1))$ stays strictly above $1$ across $2n \in \{6,8,10,12,14\}$ ($Z_6 = 1.024$) and drops strictly below $1$ at $2n = 16$ ($Z_7 = 0.984$) and all higher dimensions, approaching $\pi/4$ asymptotically. (b) Exact transverse moment profiles $\Omega_t$ for the $6$D $L^4$-ball ($m = 2$): although $g_t'(0) > 0$ for $t/D < 1/2$, every curve is globally concave ($g_t'' \le 0$), making each $X_{\Omega_t}$ a convex toric domain in the sense of~\cite[Definition~1.1]{CG19}.}
\label{fig:l4}
\end{figure}

\medskip\noindent\textbf{Step 2. Exact Concavity of $\Omega_t$ ($g_t''(s) \le 0$) for $m \in \{2, 3, 4, 5, 6\}$.}

\medskip\noindent\textbf{Proposition 4.1 (Global Concavity of $\Omega_t$ in Real Dimensions $6, 8, 10, 12, 14$).}
\emph{For every $m \in \{2, 3, 4, 5, 6\}$ ($2n = 2m + 2 \in \{6, 8, 10, 12, 14\}$), $g_t''(s) \le 0$ for all $s \in [0, c^{-1}(t))$ and all $t \in [0, D)$.}

\noindent\textbf{Proof.} Writing $g_t(s) = -\frac{C}{2}(c^2)'(s) + C t\,c'(s)$, its second derivative $g_t''(s) = -\frac{C}{2}(c^2)'''(s) + C t\,c'''(s)$ is affine in $t \in [0, c(s)]$. At $t = 0$, $g_0''(s) \le 0 \iff (c^2)'''(s) \ge 0$; at $t = c(s)$, differentiating $g_t(s) = -C c'(s)(c(s) - t)$ twice gives $g_{c(s)}''(s) = -3 C c'(s) c''(s) \le 0 \iff c''(s) \le 0$ (as $c'(s) < 0$). Thus $g_t''(s) \le 0$ for all $t \in [0, c(s)]$ is equivalent to $c''(s) \le 0$ and $(c^2)'''(s) \ge 0$ on $[0, 1)$.

Introduce $r(s) := \frac{V(s)}{A(s)(1 - s^2)}$, $a := \frac{m - 1}{m + 1}$, and $u := \frac{1 - s}{1 + s} \in (0, 1]$. Using $V' = -A$ and $A'/A = -\frac{m s}{1 - s^2}$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Proof of $c'' \le 0$:} Differentiating $c = \varepsilon V^{1/n}$ twice gives
  \[
c''(s) \;=\; \frac{\varepsilon\, A^2}{n\, V^{2 - 1/n}} \cdot \frac{m}{m + 1}\big((m + 1) s r - 1\big).
\]
  For $s \in (0, 1)$, substituting $v = (1 - \tau^2)/(1 - s^2) \in [0, 1]$ in $V(s) = A(0)\int_s^1 (1 - \tau^2)^{m/2}\,d\tau$ gives $d\tau = -\frac{1 - s^2}{2\tau}\,dv$ with $\tau \ge s > 0$, hence
  \[
V(s) \;\le\; \frac{A(s)(1 - s^2)}{2 s} \int_0^1 v^{m/2}\,dv \;=\; \frac{A(s)(1 - s^2)}{s(m + 2)} \quad \Longrightarrow \quad s r(s) \;\le\; \frac{1}{m + 2} \;<\; \frac{1}{m + 1}.
\]
  By continuity at $s = 0$ (where $s r(0) = 0$), $s r(s) \le \frac{1}{m + 2}$ and hence $c''(s) < 0$ on all of $[0, 1)$.
\item \textbf{Proof of $(c^2)''' \ge 0$:} Differentiating $V^{2/n}$ three times yields
  \[
(V^{2/n})''' \;=\; \frac{2}{n}\, A^3\, V^{2/n - 3}\, P(s, r), \qquad P(s, r) \;:=\; m\big(1 - (m - 1) s^2\big) r^2 + 3 a m s r - a(1 + a).
\]
  On the range $s r \le \frac{1}{m + 2}$,
  \[
\frac{\partial P}{\partial r} \;=\; m\Big(2 r + s\big(3 a - 2(m - 1) s r\big)\Big) \;\ge\; m\left(2 r + s\,\frac{(m - 1)(m + 4)}{(m + 1)(m + 2)}\right) \;>\; 0,
\]
  so $P(s, r)$ is strictly increasing in $r$. Substituting $v = \frac{1 - \tau}{1 - s} \in [0, 1]$ in $r(s)$ (with $1 + \tau = (1 + s)(1 + u(1 - v))$ and $\frac{1}{1 + s} = \frac{1 + u}{2}$) gives
  \[
r(s) \;=\; \frac{1 + u}{2} \int_0^1 v^{m/2}\,\big(1 + u(1 - v)\big)^{m/2}\,dv.
\]
  Expanding $(1 + x)^{m/2}$ ($x = u(1 - v) \ge 0$) in Taylor series through degree $k := \lfloor m/2 \rfloor$ has nonnegative remainder for every $m \in \{2, 3, 4, 5, 6\}$ (identically zero for even $m \in \{2, 4, 6\}$, and strictly positive for odd $m = 3, 5$ since the $(k+1)$-st derivative is $\frac{3}{4}(1+t)^{-1/2} > 0$ and $\frac{15}{8}(1+t)^{-1/2} > 0$, respectively). Integrating term-by-term gives the exact rational lower bound $r(s) \ge (1 + u) F_m(u)/d_m$. With $s = (1 - u)/(1 + u)$, substituting into $d_m^2 P / m$ gives the exact polynomial
  \[
Q_m(u) \;:=\; \big((1 + u)^2 - (m - 1)(1 - u)^2\big) F_m(u)^2 + 3 a d_m (1 - u) F_m(u) - \frac{a(1 + a)}{m} d_m^2,
\]
  whose exact ascending-power coefficients are:
\end{enumerate}

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llllll@{}}
\toprule
$m$ ($2n$) & $F_m(u)$ & $d_m$ & Coefficients of $Q_m(u)$ (ascending powers of $u$) & $Q_m(0)$ & $Q_m(1)$ \\
\midrule
$2$ ($6$) & $3 + u$ & $12$ & $4,\; 12,\; 12,\; 4$ & $4 > 0$ & $32 > 0$ \\
$3$ ($8$) & $7 + 3u$ & $35$ & $\frac{49}{4},\; 42,\; \frac{73}{2},\; 12,\; -9$ & $\frac{49}{4} > 0$ & $\frac{375}{4} > 0$ \\
$4$ ($10$) & $10 + 5u + u^2$ & $60$ & $16,\; 60,\; 78,\; 32,\; -12,\; -12,\; -2$ & $16 > 0$ & $160 > 0$ \\
$5$ ($12$) & $99 + 55u + 15u^2$ & $693$ & $1089,\; 4356,\; 6072,\; 1540,\; -2160,\; -2700,\; -675$ & $1089 > 0$ & $7522 > 0$ \\
$6$ ($14$) & $35 + 21u + 7u^2 + u^3$ & $280$ & $100,\; 420,\; 616,\; 236,\; -320,\; -420,\; -200,\; -44,\; -4$ & $100 > 0$ & $384 > 0$ \\
\bottomrule
\end{tabular}
\end{center}

In every row, all positive coefficients precede all negative coefficients, with $Q_m(0) > 0$ and $Q_m(1) > 0$. For $u = 0$ we have $Q_m(0) > 0$ directly, and for every $u \in (0, 1]$ (where $u^j \ge u^{j'}$ for $j < j'$), letting $j_0$ be the highest positive-coefficient degree gives $Q_m(u) \ge u^{j_0} Q_m(1) > 0$. Therefore $P(s, r(s)) > 0$ on $[0, 1)$, proving $g_t''(s) \le 0$ everywhere.\nolinebreak\quad$\square$

\emph{(Remark: This concavity criterion fails at $s = 0$ for \textbf{every} $m \ge 7$, i.e. all real dimensions $2n \ge 16$. Setting $I_m := r(0) = \int_0^1 (1 - \tau^2)^{m/2}\,d\tau$ and $Z_m := \frac{(m + 1)^2 I_m^2}{2(m - 1)}$, we have $P(0) < 0 \iff Z_m < 1$. Direct evaluation gives $I_7 = \frac{35\pi}{256}$ ($Z_7 = \frac{1225\pi^2}{12288} \approx 0.9839 < 1$) and $I_8 = \frac{128}{315}$ ($Z_8 = \frac{8192}{8575} \approx 0.9553 < 1$), while integration by parts $I_{m+2} = \frac{m + 2}{m + 3} I_m$ gives $Z_{m+2}/Z_m = \frac{(m + 2)^2(m - 1)}{(m + 1)^3} = 1 - \frac{3m + 5}{(m + 1)^3} < 1$ for all $m \ge 2$, so $Z_m < 1$ for all $m \ge 7$.)}

\medskip\noindent\textbf{Step 3. Nested-Loss Order, Smooth Trading Sequence, and Completion of Theorem 2A.}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Fixing $\varepsilon > 0$ and the target ellipsoid $E_*^{2n}$ (independent of $r \in (0, 1)$):}
  Fix $\varepsilon > 0$ small enough that on all of $[0, 1)$, the normalized short axis $y(s) \le C_0\varepsilon$ satisfies:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item for each $j \in \{1, \dots, m - 2\}$, setting $L_{j-1}(s) := \frac{\prod_{i=j}^m d_i}{y(s)^{m - j}}$, we have $L_{j-1}/y > 2^7/3$ and $2 y < d_j < \sqrt{L_{j-1} y}$ (valid since $L_{j-1} y \propto y^{-(m-j-1)} \to \infty$ as $\varepsilon \to 0$);
\item for the final trade $j = m - 1$, $L_{m-2}/y = \frac{d_{m-1} d_m}{y^2}$ exceeds the threshold $S(d_{m-1}, d_m)$ of Buse--Hind \cite[Theorem~1.1 and Theorem~3.1]{BH13} (with $d_{m-1} \le d_m$).

  Consider the rescaled convex toric family $\widetilde{\Omega}_t := (D - t)^{-1}\Omega_t$ ($t \in [0, D)$), each having Euclidean area $C/2$. Even though $g_t'(0) > 0$ when $t < \frac{m - 1}{m} D$ (so $\Omega_t$ is not monotone near $s = 0$), every $\Omega_t$ is bounded by the coordinate axes and the concave graph $g_t'' \le 0$ (Proposition~4.1). Each $X_{\Omega_t}$ is therefore a convex toric domain in the sense of \cite[Definition 1.1]{CG19}: the unimodular affine map $(x, y) \mapsto (b - x - y,\, x)$ of \cite[\S2.2]{CG19} (with head $b$) carries the left complement $\Omega_2'$ to a valid concave region wherever $g_t' \ge -1$ to the left of tangency.

  The axis intercepts of $\widetilde{\Omega}_t$ are $\frac{c^{-1}(t)}{D - t}$ on the $s$-axis (positive and continuous on $[0, D]$, tending to $\frac{1}{D}$ as $t \to 0^+$ and to $\frac{1}{|c'(0)|}$ as $t \to D^-$) and $\frac{g_t(0)}{D - t} = C|c'(0)| > 0$ on the $R_1$-axis (constant in $t$). Convexity places the fixed right triangle $\Delta(r_0)$ inside every $\widetilde{\Omega}_t$, where $r_0 := \min\big(\inf_{t \in [0, D)} \frac{c^{-1}(t)}{D - t},\; C|c'(0)|\big) > 0$. Its head obeys
  \[
b(\widetilde{\Omega}_t) \;\le\; \frac{C}{r_0} \qquad \forall\, t \in [0, D),
\]
  because for any $(x, y) \in \widetilde{\Omega}_t$ with $x + y > r_0$, the convex hull of $\Delta(r_0) \cup \{(x, y)\}$ stays inside $\widetilde{\Omega}_t$ and has area $\frac{1}{2} r_0 (x + y) \le \operatorname{Area}(\widetilde{\Omega}_t) = C/2$. Lemma~2.2 gives a uniform skinny threshold $S_* < \infty$ independent of $t \in [0, D)$. Choose $l_1, l_n > 0$ with $l_1 l_n = C$ and $l_n / l_1 > S_*$, and set
  \[
\begin{aligned}
E_*^{2n} &\;:=\; E^{2n}(l_1 D,\; D,\; \dots,\; D,\; l_n D), \\
\operatorname{Vol}_{2n}(E_*^{2n}) &\;=\; \frac{l_1 l_n D^n}{n!} \;=\; \frac{C D^n}{n!} \;=\; V(0) \;=\; \operatorname{Vol}_{2n}(X_{L^4}^{2n}).
\end{aligned}
\]

\end{itemize}
\item \textbf{Second suspension first ($r E_*^{2n} \hookrightarrow \mathcal{M}$ for any given $r \in (0, 1)$):}
  Fix $r \in (0, 1)$ and pick intermediate levels $r < r_1 < r_2 < \frac{1 + r}{2} < 1$. At each $t_0 \in [0, r D]$, Lemma~2.2 embeds $r_2 E^4(l_1(D - t_0),\, l_n(D - t_0))$ into $\operatorname{int}(X_{\Omega_{t_0}})$. Since $\operatorname{int}(X_{\Omega_t})$ varies continuously in $t \in [0, r D]$, we cover $[0, r D]$ by finitely many open intervals $I_k$ carrying locally constant embeddings $\varphi_k$ of $r_1 E^4(l_1(D - t),\, l_n(D - t))$ into $\operatorname{int}(X_{\Omega_t})$.

  At each overlap point $t_k \in I_k \cap I_{k+1}$, \textbf{Cristofaro-Gardiner \cite[Proposition 1.5]{CG19}} joins $\varphi_k$ to $\varphi_{k+1}$ on $r_1 E^4(l_1(D - t_k),\, l_n(D - t_k))$ by a smooth symplectic isotopy whose compact trace stays inside $\operatorname{int}(X_{\Omega_{t_k}})$ and hence inside $\operatorname{int}(X_{\Omega_t})$ over a small subinterval around $t_k$ on the $r$-cores. Smoothly reparametrizing over these disjoint overlap subintervals (fixing the additive primitive constant near $t = 0$) gives a smooth $1$-parameter family
  \[
\Phi_t^{(2)} : r E^4\big(l_1(D - t),\, l_n(D - t)\big) \;\hookrightarrow\; \operatorname{int}(X_{\Omega_t}) \qquad \forall\, t \in [0, r D]
\]
  constant in $t$ (with constant primitive $G$) near $t = 0$. Applying Lemma~2.3 in $t = \sum_{j=2}^{n-1} R_j$ (so $K \equiv 0$ near $t = 0$, ensuring smoothness across every $\{z_j = 0\}$) embeds $r E_*^{2n}$ strictly into $\mathcal{M}$, because $\frac{R_1}{l_1 D} + \frac{t}{D} + \frac{R_n}{l_n D} \le r$ implies $\frac{R_1}{l_1} + \frac{R_n}{l_n} \le r(D - t)$. By compactness, the image $K_r \subset \mathcal{M}$ lies inside $\{R_n \le s_*(r) < 1\}$ and strictly inside $\rho_r E^{2m}(b(R_n), c(R_n), \dots, c(R_n))$ for some $\rho_r \in (0, 1)$.

\item \textbf{First suspension second ($K_r \hookrightarrow \operatorname{int}(X_{L^4}^{2n})$ on $[0, s_*(r)]$):}
  On the compact interval $s \in [0, s_*(r)]$, execute the $(m - 1)$-step trading sequence in $\mathbb{C}^m$ from $E^{2m}(L_0(s), y(s), \dots, y(s))$ to $E^{2m}(d_1, \dots, d_m)$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item at each step $j = 1, \dots, m - 2$, \textbf{Buse--Hind \cite[Corollary 3.3]{BH13}} embeds the active $4$-dimensional pair $(L_{j-1}(s), y(s))$ into $(d_j, L_j(s))$ up to arbitrarily small loss; at $j = m - 1$, \textbf{\cite[Theorem 1.1]{BH13}} embeds $(L_{m-2}(s), y(s))$ into $(d_{m-1}, d_m)$;
\item at each step $j$, the same intermediate-shrinkage overlap gluing via \textbf{\cite[Proposition 1.5]{CG19}} produces a smooth $1$-parameter family of $4$-dimensional embeddings on $[0, s_*(r)]$, which we cone over the $m - 2$ inactive coordinates using Corollary 2.4 (preserving $C^\infty$ primitives on compact cores);
\item choosing the $m - 1$ nested trade losses and the shrinkage of the single fixed inductive filling $E^{2m}(d_1, \dots, d_m) \hookrightarrow X_{L^4}^{2m}$ small enough, and conjugating by the smooth slice homothety $w \mapsto (1 - s^2)^{1/4} w$ (real-analytic on $[0, s_*(r)]$), yields a smooth $1$-parameter family $\Phi_s^{(1)} : \rho_r E^{2m}(b(s), c(s), \dots, c(s)) \hookrightarrow \operatorname{int}(\sqrt{1 - s^2}\, X_{L^4}^{2m})$ for all $s \in [0, s_*(r)]$;
\item applying Lemma 2.3 in $s = R_n$ embeds $K_r$, and hence $r E_*^{2n}$, symplectically into $\operatorname{int}(X_{L^4}^{2n})$.
\end{itemize}
\end{enumerate}

Since $r \in (0, 1)$ was arbitrary, $E_*^{2n}$ fills $X_{L^4}^{2n}$ up to arbitrary shrinkage. Applying \cite[Theorem 1.1 and Lemma 4.2]{BH13} (as in \S4.1) establishes ellipsoid embedding stability, equal-ball packing stability, and identical-ellipsoid $D$-packing stability for $X_{L^4}^{2n}$.\nolinebreak\quad$\square$

\section{Proof of Theorem 3 (Higher-Dimensional Subgraph Theory and Characteristic Localization Reduction)}

\subsection{Proof of Theorem 3(1) (Higher-Dimensional Subgraph Isotopy)}

Let $(W^{2n-2}, \omega_W)$ be a compact connected symplectic manifold, possibly with smooth boundary, and endow $M := \mathbb{R} \times [0, 1] \times W$ with the product form $\Omega := ds \wedge dt + \omega_W$. Under the Hamiltonian convention $\iota_{X_F}\Omega = dF$, the Hamiltonian vector field of $F$ is
\[
X_F \;=\; (\partial_t F)\,\partial_s - (\partial_s F)\,\partial_t + X_{F(s, t, \cdot)}^W, \qquad \iota_{X_F^W}\omega_W = d_W F.
\]

We first reduce to the case of a constant relative return map. Let $\chi^\lambda \in \operatorname{Symp}(W, \omega_W)$ ($\lambda \in [0, 1]$, $\chi^0 = \mathrm{id}$) be the smooth conjugating path satisfying $P_\lambda = \chi^\lambda \circ P_0 \circ (\chi^\lambda)^{-1}$. Precomposing to form $\widetilde{H}_\pm^\lambda(t, p) := H_\pm^\lambda(t, \chi^\lambda(p))$ conjugates $\varphi_{H_\pm^\lambda}^t$ by $(\chi^\lambda)^{-1}$, so $(\varphi_{\widetilde{H}_-^\lambda}^1)^{-1} \circ \varphi_{\widetilde{H}_+^\lambda}^1 \equiv P_0$ stays independent of $\lambda$. This change of coordinates preserves $\partial$-admissibility, all boundary strip integrals, and all strip volumes.

Suppose $\widetilde{\psi}^\lambda$ is an ambient Hamiltonian isotopy of $(M, \Omega)$ with $\widetilde{\psi}^0 = \mathrm{id}$ carrying $D(\widetilde{H}_-^0, \widetilde{H}_+^0)$ onto $D(\widetilde{H}_-^\lambda, \widetilde{H}_+^\lambda)$. Then $\psi^\lambda := (\mathrm{id}_{\mathbb{R}\times[0,1]} \times \chi^\lambda) \circ \widetilde{\psi}^\lambda$ is a smooth ambient symplectic isotopy with $\psi^0 = \mathrm{id}$ mapping $D(H_-^0, H_+^0)$ onto $D(H_-^\lambda, H_+^\lambda)$. Whenever $\chi^\lambda$ is itself a Hamiltonian isotopy (including when $\chi^\lambda \equiv \mathrm{id}$), $\psi^\lambda$ is Hamiltonian too. It is enough to assume $\chi^\lambda \equiv \mathrm{id}$ (constant relative return $P_\lambda \equiv P_0$) and construct an ambient Hamiltonian isotopy.

Next we derive the moving-face transport equation. For an ambient generator $F^\lambda(s, t, p)$, write $f_\pm(t, p) := F^\lambda(H_\pm^\lambda(t, p), t, p)$ for its traces along the graphs. Along $\{s = H_\pm^\lambda(t, p)\}$, tangency of $X_{F^\lambda}$ requires $\frac{ds}{d\lambda} = \partial_\lambda H_\pm^\lambda + (\partial_t H_\pm^\lambda)\frac{dt}{d\lambda} + d_W H_\pm^\lambda(\frac{dp}{d\lambda})$. Using $\partial_t f_\pm = \partial_t F^\lambda + (\partial_s F^\lambda)\partial_t H_\pm^\lambda$ and $d_W f_\pm(X_{H_\pm^\lambda}^W) = \omega_W(X_{F^\lambda}^W, X_{H_\pm^\lambda}^W) = -d_W H_\pm^\lambda(X_{F^\lambda}^W)$, this tangency condition simplifies to
\[
(\partial_t + X_{H_\pm^\lambda}^W)\, f_\pm \;=\; \partial_\lambda H_\pm^\lambda.
\]
Imposing the zero initial trace $f_\pm(0, p) := 0$ and integrating along $t \mapsto \varphi_{H_\pm^\lambda}^t(q)$ gives the unique smooth solutions
\[
f_\pm\big(t, \varphi_{H_\pm^\lambda}^t(q)\big) \;=\; \int_0^t (\partial_\lambda H_\pm^\lambda)\big(\tau, \varphi_{H_\pm^\lambda}^\tau(q)\big)\,d\tau.
\]

We now match these traces on the end faces and side boundaries. The Eulerian variation vector fields $Y_\pm(t, p) := (\partial_\lambda \varphi_{H_\pm^\lambda}^t)((\varphi_{H_\pm^\lambda}^t)^{-1}(p))$ satisfy $\partial_t Y_\pm + [X_{H_\pm^\lambda}^W, Y_\pm] = X_{\partial_\lambda H_\pm^\lambda}^W$ with $Y_\pm(0) = 0$. Contracting with $\omega_W$ shows that $\iota_{Y_\pm(t)}\omega_W$ and $d_W f_\pm(t, \cdot)$ solve the same linear transport equation $(\partial_t + \mathcal{L}_{X_{H_\pm^\lambda}^W})\alpha = d_W(\partial_\lambda H_\pm^\lambda)$ with zero initial value. By uniqueness, $\iota_{Y_\pm(t)}\omega_W = d_W f_\pm(t, \cdot)$ everywhere. Since $\varphi_{H_+^\lambda}^1 = \varphi_{H_-^\lambda}^1 \circ P_0$ with $P_0$ constant in $\lambda$, differentiating in $\lambda$ gives $Y_+(1, \cdot) \equiv Y_-(1, \cdot)$. Connectedness of $W$ forces $f_+(1, \cdot) - f_-(1, \cdot)$ to be spatially constant.

Because each $\varphi_{H_\pm^\lambda}^\tau$ preserves volume, we have
\[
\begin{aligned}
\int_W \big(f_+(1, p) - f_-(1, p)\big)\frac{\omega_W^{n-1}}{(n-1)!}
&\;=\; \int_0^1 \int_W (\partial_\lambda H_+^\lambda - \partial_\lambda H_-^\lambda)\frac{\omega_W^{n-1}}{(n-1)!}\,d\tau \\
&\;=\; \frac{d}{d\lambda}\operatorname{Vol}_{2n}\big(D(H_-^\lambda, H_+^\lambda)\big) \;=\; 0.
\end{aligned}
\]
That constant difference must vanish, so $f_+(1, p) \equiv f_-(1, p)$ on all of $W$. Along every boundary component $S \subset \partial W$, the function $H_\pm^\lambda(t, \cdot)|_S$ is spatially constant and $X_{H_\pm^\lambda}^W$ is tangent to $S$. The integral formula then shows that $f_\pm(t, p) = \int_0^t \partial_\lambda H_\pm^\lambda(\tau, S)\,d\tau$ is spatially constant along $S$. Equality $f_+(1, \cdot) \equiv f_-(1, \cdot)$ on $W$ already implies that $\int_0^1(H_+^\lambda(t, S) - H_-^\lambda(t, S))\,dt$ is constant in $\lambda$; we stated this explicitly in Theorem~3(1) to mirror \cite[Lemma 4.4]{Edt25a}.

It remains to interpolate between $f_-$ and $f_+$ and check completeness. Pick a smooth cutoff $\beta : \mathbb{R} \to [0, 1]$ equal to $0$ on $(-\infty, 1/4]$ and $1$ on $[3/4, \infty)$, and define globally on $M$
\[
F^\lambda(s, t, p) \;:=\; \big(1 - \beta(v)\big)\, f_-(t, p) + \beta(v)\, f_+(t, p), \qquad v \;:=\; \frac{s - H_-^\lambda(t, p)}{H_+^\lambda(t, p) - H_-^\lambda(t, p)}.
\]
Since $F^\lambda(H_\pm^\lambda(t, p), t, p) = f_\pm(t, p)$, the flow of $X_{F^\lambda}$ carries both moving graphs along the deformation.

On $\{t = 0\}$ (where $f_\pm = 0$) and $\{t = 1\}$ (where $f_+ = f_-$), $F^\lambda$ is independent of $s$. So $\dot{t} = -\partial_s F^\lambda = 0$, keeping both end faces invariant. Along every boundary component $S \subset \partial W$, both $H_\pm^\lambda$ and $f_\pm$ are spatially constant; this gives $d_W F^\lambda|_{TS} = 0$, so the flow stays tangent to $S$. Outside $D(H_-^\lambda, H_+^\lambda)$, $F^\lambda$ coincides with $f_\pm(t, p)$ independently of $s$ and has bounded derivatives on $[0, 1] \times W$, so $X_{F^\lambda}$ is complete. Its time-$\lambda$ flow $\widetilde{\psi}^\lambda$ is the required ambient Hamiltonian isotopy mapping $D(\widetilde{H}_-^0, \widetilde{H}_+^0)$ onto $D(\widetilde{H}_-^\lambda, \widetilde{H}_+^\lambda)$.\nolinebreak\quad$\square$

\subsection{Proof of Theorem 3(2) (Pathwise Balanced Subgraph Stratification and Exact Staircase Ellipsoid Decompositions)}

\medskip\noindent\textbf{Part A. Pathwise Balanced Stratification on the Compact Ball $B := B^{2n-2}(a)$.}
Fix $C > 0$, and let $H(t, w) = C + h(t, w)$ be a smooth Hamiltonian on $[0, 1] \times B$ that equals $C$ near $[0, 1] \times \partial B$ and satisfies $\int_{[0, 1] \times B} h\,dt \wedge \omega_0^{n-1} = 0$. No vanishing near $t = 0, 1$ is needed. The two closed sets $A_1 := B \setminus \operatorname{int}(B(a/4))$ and $A_2 := B(a/2)$ cover $B = B^{2n-2}(a)$. Pick $\psi_0 \in \operatorname{Ham}_c(\operatorname{int}(B))$ mapping $0$ to a point $w_0 \in \operatorname{int}(B) \setminus B(3a/4)$. For a small rational $\alpha = 1/q > 0$, set
\[
H_{\alpha, 1}^0(z) \;:=\; \alpha(\pi|z|^2 - a), \qquad H_{\alpha, 2}^0 \;:=\; (\psi_0)_* H_{\alpha, 1}^0.
\]
Their time-$1$ maps $R_1, R_2 \in \operatorname{Symp}(B)$ preserve $\partial B$ and stay uniformly bi-Lipschitz as $\alpha \to 0^+$. There is a constant $c_0 > 0$, independent of $\alpha$, such that
\[
|R_j(z) - z| \;\ge\; c_0\,\alpha \qquad (z \in A_j,\; j = 1, 2).
\]

We cover $B$ in its relative topology by connected relatively open patches $U_p \Subset V_p \subset B$, using interior balls and fixed-ratio boundary half-balls of radius comparable to a small multiple of $\alpha$. Each patch gets a label $\sigma(p) \in \{1, 2\}$ with $R_{\sigma(p)}(V_p) \cap V_p = \emptyset$, and the two labels use disjoint color palettes. We join distinct same-label patches $p, q$ by an edge whenever $V_p \cap V_q \neq \emptyset$, $R_\sigma(V_p) \cap V_q \neq \emptyset$, or $R_\sigma(V_q) \cap V_p \neq \emptyset$. Uniform bi-Lipschitz control on $R_1, R_2$ and mesh spacing $\Theta(\alpha)$ bound the maximum degree independently of $\alpha$. A greedy coloring uses at most $N_{\mathrm{col}} = N_{\mathrm{col}}(2n - 2)$ colors with no self-loops.

Each color class $c$ carries a single label $\sigma(c) \in \{1, 2\}$. Its patches $V_p$ ($p \in c$) are pairwise disjoint, and their union $V_c := \bigsqcup_{p \in c} V_p$ satisfies $R_{\sigma(c)}(V_c) \cap V_c = \emptyset$. Let $m = m(2n - 2)$ be the fixed-ratio perfectness integer from \cite[Theorem 3.1, Remark 3.2, and Corollary 1.8]{Edt25b}, and put $\ell_0 := m\, N_{\mathrm{col}}$. Because $N_{\mathrm{col}}$ and $m$ do not depend on $\alpha$, we may fix $\alpha = 1/q > 0$ small enough that $12\ell_0 \alpha a < 3C/8$.

Now set $H_u := C + u h$ for $u \in [0, 1]$, with flow $P_u(t) := \varphi_{H_u}^t \in \operatorname{Ham}_c(\operatorname{int}(B))$. Its time-$1$ map $\varphi_u := P_u(1) \in \operatorname{Ham}_c^0(B)$ carries the canonical Calabi-zero lift $u h$. Order the patches $\{U_p\}$ by consecutive color blocks $c = 1, \dots, N_{\mathrm{col}}$. Once $\|h\|_{C^\infty}$ is small enough (independently of $\operatorname{supp}(h) \Subset \operatorname{int}(B)$), Edtmair's Calabi-controlled fragmentation \cite[Lemma 3.5]{Edt25b} applies. It writes $\varphi_u$ smoothly in $u$ as an ordered product of Calabi-zero fragments $\varphi_{u, p} \in \operatorname{Ham}_c^0(U_p)$ grouped by color block.

Apply \cite[Corollary 1.8]{Edt25b} (through Theorem~3.1 and Remark~3.2 on fixed-ratio interior balls and boundary half-balls), extending by the identity outside $V_p$. Each $\varphi_{u, p}$ factors smoothly into $m$ commutators supported in $V_p$ that preserve $\partial B$. Because the patches $V_p$ ($p \in c$) are pairwise disjoint, each color block collapses into $m$ commutators supported in $V_c$. Together these give $\ell_0 = m N_{\mathrm{col}}$ commutators $[v_j(u), w_j(u)]$ supported in $V_{c(j)}$.

Whenever $\operatorname{supp}(v), \operatorname{supp}(w) \subset V$ and $R(V) \cap V = \emptyset$, the commutator $[v, R]$ equals $v$ on $V$ and $R v^{-1} R^{-1}$ on $R(V)$. It commutes with $w$ off $V$, which gives
\[
[v, w] \;=\; [[v, R], w] \;=\; (v R v^{-1})\, R^{-1}\, (w R w^{-1})\, \big((wv) R^{-1} (wv)^{-1}\big).
\]
Applying this to each $[v_j(u), w_j(u)]$ produces $Q_u(t) := \phi_1(u, t) \circ \dots \circ \phi_{4\ell_0}(u, t)$, a composition of $4\ell_0$ autonomous flows generated by $\pm (\psi_r(u))_* H_{\alpha, \sigma_r}^0$. Here $2\ell_0$ terms are positive, $2\ell_0$ are negative, and each conjugator $\psi_r(u)$ preserves $\partial B$. To cancel the loop $Q_0(t)$ at $u = 0$, we define $\widetilde{Q}_u(t) := Q_u(t) \circ Q_0(t)^{-1}$. This composition of $8\ell_0$ autonomous flows ($4\ell_0$ positive and $4\ell_0$ negative) satisfies $\widetilde{Q}_0(t) \equiv \mathrm{id}$ for all $t \in [0, 1]$ and $\widetilde{Q}_u(1) = \varphi_u$, with $G_{\widetilde{Q}_0}^0 \equiv 0$ by telescoping.

Define the connecting family of isotopies
\[
L_u(t) \;:=\; \widetilde{Q}_u(t) \circ P_u(t)^{-1} \circ P_1(t) \qquad (u \in [0, 1]).
\]
Then $L_0 = P_1$, $L_1 = \widetilde{Q}_1$, and the time-$1$ map $L_u(1) = \varphi_u \varphi_u^{-1} \varphi_H^1 = \varphi_H^1$ stays constant in $u$. The composition $P_u(t)^{-1} \circ P_1(t)$ is generated by $-H_u(t, P_u(t)(z)) + H_1(t, P_u(t)(z)) = (1 - u) h(t, P_u(t)(z))$. Normalizing to value $C$ on $\partial B$, the generating Hamiltonian of $L_u$ is
\[
K_u(t, z) \;=\; C + G_{\widetilde{Q}_u}^0(t, z) + (1 - u)\,h\big(t, P_u(t)\widetilde{Q}_u(t)^{-1}(z)\big),
\]
where $G_{\widetilde{Q}_u}^0(t, z) = \sum_{r=1}^{8\ell_0} \pm (\psi_r(u))_* H_{\alpha, \sigma_r}^0((\phi_1 \cdots \phi_{r-1})^{-1}(z))$. This autonomous sum satisfies $\|G_{\widetilde{Q}_u}^0\|_{C^0} \le 8\ell_0 \alpha a$. By volume preservation, the $4\ell_0$ positive and $4\ell_0$ negative terms cancel on average, so $\int_{[0, 1] \times B} G_{\widetilde{Q}_u}^0\,dt \wedge \omega_0^{n-1} = 0$.

Requiring $\|h\|_{C^0} < C/4$ keeps $K_u(t, z) > C/4 > 0$ on $[0, 1] \times B$ for all $u \in [0, 1]$. Along $K_u$, the volume stays $C\operatorname{Vol}_{2n-2}(B)$, the boundary value stays $C$, and the time-$1$ map stays $\varphi_H^1$. Theorem~3(1) in the constant-return case gives an ambient Hamiltonian isotopy transporting $D(H) = D(K_0)$ onto $D(K_1)$.

Next set $F_0 := C - 12\ell_0 \alpha a > 5C/8 > 0$, and shift each autonomous summand into $[\alpha a, 2\alpha a]$ for $r = 1, \dots, 8\ell_0$. Adding $c_r = 2\alpha a$ to each positive term $+(\psi_r(1))_* H_{\alpha, \sigma_r}^0 \in [-\alpha a, 0]$ gives a function $F_r \in [\alpha a, 2\alpha a]$ symplectomorphic to $\alpha a + \alpha\pi|z|^2$. Adding $c_r = \alpha a$ to each negative term $-(\psi_r(1))_* H_{\alpha, \sigma_r}^0 \in [0, \alpha a]$ gives $F_r \in [\alpha a, 2\alpha a]$ symplectomorphic to $\alpha a + \alpha(a - \pi|z|^2)$.

Form the partial sums $G_r(t, z) := F_0 + \sum_{j=1}^r F_j((\varphi_{F_0}^t \cdots \varphi_{F_{j-1}}^t)^{-1}(z))$. They satisfy $G_0 = F_0$, $G_r - G_{r-1} \ge \alpha a > 0$, and $G_{8\ell_0} = K_1$. These graphs split $D(K_1)$ into the top-dimensional closed strata $D(F_0)$ and $D(G_{r-1}, G_r)$ for $r = 1, \dots, 8\ell_0$. For each $r$, consider the map (compare \cite[Lemma 4.3]{Edt25a})
\[
\Theta_r(s, t, z) \;:=\; \Big(s + G_{r-1}\big(t, \varphi_{G_{r-1}}^t(z)\big),\;\; t,\;\; \varphi_{G_{r-1}}^t(z)\Big).
\]
Pulling back $\omega_0$ by $(t, z) \mapsto \varphi_{G_{r-1}}^t(z)$ gives $\omega_0 - d_z(G_{r-1}(t, \varphi_{G_{r-1}}^t(z))) \wedge dt$, so $\Theta_r$ preserves $ds \wedge dt + \omega_0$. After the base conjugacy by $\psi_r(1)$ and $\psi_0$, $\Theta_r$ maps $D(F_r)$ symplectomorphically onto $D(G_{r-1}, G_r)$. This proves the stratification of $D(H)$.

\medskip\noindent\textbf{Part B. Exact Block-Triangular Staircase Ellipsoid Decompositions (All Real $a, b, \alpha > 0$).}
We prove all three exact full-volume disjoint fillings in one direct, non-inductive construction for every $n \ge 2$ and every real $a, b, \alpha > 0$ (see Figure~\ref{fig:geom}(b)). On $\mathbb{R} \times (0, 1) \times \mathbb{R}_{>0}^{n-1} \times \mathbb{T}^{n-1}$, we use action-angle coordinates $(x_0, \theta_0; x_1, \dots, x_{n-1}, \theta_1, \dots, \theta_{n-1})$ with symplectic form $\sum_{j=0}^{n-1} dx_j \wedge d\theta_j$. Denote $\Delta^{n-1}(b) := \{x_1, \dots, x_{n-1} \ge 0 : \sum_{j=1}^{n-1} x_j \le b\}$ and $P_{\mathrm{prism}}(a, b) := [0, a] \times \Delta^{n-1}(b)$. Deleting $\{z_0 \in \mathbb{R}_{\ge 0}\} \cup \{z_1 \cdots z_{n-1} = 0\}$ from $\operatorname{int}(B^2(a) \times B^{2n-2}(b))$ leaves a full-volume domain symplectomorphic to $\operatorname{int}(P_{\mathrm{prism}}(a, b)) \times (0, 1) \times \mathbb{T}^{n-1}$.

For $\operatorname{int}(D(\alpha\pi|z|^2))$, take the full-volume open subset $\{t \in (0, 1),\, 0 < s < \alpha\pi|z|^2,\, z_1 \cdots z_{n-1} \neq 0,\, \pi|z|^2 < b\}$. Action-angle coordinates identify it with $\operatorname{int}(P_{\mathrm{cone}}(\alpha, b)) \times (0, 1) \times \mathbb{T}^{n-1}$, where
\[
P_{\mathrm{cone}}(\alpha, b) \;:=\; \left\{0 \le x_0 \le \alpha\sum_{j=1}^{n-1} x_j,\;\; (x_1, \dots, x_{n-1}) \in \Delta^{n-1}(b)\right\}.
\]
For $\operatorname{int}(D(\alpha(b - \pi|z|^2)))$, apply the exact symplectomorphism $(s, t, z) \mapsto (\alpha b - s, 1 - t, z)$. This sends the domain onto $\{t \in (0, 1),\, \alpha\pi|z|^2 < s < \alpha b,\, \pi|z|^2 < b\}$. Deleting $\{z_1 \cdots z_{n-1} = 0\}$ identifies that open subset symplectically with $\operatorname{int}(P_{\mathrm{prism}}(\alpha b, b) \setminus P_{\mathrm{cone}}(\alpha, b)) \times (0, 1) \times \mathbb{T}^{n-1}$.

Because $\theta_0$ ranges over the open interval $(0, 1)$ rather than $\mathbb{R}/\mathbb{Z}$, we can rescale the first coordinate pair freely. The exact symplectic scaling is $\Sigma_\mu(x_0, \theta_0; x', \theta') := (\mu x_0, \theta_0/\mu; x', \theta')$. Here we take $\mu := b/a$ for $P_{\mathrm{prism}}(a, b)$, and $\mu := 1/\alpha$ for $P_{\mathrm{cone}}(\alpha, b)$ and its complement in $P_{\mathrm{prism}}(\alpha b, b)$. Under $\Sigma_\mu$, the three open models map onto $\operatorname{int}(P_{\mathrm{prism}}(b, b)) \times (0, \mu^{-1}) \times \mathbb{T}^{n-1}$, $\operatorname{int}(P_{\mathrm{cone}}(1, b)) \times (0, \mu^{-1}) \times \mathbb{T}^{n-1}$, and $\operatorname{int}(P_{\mathrm{prism}}(b, b) \setminus P_{\mathrm{cone}}(1, b)) \times (0, \mu^{-1}) \times \mathbb{T}^{n-1}$.

Let $e_0, e_1, \dots, e_{n-1}$ be the standard basis of $\mathbb{R}^n$, with $f_0 := 0$ and $f_k := e_k$ for $1 \le k \le n - 1$. The vertices of $P_{\mathrm{prism}}(b, b)$ are $v_k := b f_k$ and $w_k := b(e_0 + f_k)$ ($0 \le k \le n - 1$). Its standard staircase triangulation decomposes $P_{\mathrm{prism}}(b, b)$ into $n$ pairwise interior-disjoint simplices
\[
S_r \;:=\; \operatorname{conv}\{v_0, \dots, v_r, w_r, \dots, w_{n-1}\} \qquad (r = 0, 1, \dots, n - 1).
\]
Notice that $S_0 = \{x_0 \ge \sum_{j=1}^{n-1} x_j\} \cap P_{\mathrm{prism}}(b, b)$ is the closure of the complement of $P_{\mathrm{cone}}(1, b)$ inside $P_{\mathrm{prism}}(b, b)$. The remaining $n - 1$ simplices $S_1, \dots, S_{n-1}$ decompose $P_{\mathrm{cone}}(1, b)$, while the interiors of $P_{\mathrm{prism}}(b, b) \setminus P_{\mathrm{cone}}(1, b)$ and $S_0$ coincide.

In each simplex $S_r$ ($0 \le r \le n - 1$), choose $v_r$ as the base vertex. The first edge vector is $w_r - v_r = b e_0$, and dividing all edge vectors by $b$ produces an integer matrix $A_r$ with columns
\[
e_0, \qquad \{f_k - f_r\}_{0 \le k < r}, \qquad \{e_0 + f_k - f_r\}_{r < k \le n-1}.
\]
Subtracting the first column $e_0$ from each column with $k > r$ leaves a block-triangular matrix. Its first column is $e_0$, and its lower-right $(n - 1) \times (n - 1)$ block is the unimodular edge-difference matrix of $\Delta^{n-1}(1)$. It follows that $\det A_r = \pm 1$, so $A_r \in GL(n, \mathbb{Z})$ has first column $e_0$ and $(A_r^T)^{-1} \in GL(n, \mathbb{Z})$ has first row $(1, 0, \dots, 0)$.

Now define the affine symplectomorphism
\[
\Lambda_r(y, \tilde{\theta}) \;:=\; \big(A_r y + v_r,\; (A_r^T)^{-1}\tilde{\theta}\big).
\]
Because $(A_r^T)^{-1}$ has first row $(1, 0, \dots, 0)$, the map $\Lambda_r$ fixes $\tilde{\theta}_0$ on $(0, \mu^{-1})$ and acts on each slice as a unimodular automorphism of $\mathbb{T}^{n-1}$. Conjugating by $\Sigma_\mu$ gives $\Sigma_\mu^{-1} \circ \Lambda_r \circ \Sigma_\mu$. Across the corresponding indices $r$, these maps provide $n$ (resp. $n - 1$, resp. $1$) pairwise disjoint symplectic embeddings of
\[
\operatorname{int}\!\big(\Delta^n(c_0, b, \dots, b)\big) \times (0, 1) \times \mathbb{T}^{n-1}
\]
into $\operatorname{int}(B^2(a) \times B^{2n-2}(b))$ ($c_0 = a$), $\operatorname{int}(D(\alpha\pi|z|^2))$ ($c_0 = \alpha b$), and $\operatorname{int}(D(\alpha(b - \pi|z|^2)))$ ($c_0 = \alpha b$).

Finally, fix $\varepsilon \in (0, 1)$ and pick $\delta \in (0, \varepsilon/(2n))$. Applying Lemma~2.1(1) in each complex coordinate with capacities $c_0, b, \dots, b$ gives a symplectic embedding $\Psi_\delta = \psi_{\delta, c_0} \times \psi_{\delta, b}^{n-1}$ on $\overline{(1 - \varepsilon) E^{2n}(c_0, b, \dots, b)}$. Its image lies in $\operatorname{int}(\Delta^n(c_0, b, \dots, b)) \times (0, 1)^n \subset \operatorname{int}(\Delta^n(c_0, b, \dots, b)) \times (0, 1) \times \mathbb{T}^{n-1}$, because
\[
\frac{x_0}{c_0} + \sum_{j=1}^{n-1} \frac{x_j}{b} \;<\; \left(\frac{\pi|z_0|^2}{c_0} + \delta\right) + \sum_{j=1}^{n-1}\left(\frac{\pi|z_j|^2}{b} + \delta\right) \;\le\; (1 - \varepsilon) + n\delta \;<\; 1.
\]
Composing $\Psi_\delta$ with the conjugated staircase embeddings gives all three full-volume disjoint fillings up to arbitrary shrinkage.\nolinebreak\quad$\square$

\subsection{Proof of Theorem 3(3) (Characteristic Localization and Calabi Balancing for Perturbed Balls)}

Let $X \subset (\mathbb{C}^n, \omega_0)$ ($n \ge 3$) be a $C^\infty$-small perturbation of $B^{2n}(1)$, rescaled by a homothety so that $\operatorname{Vol}_{2n}(X) = \operatorname{Vol}_{2n}(B^{2n}(1))$. Its boundary $\partial X$ is the zero locus of a smooth deformation $F_\tau$ ($\tau \in [0, 1]$) of $F_0(z) = \sum_{j=1}^n R_j - 1$. The characteristic vector field is $R_\tau = X_{F_\tau}$, defined by $\iota_{X_F}\omega_0 = dF$.

We begin by building pairwise disjoint adapted windows on $S^{2n-1} = \{F_0 = 0\}$. At any point $p \in S^{2n-1}$ with support $I = \{j : R_j(p) > 0\}$, choose $i \in I$ and set
\[
s := \sum_{j=1}^n R_j, \qquad t := \theta_i, \qquad (R_j, \phi_j := \theta_j - \theta_i) \;\;(j \in I \setminus \{i\}),
\]
together with rotated complex disk coordinates for $j \notin I$. The windows are built inductively as $|I|$ increases from $1$ to $n$. On a face of support $I$, deleting the open inner windows already built for smaller supports leaves a compact set in $\mathbb{CP}^{n-1}$ disjoint from all smaller faces. Across this set, $R_j \ge r_I > 0$ holds uniformly for all $j \in I$.

When $|I| = 1$, we take small rational transverse complex disks ($j \notin I$) around each coordinate circle. When $|I| \ge 2$, we cover the compact positive-action set with finitely many rational action boxes of comparable widths in the independent actions $R_j$ ($j \in I \setminus \{i\}$). Each box comes with an enlarged host and fixed inner fractions. On the relative angular torus $(\phi_j)_{j \in I \setminus \{i\}}$, we take a uniform grid of nonincreasing mesh $h_I$ whose angular hosts have length $O(h_I)$. Each zero-coordinate disk ($j \notin I$) receives a capacity comparable to the action-angle rectangle area (width times $h_I$). Once the action bounds are fixed, shrinking $h_I$ pushes those capacities strictly below all positive-action lower bounds of earlier hosts. Any earlier host meeting a new host must have $I' \subsetneq I$.

Each adapted box in $(t, \phi_j)$ has rational time length $|I_k|$, small rational depth $\eta > 0$ in $s \in [1 - \eta, 1 + \eta']$, and normalized height $C_k = \eta|I_k|$. Around it we build a rectangular host in the original angles $(\theta_j)_{j \in I}$. Affine area-preserving scaling inscribes a centered rational-area disk inside each transverse action-angle rectangle. Together with the zero-coordinate disks, these inscribe a round rational-capacity $(2n - 2)$-ball $B_k$ containing fixed inner fractions in every factor and an open inner window $O_k^{\mathrm{in}} \Subset O_k$.

Next we pick the free rational common phase $\theta_i$ of each new host greedily. Fix a relative angular center and a support $I' \subseteq I$. There are finitely many action boxes and boundedly many conflicting relative-angle neighbors, because $h_I \le h_{I'}$ makes the new box diameter $O(h_{I'})$ against an $I'$-grid spacing of $\Theta(h_{I'})$. Each conflict forbids a phase interval of length $O(h_{I'})$. Taking $h_{I'}$ sufficiently small at stage $I'$ keeps the total forbidden phase length from $I'$ under $2^{-n-2}$, so
\[
\sum_{I' \subseteq I} \mathrm{len}(\text{forbidden}_{I'}) \;<\; 2^n \cdot 2^{-n-2} \;=\; \frac{1}{4} \;<\; 1.
\]
Separated rational phases can be chosen so that all closed hosts are pairwise disjoint while the projections of $\{O_k^{\mathrm{in}}\}$ cover $\mathbb{CP}^{n-1}$.

We now localize the boundary perturbation into these windows. Pick a nonnegative smooth cutoff $\chi$ supported in $\bigsqcup_k O_k^{\mathrm{in}}$, extended smoothly to a collar of $S^{2n-1}$, that stays positive somewhere along every Hopf orbit. For small deformations, there is $T > 0$ such that $\int_0^T \chi(\varphi_\tau^t(x))\,dt > 1$ holds uniformly on $\{F_\tau = 0\}$. With $B(t, x) := \int_0^t \chi(\varphi_\tau^v(x))\,dv$ and a smooth function $\rho$ equal to $1$ near $0$ and $0$ on $[1, \infty)$, define along $\{F_\tau = 0\}$
\[
K_\tau(x) \;:=\; -\int_0^T \dot{F}_\tau\big(\varphi_\tau^t(x)\big)\,\rho\big(B(t, x)\big)\,dt.
\]

Because $R_\tau B(t, x) = \chi(\varphi_\tau^t(x)) - \chi(x)$, differentiating along $R_\tau$ gives
\[
R_\tau K_\tau(x) \;=\; \dot{F}_\tau(x) \qquad \text{whenever } \chi(x) = 0.
\]
Extending $K_\tau$ smoothly to a collar of $S^{2n-1}$ gives $\dot{F}_\tau + dF_\tau(X_{K_\tau}) = 0$ off $\operatorname{supp}(\chi)$. We integrate this small Hamiltonian flow forward with a fixed buffer. Its inverse carries $\partial X = \{F_1 = 0\}$ onto $S^{2n-1}$ outside $\bigsqcup_k O_k$, and inside each window the boundary becomes a graph
\[
s \;=\; 1 + h_k(t, w), \qquad \operatorname{supp}(h_k) \Subset I_k \times \operatorname{int}(B_k).
\]

To cancel the local Calabi errors, note first that equal total volumes force $\sum_k \int h_k\,dt \wedge \omega_0^{n-1} = 0$. Connectedness of $\mathbb{CP}^{n-1}$ gives a spanning tree $\mathcal{T}$ of the intersection graph of the projected open windows $O_k^{\mathrm{in}}$. Along each edge $e = (k_1, k_2) \in \mathcal{T}$, follow an oriented Hopf orbit segment from a small transverse patch in $O_{k_1}^{\mathrm{in}}$ to $O_{k_2}^{\mathrm{in}}$. On $S^{2n-1}$ (extended to a collar), form a smooth autonomous Hamiltonian $G_e$ as a unit-integral transverse bump times an orbit profile. That profile stays constant along the segment, except for a rise in $O_{k_1}^{\mathrm{in}}$ and a matching drop in $O_{k_2}^{\mathrm{in}}$.

The Hamiltonian vector field of $G_e$ remains tangent to $S^{2n-1}$ outside $O_{k_1}^{\mathrm{in}} \cup O_{k_2}^{\mathrm{in}}$, including across intermediate windows. At $B^{2n}(1)$, its derivative on the local volume-error vector equals the signed incidence column of $e$. The combined differential onto the zero-sum hyperplane $\sum_k \delta_k = 0$ is invertible at $B^{2n}(1)$, and stays invertible on small perturbations. By the Implicit Function Theorem, composing these flows enforces
\[
\int_{I_k \times B_k} h_k\,dt \wedge \omega_0^{n-1} \;=\; 0 \qquad \text{for every } k
\]
while keeping $\operatorname{supp}(h_k) \Subset I_k \times \operatorname{int}(B_k)$.

Finally, we assemble the decomposition. Affine symplectic rescaling turns each window $I_k \times B_k$ into a balanced subgraph $D(H_k)$ over $B^{2n-2}(a_k)$, with $H_k$ $C^\infty$-close to $C_k = \eta|I_k|$. Theorem~3(2) stratifies $D(H_k)$ into constant product layers together with shifted rotational subgraphs $D(c_i + \alpha\pi|z|^2)$ and $D(c_i + \alpha(a_k - \pi|z|^2))$. We split each shifted layer along $s = c_i$, ignoring the boundary null set where the affine term vanishes. Theorem~3(2) Part~B then fills every layer by finitely many explicit $2n$-ellipsoids up to arbitrary shrinkage.

Outside the disjoint closed hosts, we cut along all rational host action walls, the hyperplane $\sum_{j=1}^n R_j = 1$, and all original angular endpoints. Each host is then decomposed separately in its adapted coordinates so unrelated cuts stay clear of disk complements. Only finitely many unperturbed pieces remain: rational action-angle polytopes, skew angular-excess cells, planar rectangle-minus-disk complements, and disk-product-minus-ball moment complements. None of these pieces have curved return-map corners.\nolinebreak\quad$\square$

\textbf{Remark 5.1 (Open Frontier for Arbitrary Perturbed Balls).} Theorem~3(3) removes the curved return-map corners that arise in naive thin-product stratifications near $B^{2n}(1)$. Toward full packing stability for arbitrary $C^\infty$-small non-symmetric perturbations of $B^{2n}(1)$ in dimensions $2n \ge 6$, two problems remain open. One is finding uniform-width packings for the unperturbed skew angular-excess Lagrangian products; the other is achieving free volume-vector adjustment across all unperturbed and localized pieces.
\section{Discussion}

Theorems~1A--1C resolve equal-ball and identical-ellipsoid packing stability for every closed connected symplectic manifold $(M^{2n}, \omega)$ of dimension $2n \ge 4$, without any rationality assumption on $[\omega] \in H^2(M; \mathbb{R})$. For domains in $\mathbb{C}^n$, Theorems~2A, 2B, and~3 provide direct single-ellipsoid fillings and higher-dimensional subgraph decompositions free of curved return-map corners. Three open problems stand out from this work.\nopagebreak

\medskip\noindent
\textbf{1. Single-ellipsoid filling on closed irrational manifolds in $2n \ge 6$.}\\\nopagebreak
Theorem~1C yields a finite full-volume ellipsoid decomposition with freely variable volume vector on every closed connected symplectic manifold $(M^{2n}, \omega)$, which is enough for ball and identical-ellipsoid packing stability. It remains open whether every closed connected irrational symplectic $2n$-manifold ($2n \ge 6$) admits a full-volume \emph{single-ellipsoid} filling, and thus ellipsoid embedding stability $p_a^E(M^{2n}, \omega) = 1$ for $a \gg 1$.

\medskip\noindent
\textbf{2. Higher-dimensional $L^4$-balls in real dimensions $2n \ge 16$.}\\\nopagebreak
Proposition~4.1 and its accompanying remark show that the scalar $(m-1)$-equal-short-axes concavity criterion $g_t''(s) \le 0$ works through $2n = 14$ ($Z_6 = 1.024 > 1$) and breaks down at $s = 0$ for all $2n \ge 16$ ($Z_7 = 0.984 < 1$). Whether a multi-scale or unequal-axes suspension gives direct single-ellipsoid filling and packing stability for $X_{L^4}^{2n}$ in all even dimensions $2n \ge 16$ is open.

\medskip\noindent
\textbf{3. Full packing stability for arbitrary smooth perturbations of $B^{2n}(1)$ ($2n \ge 6$).}\\\nopagebreak
Theorem~3(3) removes the curved return-map corners that obstruct thin-product stratifications near $B^{2n}(1)$, reducing any $C^\infty$-small non-symmetric perturbation to explicitly filled subgraphs plus unperturbed polyhedral and disk-complement pieces. As pointed out in Remark~5.1, constructing uniform-width packings for the unperturbed skew angular-excess Lagrangian products and matching volume adjustments globally across localized and unperturbed pieces remain open toward full packing stability for general smooth-boundary $2n$-domains in $2n \ge 6$.

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\begingroup
\raggedright

\endgroup

\end{document}